\documentclass[11pt,twoside,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.16in,top=1.06in,bottom=1.05in,headheight=15pt,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,enumitem,fancyhdr}
\usepackage[hidelinks,unicode,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Set-Theoretic Support Varieties for First Frobenius Kernels Across All Connected Reductive Groups and All Primes},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Closed self-extension support of indecomposable tilting modules},
  pdfkeywords={Frobenius kernels, tilting modules, support varieties, affine Weyl groups}
}
\hypersetup{bookmarksdepth=2}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.3em}}
\makeatother
\setlist{leftmargin=1.75em,topsep=.45em,itemsep=.35em,parsep=0pt}
\setlist[itemize]{label=\(\bullet\)}
\newtheorem{mainthm}{Theorem}
\newtheorem{result}[mainthm]{Theorem}
\newtheorem{prop}[mainthm]{Proposition}
\newtheorem{lem}[mainthm]{Lemma}
\newtheorem{cor}[mainthm]{Corollary}
\newtheorem*{generation}{Finite parabolic generation}
\newtheorem*{bounded}{Bounded test theorem}
\newtheorem*{criterion}{Finite parabolic character criterion}
\newtheorem*{lemma*}{Lemma}
\newcommand{\Source}[1]{\texttt{#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\title{\vspace{-1.4em}\LARGE Set-Theoretic Support Varieties for First Frobenius Kernels\\[3pt]
       Across All Connected Reductive Groups and All Primes}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 28, 2026}

\begin{document}
\maketitle
\vspace{-1.1em}

\begin{abstract}
For a connected reductive group \(G\) over an algebraically closed
field of any positive characteristic, we determine the self-extension
support of every indecomposable rational tilting \(G\)-module
restricted to the first Frobenius kernel \(G_1\). On closed points
this support equals the Dynkin saturation of the complex nilpotent
orbit attached to the ordinary affine two-sided cell of the highest
weight. At singular weights we take the alcove on the far side of
the walls through the shifted weight.

A differentiated Weyl alternant and the strong minimum principle give
the lower bound even on singular faces. For the reverse inclusion
we combine rank calculations with the generation of ordinary cell
ideals by Kazhdan--Lusztig basis elements \(C_v\) with \(v\) in a
finite standard parabolic subgroup. For each closed set we give a
finite list of tensor generators for the tilting modules supported
in it. The explicit dominance bound on their semisimple highest
weights includes a correction for central quotients.
\end{abstract}

\section{Introduction}\label{sec:1}

Let \(G=G_k\) be a connected reductive group over an algebraically closed
field \(k\) of characteristic \(p>0\). Let \(G_1\) be its first Frobenius
kernel and \(T_p(\lambda)\) the indecomposable rational tilting module
of dominant highest weight \(\lambda\). The conjecture of Humphreys
relates the support of this module on the Frobenius kernel to a
nilpotent orbit determined by the position of the highest weight
among the affine walls. What takes the place of the complex orbit
closure when the prime is small?

Consider the trivial module for \(\mathrm{Sp}_4\) in characteristic
two. Its support is the whole restricted nullcone, since a
one-dimensional module cannot be free over the truncated polynomial
ring of length two. A nilpotent with
one Jordan block of size four already lies outside this cone, since
its square is nonzero. Even within the cone the Jordan type can be
misleading. In a symplectic basis, let \(X\) kill the first Lagrangian
plane and map the complementary plane onto it by the identity matrix
or by the matrix interchanging the two basis vectors. Both matrices
are symmetric, so both operators belong to the symplectic Lie algebra.
They have Jordan type \((2,2)\), yet they are not conjugate. For the
symplectic form \(B\), the function \(v\mapsto B(v,Xv)\) vanishes
identically in the second case and takes a nonzero value in the first.
Giving the two planes weights \(1\) and \(-1\), respectively,
makes both operators homogeneous of degree two.

\subsection{The support formula}

This is the Dynkin grading of the complex nilpotent orbit of
Jordan type \((2,2)\). More generally, for a complex nilpotent
orbit \(O\) with dominant Dynkin cocharacter
\(h_O\), define its saturation in the target characteristic by
\[
 D_k(O)=G_k\cdot\mathfrak g_k(h_O,\ge2),\qquad
 \mathfrak g_k(h,\ge j)=
 \bigoplus_{\langle\alpha,h\rangle\ge j}\mathfrak g_{k,\alpha}
 \quad(j>0).
\]
The weights defining \(D_k(O)\) are integers, even in characteristic two.
The saturation is closed, being the image of the grading bundle over
the flag variety of the grading parabolic. By the Dynkin grading theorem
it is \(\overline O\) in characteristic zero, and in good characteristic
it is the usual orbit closure. In bad characteristic this description
requires no choice of orbit representatives.

To specify the orbit, we pull the highest weight back to the product
of a central torus and the simply connected cover of the derived group.
The torus contributes only the origin to the restricted cone. On each
simple simply connected factor let \(P,Q,W_0\) be the weight lattice,
root lattice and finite Weyl group, respectively. The affine Weyl group
\(W=W_0\ltimes Q\) acts on \(E=P\otimes\mathbb R\) at level one.
Let \(\rho\) denote the half-sum of the positive roots and \(A\) the
open dominant alcove with all positive coroot pairings less than one.
We define \(w=w_\lambda\) by
\[
 b=\lambda+\rho,\qquad z=b/p,\qquad
 z+\epsilon\rho\in wA\quad (0<\epsilon\ll 1).
\]
At a wall the perturbation selects the alcove on the far side as seen
from \(A\). The complex orbit \(O_w\) corresponds to the ordinary
two-sided affine Kazhdan--Lusztig cell of \(w\). For several factors
we take the product of the resulting orbits.

\begin{mainthm}\label{thm:HC}
For every such \(G\), every prime \(p\) and every dominant integral
weight \(\lambda\), the closed self-extension support satisfies
\[
 \tag{HC}\label{eq:HC} V_{G_1}(T_p(\lambda))=D_k(O_w).
\]
The equality holds on points, including at singular weights.
\end{mainthm}

We take support over \(H^{2\bullet}(G_1,k)\), using the annihilator of
\(\operatorname{Ext}^{\bullet}_{G_1}(T_p(\lambda),T_p(\lambda))\).
We view its closed points on the restricted cone by taking the
inverse image under the height-one homeomorphism
\cite[Theorem~5.2 and Corollary~6.8]{SFB}. Thus \(V_{G_1}\) consists
of those \(X\in\mathfrak g_k\)
with \(X^{[p]}=0\) for which the module is nonfree over \(k[D]/(D^p)\),
with \(D\) acting by differentiation at \(X\). Every nonzero module has
the origin in its support.

In particular, \eqref{eq:HC} entails that every saturation
occurring on its right lies in the restricted cone.
The identification for a central quotient, including one with
nonsmooth kernel, is explained in \S\ref{sec:9}.

For simply connected semisimple groups with \(p>h\), where \(h\) is
the Coxeter number, Achar--Hardesty--Riche \cite[Theorem~9.3]{AHR}
proved the predicted lower inclusion. For fixed root datum they
also proved equality for all sufficiently large \(p\).
Tang \cite[Theorem~1.1]{Tang} gives the self-extension formula throughout
\(p>h\), and \cite[Corollaries~1.2--1.3]{TangScheme} treats reducedness
in that range. See also \cite[\S~3]{AR} for the distinction between
self-extensions, relative cohomology and their scheme structures.
Peng--Wu \cite{PW} treat type A at every prime. At small primes
outside type A, the restricted cone can be smaller than the nilpotent
cone and a single Dynkin piece can contain several orbits, as in the
symplectic example. We work throughout with closed points.

\subsection{The two inclusions}

The character theorem expresses a tilting character in terms of a
column of the modular antispherical basis. On expanding this column
in the ordinary basis we find the predicted cell at the leading
index. Each further ordinary term that survives the sign projection
is a potential source of extra support. We first prove, for all root
systems, primes and dominant integral weights,
   \[
   \tag{1}\label{eq:1} D_k(O_w) \subseteq V_{G_1}(T_p(\lambda)).
   \]
In fact each surviving term supplies its entire Dynkin saturation as
a lower bound, and its Dynkin height is strictly less than \(2p\).

Positivity of a trace in the open alcove does not rule out a zero
on a wall. By differentiating a Weyl alternant we obtain a trace
on the \emph{whole} alcove. For each ordinary term, evaluation at
arbitrarily large auxiliary primes gives its sign and tells us when
it vanishes identically. At the given prime the modular column is
invariant under the right stabilizer, so we can reflect its trace
in the walls through the base point. A zero there would be an
interior minimum. The trace is nonnegative and satisfies a Laplace
eigenvalue equation with nonpositive eigenvalue. The strong minimum
principle and analyticity would therefore force it to vanish identically.

For the upper inclusion we have to know which nilpotent elements
the trace detects, and why none of the surviving terms enlarges the
predicted support. The first question leads to rank calculations
on graded modules. For the second, we compare ideals in the group
algebra of the weight lattice. After completion at a torus point
we ask which representations of its Weyl stabilizer the finite
parabolic blocks detect. In types \(E_7\) and \(E_8\) we have a
geometric inequality for each local type needed at a vertex.
The largest \(a\)-value among the certified blocks detecting that
type is at most the dimension of the corresponding ambient Springer
fiber. The diagrams give us only the multiset of dimensions.
Nevertheless, equality of the upper-tail sums at each vertex forces
equality for every required type, including those at the cutoff.

\subsection{A finite test and tensor generators}

For a simply connected simple factor there is a finite test on the
full dominant lattice \(P^+\). It suffices to prove the upper inclusion
on the set \(\Lambda_p\) of dominant weights \(\lambda\) for which
\(p\rho-\lambda\) lies in the nonnegative real span of the simple
roots. There is no congruence condition. Letting the base point
vary gives a second free exponent in the character formula. We can
reduce the two exponents in independently translated Weyl polytopes.
A choice of centers that cancels the translations coming from a
finite parabolic gives precisely the stated dominance bound.

For comparison, let \(N=|\Phi^+|\) and \(H=\langle\rho,2\rho^\vee\rangle\).
With the face fixed, the first length bound \(2H+3N\) of
\S~\ref{sec:5} falls to at most \(2H\) on moving the centers.
Taking all faces together gives \(H+\lfloor H/p\rfloor\)
(\S~\ref{sec:10}).

The same region controls tensor generation. Each \(T_p(\lambda)\)
occurs as a direct summand of a tensor product
\(T_p(\mu)\otimes T_p(\nu)\) in which \(\mu\in\Lambda_p\) and
\(T_p(\mu)\) has exactly the same support as \(T_p(\lambda)\).
For a central quotient the two factors need not descend separately.
Section~\ref{sec:21} gives the correction to the bound and the
resulting finite test for powers of annihilator radicals.

\subsection{The cases and the ingredients of the proof}

The tests on real faces give a direct argument for the classical
series in characteristic two. The same tests treat the small primes
in type \(G_2\), which we handle at every prime. In the other
exceptional types the rank calculations and the comparison of
ordinary constituents can be carried out separately. Among the
cases with \(p\le h\) we single out the following fourteen pairs.
\[
 \begin{array}{c|cccc}
 \text{Type}&F_4&E_6&E_7&E_8\\ \hline
 p&2,3&2,3,5,7&2,3,5,7&2,3,5,7
 \end{array}
\]
They include every bad prime for these four types and some small
good primes. The exceptional rank arguments also cover arbitrarily
large primes. The mixed trace gives a direct comparison for \(F_4,2\).
For \(F_4,3\) we determine the full finite modular basis, whereas in
\(E_8\) we need only selected finite sources. The local generation
criterion of \S~\ref{sec:11} explains why these suffice. The odd
classical argument supplies the pure type D blocks needed in the
exceptional calculation as well as the comparison in all classical ranks.

The finite computations in Sections~\ref{sec:3}, \ref{sec:7},
\ref{sec:12}--\ref{sec:19} form part of the proof and are implemented
in \Source{verify.py}. The bounded examples for the general classical
formulas are regression tests.

For rank support we use Friedlander--Parshall \cite{FP} and
Suslin--Friedlander--Bendel \cite{SFB}. Our conventions for Weyl's
character formula, linkage, the classification of tiltings, their
closure under tensor products and direct summands, and restriction to
Levi subgroups are those of highest-weight theory (Jantzen \cite[II and
II.E]{Jantzen} and the Levi good-filtration theorem). We use the
standard characteristic-zero \(\mathfrak{sl}_2\) and weighted-Dynkin-diagram
theorems and the good-characteristic identification of Dynkin saturations.

The character formula we need is the all-prime theorem of
Riche--Williamson \cite[\S~8, especially
Theorem~8.9]{RW}, in the maximal representative convention of Achar--Riche
\cite[Theorem~2.6]{AR}. We use its geometric realization also at a
lacing prime. Positivity, triangularity, descent identities and
finite-list stability of the geometric \(p\)-canonical basis are as
in Jensen--Williamson \cite[\S~4]{JW}. For ordinary affine cells we
use the orbit correspondence and the agreement of the two-sided order
with orbit closure \cite{LusCells} \cite[Theorem~4(b)]{Bez}. The equality
of Achar--Hardesty--Riche \cite[Theorem~9.3]{AHR} enters the proof of
\eqref{eq:1} only at sufficiently large auxiliary primes with root
datum fixed. We assume no support equality at the prime in question.

The use of longest representatives, a right ideal, positivity at an
auxiliary prime and real faces was suggested by the type A argument
of Peng--Wu \cite{PW}. Here a differential test replaces the residue
Fourier test. The completed coefficient ideals, classical column
choices, spherical words, and contact and Fourier models come from
Tang's approach. We retain the source choices of \cite[Table~3]{Tang}
and establish the bounds and finite calculations needed here.
Neither of Tang's preprints is used as a theorem in the proof.

\newpage
\begingroup
\small
\tableofcontents
\endgroup

\section{An analytic test on an affine alcove}\label{sec:2}

We would like to test an ordinary constituent by evaluating its
character at a torus point prescribed by a Dynkin grading. The Weyl
denominator can vanish at that point. There is a second difficulty
even when the evaluation is known on regular weights. At a singular
weight several alcoves give the same point, and we shall need the
symmetry among them to control the sign of the trace.

Let \(W^+\) denote the minimal representatives of \(W_0\backslash W\).
The point \(a=w^{-1}z\in\overline A\) records the singularity of
the weight. If \(J\) consists of the walls through \(a\), the
stabilizer of this point is \(W_J\). The far-side convention leads
us to consider
\[
 \mathcal D_J=\{x\in W^+: xs<x\text{ for every }s\in J\}.
\]
The point \(z\) is strictly dominant. Every hyperplane through it has positive integer
level for its positive coroot. The perturbation crosses to the far side of all these
hyperplanes as viewed from \(A\), so \(w\) is longest in its right coset. Conversely, a
longest element whose alcove is dominant cannot carry \(a\) to a finite chamber wall, since
reflection in that wall would increase length in the same coset. Thus \(\mathcal D_J\)
parametrizes the strictly dominant images bijectively. The criterion for being a reduced
prefix of another dominant element is containment of separating hyperplanes, equivalently
the coordinatewise inequality on the floors of positive coroot pairings, using the far-side
convention at a face.

Let \(C_x,C_x^{(p)}\) be the ordinary and modular canonical elements at parameter 1, with
\(C_s=1+s\). In the group algebra both bases have nonnegative multiplication, and
\[
 C_x^{(p)}=C_x+\sum_{y<x}m_{yx} C_y,\qquad m_{yx}\ge0 .
\]
For either basis a descent is an invariance under multiplication by that reflection on the
appropriate side. The left sign projection kills terms indexed outside \(W^+\). The right
\(W_J\)-invariant space has basis the elements with a right descent at every member of
\(J\). Indeed invariance implies that a maximal standard term is longest in its coset, and
triangular subtraction proves the assertion. In the left sign image the same assertion
holds with indices in \(\mathcal D_J\), by averaging on the left and using the preceding
full-algebra assertion. In particular the surviving ordinary terms in the column of \(w\)
have these descents.

Let \(\mathcal A(c)=\sum_{\sigma\in W_0}\det(\sigma)e^{\sigma c}\) be
the Weyl alternant. We work in the complexified character ring, since
the normalization in the following map need not preserve integrality
for an arbitrary group algebra element. We define
\[
 L_a(F)=\frac{\sum_x f_x\mathcal A(pxa)}{|W_J|\mathcal A(\rho)},\qquad F=\sum_x f_xx.
\]
Here \(xa\) denotes the unshifted level-one affine action. It is understood that \(pa\in
P\). For \(x\in\mathcal D_J\),
\[
 \tag{2}\label{eq:2} L_a(C_x^{(p)})=\operatorname{ch}T_p(pxa-\rho).
\]
In detail, grouping by finite left cosets gives the coefficient \(\sum_{\sigma}\det(\sigma)
f_{\sigma y}\). Images on finite walls have zero alternant. For a strictly dominant image,
all \(|W_J|\) incident alcoves are dominant and are in different left cosets, and right
invariance makes their coefficients equal. The surviving multiplicity at the longest index
\(y\) is precisely the signed column in the character theorem. This explains the
denominator, which is taken in characteristic zero. In particular,
for an integral element invariant on the right under the stabilizer,
the grouping cancels its order and gives an integral virtual character.
The argument applies to the extended
group \(\widetilde W=W_0\ltimes P\) one length-zero component at a time, by replacing \(a\)
with \(\omega a\) for a length-zero \(\omega\).

\subsection{The differential test}

Fix a dominant complex Dynkin cocharacter \(h\), possibly zero.
In the product formula for the denominator each positive root
perpendicular to this cocharacter contributes a vanishing factor.
We differentiate once in each of these root directions. With a
Weyl-invariant Euclidean metric identifying linear forms and vectors,
the relevant roots, order of differentiation and symbol are
\[
 R_0^+=\{\alpha>0:\alpha(h)=0\},\quad d=|R_0^+|,
 \quad P_0(c)=\prod_{\alpha\in R_0^+}(c,\alpha),
\]
and the normalized alternant and its linear combinations are
\[
 B_h(c)=i^{-(N-d)}\sum_{\sigma\in W_0}\det(\sigma)
     P_0(\sigma c)\exp(\pi i\langle\sigma c,h\rangle),\qquad
 F[h](u)=\sum_x f_x B_h(xu).
\]
To check the normalization, we differentiate
\(\sum_\sigma\det(\sigma)\exp(\pi i\langle\sigma c,v\rangle)\)
at \(v=h\) in the \(d\) root directions in \(R_0^+\) and divide by
\(\pi^d i^N\). The Weyl denominator is a product
of \(2i\sin(\pi\alpha(v)/(2l))\) at \(c=\rho/l\). In particular \(B_h(\rho/l)>0\) for
\(\max_\alpha\alpha(h)<2l\). The derivative of the product of the linear zero factors in
the prescribed directions is positive, since it is a positive multiple of
\(P_0(\partial)P_0\), a sum of factorial-weighted squares. All lower derivatives vanish.
Thus if \(t_{h,l}\) evaluates a weight \(\nu\) as \(\exp(\pi i\langle\nu,h\rangle/l)\),
then
\[
 \tag{3}\label{eq:3} F[h](a)= |W_J|\,B_h(\rho/p)\,L_a(F)(t_{h,p})
\]
when the height is below \(2p\). If some root has positive value divisible by \(2p\), the
left side vanishes for \emph{every} \(F\), since each integral alternant is divisible by
the denominator and the zero has order greater than \(d\).

The advantage of leaving the base point free is that this test
satisfies a differential equation. The polynomial \(P_0\) is harmonic,
since its Laplacian would be alternating for the
perpendicular root system in degree less than that of the discriminant. It is constant in
the direction dual to \(h\). Therefore
\[
 \tag{4}\label{eq:4} \Delta F[h]=-\pi^2\|h\|^2 F[h],\qquad (Fv)[h](u)=F[h](vu)
\]
for each affine group element \(v\). The first identity uses the product rule and
invariance under affine isometries. In particular the identically vanishing tests form a
right ideal.

\subsection{Auxiliary-prime calibration}

\begin{prop}[Calibration]\label{prop:calibration}
For \(x\in W^+\) one has
\[
 \tag{5}\label{eq:5}
 C_x[h]\ge0 \text{ on }\overline A,\qquad
 C_x[h]\not\equiv0\quad\Longleftrightarrow\quad O_h\subseteq\overline{O_x}.
\]
Here \(O_h\) is the orbit with diagram \(h\).
\end{prop}
\begin{proof}
We need the sign on the whole alcove. We shall obtain it on a dense
set of regular points by varying the auxiliary prime.

In arbitrarily large characteristic \(l\) the characteristic-zero homomorphism
\(\mathrm{SL}_2\to G\) of diagram \(h\) specializes with that diagram and the same orbit
label. One may spread the homomorphism and a change of torus over a localization of a
number ring. The orbit assertion follows from good-characteristic Dynkin theory, or by
spreading the open parabolic orbit in the grading space. At all sufficiently large \(l\)
restriction along it preserves tiltings. Indeed the fundamental Weyl modules are simple
tiltings for large \(l\) and their restrictions have all weights in a fixed interval
strictly inside \((-l+1,l-1)\). The small \(\mathrm{SL}_2\) simples there are tiltings.
Extensions of tiltings are tilting, and all tiltings of \(G\) are summands of sums of
tensor products of the fundamental ones, by the multiplicity-one top weight.

For an \(\mathrm{SL}_2\)-tilting the trace at \(\operatorname{diag}(e^{\pi i/l},e^{-\pi
i/l})\) is nonnegative, and is positive precisely for nonfreeness on the raising operator.
For highest weights \(0\le m<l-1\) the trace is \(\sin((m+1)\pi/l)/\sin(\pi/l)>0\) and the
dimension is less than \(l\). For \(m\ge l-1\) the indecomposable is a summand of the
Steinberg module tensored with the tilting of weight \(m-l+1\), hence free. In general a
free graded module with operator of degree two has trace zero here.
Homogeneous lifts of a basis modulo the operator generate free strings
of length \(l\). On each string the weight values, divided by the first,
run through the full set of \(l\)-th roots of unity. A tensor with a free factor is free
for the primitive action by the invertible substitution \(D\mapsto D+D_U\) on
\(k[D]/D^l\otimes U\).

For a large prime \(l\) the regular weights for \(x\) obtained from every integral \(c\in
lA\) have the same support as that obtained from \(\rho\). To see this
directly on characters, we tensor with the tilting of dominant
highest weight in \(W_0(c-\rho)\) and project to the linkage class
of \(c\). Each Weyl numerator with input \(l y(\rho/l)\)
translates to the numerator with input \(l y(c/l)\). Indeed among the orbit of \(c\) under
the affine action at level \(l\), the unique nearest point to \(\rho\) is \(c\), by
reflecting across separating walls. All weights of the tensor factor have norm at most
\(\|c-\rho\|\) and the specified extremal weight has multiplicity one. Weyl alternation
gives the assertion also for the projected tensor product. Formula \eqref{eq:2} gives the translated
indecomposable. Interchanging the two weights gives the reverse
inclusion of supports.

Now choose \(l\) large enough also for the Achar--Hardesty--Riche equality and
\(C_x^{(l)}=C_x\). To compare coordinates, compose the rank
homeomorphism with the identification in \cite[Lemma~8.1]{AHR},
retaining the Frobenius twist on the target. For these large primes
the source is the full nilpotent cone. The resulting \(G\)-equivariant
homeomorphism \(f\) satisfies \(f(te)=t^l f(e)\). Indeed linear
functions on the twisted cone correspond to degree-two classes,
and scaling the generator of \(k[D]/D^l\) acts in degree two by
\(t^l\), the weight of the relation \(D^l\). Thus for
\(e\in\mathfrak g(h,2)\) we have
\(h(t)f(e)=t^{2l}f(e)\), placing the image in the twisted
degree-two space. For \(e\) of diagram \(h\) this is in the
corresponding orbit closure and cannot be in its boundary, since
the equivariant homeomorphism preserves orbit dimensions.

At every point \(c/l\) as above, \eqref{eq:3} and the rank-one trace calculation
give a positive value exactly in the claimed orbit range, zero otherwise. These sets of
points are dense as \(l\) varies. Continuity and real analyticity prove \eqref{eq:5}. Terms outside
\(W^+\) have zero test by left sign. The extended version follows by precomposition with a
length-zero element.
\end{proof}

By calibration and analyticity, a nonnegative sum of ordinary
columns has identically zero test only if each term does. This
property is shared by the cell ideals we shall use below.

\begin{lemma*}[Positive sums in a right ideal]
Let \(I\) be a right ideal in a finite, affine or extended affine
Weyl group algebra at parameter one. Suppose that whenever a nonnegative sum of
ordinary basis vectors lies in \(I\), each term lies in \(I\). The span
\(I^{(p)}\) of the modular basis vectors in \(I\) is a right ideal,
two-sided if \(I\) is two-sided. Moreover,
\(C_x\in I^{(p)}\) implies \(C_x^{(p)}\in I^{(p)}\).
The right module assertions hold also in the left sign module.
\end{lemma*}
\begin{proof}
Positivity of the transition coefficients gives the same property
for modular sums. A modular basis vector in \(I\) times any modular
basis vector is such a sum in \(I\), so belongs to \(I^{(p)}\).
The left action works likewise when applicable. The implication
follows from the unit diagonal of the inverse transition. Sign
projection kills some basis vectors and carries the rest to a basis,
preserving both arguments.
\end{proof}

\subsection{Strictness on singular faces}

Calibration gives a weak inequality up to the boundary. For the
passage to a face we use the symmetry of the entire column under
the stabilizer of the base point.

\begin{lem}[Strictness on a face]\label{lem:strict}
If \(F[h]\ge0\) on \(\overline A\) and \(F\) is right
\(W_J\)-invariant, then \(F[h](a)=0\) implies \(F[h]\equiv0\).
\end{lem}
\begin{proof}
The copies of \(\overline A\) obtained by reflecting in \(W_J\)
cover a neighborhood of \(a\), and right invariance and \eqref{eq:4}
preserve the sign there. Hence \(\Delta F[h]\le0\) on a ball about
\(a\). The strong minimum principle gives vanishing on the ball,
and real analyticity gives vanishing everywhere.
\end{proof}

Call an ordinary index \emph{surviving} if its coefficient is positive
and the index lies in \(W^+\). Its projection then has a distinct
leading term. Applying the lemma to the whole modular column and using
\eqref{eq:5} and positivity of the transition matrix gives
\[
 \tag{6}\label{eq:6}
 C_w^{(p)}[h](a)>0
 \quad\Longleftrightarrow\quad O_h\subseteq\overline{O_y}
 \text{ for some surviving ordinary index }y\text{ in the column}.
\]
This includes \(y=w\). No modular tilting module was moved to another characteristic.

\section{From the trace to the entire saturated lower bound}\label{sec:3}

The trace calculation singles out the degree-two part of a grading.
For the lower inclusion we must first know that the grading gives
restricted nilpotents, and then pass from degree two to the whole
saturation. Both questions depend on the largest root value of
\(h\), which we call its height.

\begin{prop}[Lower bound for a column]\label{prop:lower}
For every surviving \(y\) in the column of \(w\), the height of
\(h_{O_y}\) is less than \(2p\) and
\(D_k(O_y)\subseteq V_{G_1}(T_p(\lambda))\).
\end{prop}

\begin{proof}
For a surviving index we first show that height at least \(2p\)
would give a root of value \(2p\). In characteristic zero the
adjoint \(\mathfrak{sl}_2\)-strings contain every positive even weight up to the
largest even weight. It suffices, then, to locate the latter.

In the classical types let \(m=d-1\) be the largest weight on the
natural module \(V\), where \(d\) is the largest Jordan part. We may
suppose \(m>0\), since the zero grading is harmless.
The extreme weights \(m,-m\) give height \(2m\) in
\(\mathfrak{sl}(V)\), and the square of a highest vector gives
the same height in \(\mathfrak{sp}(V)\simeq\operatorname{Sym}^2 V\).
In \(\mathfrak{so}(V)\simeq\bigwedge^2 V\) the weight \(2m\)
occurs precisely when \(m\) is repeated. Otherwise the height is
at most \(2m-1\), but the first two vectors of a longest string
have weights \(m,m-2\), giving \(2m-2\) in the exterior square.
Thus in either case every positive even value up to the height
occurs, necessarily on a root space. The exceptional check follows below.

For \(h=h_{O_y}\) with \(y\) surviving, \eqref{eq:6} gives a strictly
positive value at the base point. The extra zero just described would
force that value to vanish by \S~\ref{sec:2}. Hence the height is less
than \(2p\).

On the whole grading space of
degrees at least 2 the restricted power vanishes. This follows by homogeneity of restricted
power on each graded part and the bracket formula for the power of a sum. All terms have
degree at least \(2p\). By \eqref{eq:3}, \eqref{eq:6} and the free-string argument, \emph{every} element in
degree 2 belongs to the support. In fact this applies to the diagram of any orbit below any
surviving label. This conclusion uses no restriction theorem at the small prime.

It remains to pass to the saturation. In good characteristic the
dense orbit in a Dynkin saturation meets degree 2. The same argument works directly for type A by the Jordan block grading. For bad
classical primes \S~\ref{sec:4} proves the assertion by explicit normal forms. Here is a criterion
that treats the exceptional bad primes by small matrices. If for \(i\ge1\)
\[
 \tag{7}\label{eq:7}
 [\,\mathfrak g(h,i),e\,]=\mathfrak g(h,i+2)
 \quad\text{for generic }e\in\mathfrak g(h,2),
\]
then the action on degree 2 by the unipotent radical of the grading parabolic has dense
image in the space of degrees at least 2, allowing \(e\) to vary. The surjectivity
conditions are open on the same irreducible affine space, so separate witnesses suffice. At
a common witness the differential of the action map from the radical times the degree-two
space is surjective, implying dominance. Closedness of rank support proves \eqref{eq:1} in this
case. We now verify the assertions about root values and
surjectivity used in this argument and treat the one remaining
exceptional grading.

\subsection{Exact exceptional checks}

The following finite calculation is part of the proof. It requires only the root systems
and their Chevalley brackets, and is implemented in \Source{verify.py}. Node numbers for
\(E_n\) have chain \(1,3,4,\ldots,n\), with \(2\) joined to \(4\). For \(F_4,G_2\) use the
orbits of the pinned fold of \(E_6,D_4\), ordered by smallest vertex in each orbit, with
the first three vertices the arms for \(D_4\).

The string decomposition of the adjoint representation imposes a
necessary condition on a nonzero tuple of simple labels in \(\{0,1,2\}\).
The nonnegative graded dimensions must decrease weakly in steps of two.
Moreover, the Cartan component of \([e,f]=h\) puts the diagram vector
in the rational span of the simple-root pairings of the degree-two
coroots. We enumerate all tuples satisfying these two conditions.

There is a further way to rule out a candidate in the simply laced
types. Section~\ref{sec:12} also uses its folded version. Suppose an
integral \(e\) in degree 2 satisfies
\([\mathfrak g_0,e]=\mathfrak g_2\) over the rationals and \(h\notin[e,\mathfrak g_{-2}]\).
The first condition gives an open orbit of the centralizer of \(h\)
in degree 2. A genuine triple would give another open orbit by the
string decomposition. The two would coincide, contradicting the
second condition. The script certifies full rank by a minor nonzero
modulo 1000003 (only a nonzero integer determinant is needed) and
nonmembership by exact rational ranks.

On the simply laced lattice with the edges \((i,j)\) ordered as in
the script, our convention is
\[
 \varepsilon(a,b)=(-1)^{\sum_i a_i b_i+\sum_{(i,j)}a_j b_i}.
\]
This is the standard bimultiplicative Chevalley sign convention, with bracket
\(\varepsilon(a,b)E_{a+b}\) for root sums and \([E_a,E_{-a}]=-a^\vee\). Indeed its
commutator sign is \((-1)^{(a,b)}\) and its value on a root paired with itself is \(-1\).
The simple generators with negatives negated satisfy the Chevalley--Serre relations. In the
fold we sum along root orbits. The pinning determines the signs
recursively by bracketing a simple vector with a vector of lower height. The roots in each
folding orbit are orthogonal. The orbit sums of the simple generators give the folded
simple triples, with the folded Cartan matrix and the Serre relations by the root strings.
The script checks every positive-root bracket magnitude against one plus the backward
string length. Consequently these integral positive-root vectors are Chevalley vectors up
to sign, by induction from the simple vectors using the root-string rule over the
rationals. Reduction uses these integral constants, with no assumption about smoothness of
a fixed group in characteristic dividing the folding order.

The table counts the initial candidates, possible gaps in the even values from 4 through
the height before the extra rejection, and candidates of height below \(2p\) in order of
the bad primes.

\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Type & Initial & Gap candidates & \(p=2\) & \(p=3\) & \(p=5\) (bad) \\
\midrule
\(G_2\) & 4 & 0 & 2 & 3 & --- \\
\(F_4\) & 21 & 0 & 3 & 8 & --- \\
\(E_6\) & 76 & 0 & 9 & 22 & --- \\
\(E_7\) & 131 & 5 & 7 & 20 & --- \\
\(E_8\) & 158 & 11 & 4 & 12 & 41 \\
\bottomrule
\end{tabular}
\end{center}

All gap candidates are rejected by the open-orbit test. For \eqref{eq:7} we compute ranks modulo
\(p\), one matrix per positive source degree with nonempty target.
Only a witness of full rank establishes surjectivity. Every failure to exhibit a witness in types E is rejected
by the characteristic-zero test. The sole remaining case is the coroot diagram of the short
root in \(G_2\) at 3. Randomized choice of a candidate in the program has no role in the
inference, since it checks each witness and asserts the entire exception list.

\subsection{\texorpdfstring{The remaining grading in \(G_2\)}{The remaining grading in G2}}

Here we can compare Jordan types on the seven-dimensional module
\(V\) and then on its tensor powers. Let \(\alpha,\beta\) be the short
and long simple roots. The dominant coroot of a short root is that of \(\gamma=2\alpha+\beta\). Its
degree-two space is the \(\gamma\)-root line and the higher spaces consist of the two long
roots of degree 3. In characteristic 3 the seven-dimensional Weyl module is simple and
tilting. One can see simplicity from its weights, the six short roots and zero, with the
short-root string of length three joining zero to the extremal weights and both string
coefficients units. All indecomposable tiltings occur in tensor powers of \(V\), since
\(\bigwedge^2 V\) is a tilting summand of \(V^{\otimes2}\) with top weight \(\omega_2\).

For \(X=e_\gamma+Y\) with \(Y\) in degree 3 the action on \(V\) has exactly the same Jordan
type as \(e_\gamma\). The grading multiplicities from \(-2\) to \(2\) are \(1,2,1,2,1\).
The short-root strings are \(3,2,2\), with all maps on consecutive terms nonzero. The
action from degrees \(-2,-1,0\) therefore has rank four, and its square has rank one by
degree. The same holds with any nonzero coefficient at \(e_\gamma\). The primitive action
then gives identical Jordan types on every tensor power. Conjugating by the grading and
dividing by the square of the parameter degenerates \(X\) to \(e_\gamma\). On each summand
the ranks of powers can only drop under specialization. Since the total ranks agree, each
summand has unchanged ranks. This proves nonfreeness on the dense open set in the
saturation whenever it holds at \(e_\gamma\). This completes the exceptional proof of
\eqref{eq:1}. The classical normal forms needed above follow next.
\end{proof}

\section{Classical rank tests and bad-characteristic geometry}\label{sec:4}

In the classical groups the normal forms needed for the lower bound
also let us read nonfreeness from a trace. For an orbit diagram \(h\)
the formal trace means evaluation at \(t_{h,p}\). We shall prove in
all classical types the stronger formula
\[
 \tag{8}\label{eq:8}
 V_{G_1}(T_p(\lambda))=\bigcup_{y}D_k(O_y)
\]
where the union runs over the surviving ordinary indices of
\S~\ref{sec:2}. It will then remain to compare the saturations in
this one column with that of its leading term.

In odd characteristic the standard Jordan classification in good
characteristic gives a rank-one subgroup construction for each
nonzero nilpotent of restricted power zero on the natural module.
Each Jordan part \(j\le p\) is realized by \(\operatorname{Sym}^{j-1}(k^2)\)
with its invariant form. Blocks of the opposite form occur in
hyperbolic pairs. This gives a homomorphism of \(\mathrm{SL}_2\)
with the usual Dynkin cocharacter on every orbit, including either
orientation of a very-even partition. For the zero orbit the
homomorphism is trivial. The homomorphism lifts to Spin by simple
connectedness.

For symplectic and special orthogonal groups, restriction along
this homomorphism preserves tilting modules by the exterior-algebra
criterion of Hague--McNinch \cite[\S\S~3.2 and 4.1]{HM}. Indeed every
exterior power of the displayed sum restricts to a sum of tensor products of tiltings. On a
block all exterior powers of degree less than \(p\) split off tensor powers, and degree
\(p\) can only give the determinant. The good-filtration criterion
applies to the duals as well, giving both filtrations.

For Spin it suffices to use \(T\otimes T^*\), which descends to a tilting of the special
orthogonal group by the central character and flag variety description. Its trace is the
absolute square of the trace of \(T\). A tensor product of two nonfree modules for the
primitive operator is nonfree, since the tensor of one short Jordan summand in each is a
direct summand of dimension prime to \(p\). Thus the same trace criterion holds for \(T\)
on Spin. In type A, including at 2, one takes the same symmetric-power blocks without
forms, and uses the minuscule exterior powers as fundamental tiltings. The resulting
homomorphism has determinant one. This proves the detection assertion in odd characteristic
and for A at every prime, giving \eqref{eq:8} by \eqref{eq:6} and the lower bound.

\subsection{Symplectic groups at 2}

In \(C_n\) the diagrams of height less than four are precisely
\[
 S_r=(2^r,1^{2n-2r}),\qquad h=(1^r,0^{n-r}),\qquad 0\le r\le n.
\]
Indeed the largest natural coordinate has double less than four. A square-zero element has
isotropic image \(U\) and, after projection by the ambient form,
is given by a symmetric map from \(U^*\) to \(U\). Thus \(D_k(S_r)\)
consists exactly of the square-zero elements of rank at most \(r\).
Indeed the image extends to an isotropic \(r\)-plane, and the degree-two
space alone gives the saturation.

The two elements in the introduction illustrate the remaining
choice. A nondegenerate symmetric form on an \(r\)-dimensional
space in characteristic two can be alternating only if \(r\) is
even. In the example the interchange matrix gives an alternating
form and the identity matrix a nonalternating one. Both cases are obtained by
taking the natural \(\mathrm{SL}_2\)-module
tensored with the multiplicity space carrying this symmetric form, plus a trivial
symplectic complement. In particular the torus weights and the indicated raising operator
are correct in both cases. The exterior powers of the natural symplectic module are
tiltings also at 2 \cite[\S~3.2.3]{HM}, and contain all fundamental tiltings among their
summands. Their restrictions are tilting by the direct-sum calculation above. This proves
trace detection for either kind of form.

\subsection{Orthogonal groups at 2}

We work on the special orthogonal matrix group using the central-isogeny argument of \S~\ref{sec:9}.
The possible complex labels at height below four are the following, with enough ones
appended to give the natural dimension \(d=2n\) or \(2n+1\).
\[
 P_s=(2^{2s},1^{d-4s}),\qquad
 Q_m=(3,2^{2m},1^{d-3-4m}).
\]
Their cocharacters in orthogonal coordinates are respectively \((1^{2s},0,\ldots)\) and
\((2,1^{2m},0,\ldots)\). There are two orientations of \(P_{n/2}\) in even type when \(n\)
is even, obtained by a sign change. This list follows from the bound on the sum of the
largest two coordinates and the parity rule for even parts.

Let \(V\) have quadratic form \(q\), polar form \(B\), and in odd dimension radical
\(kz_0\) of \(B\), with \(q(z_0)=1\). We identify the Lie algebra with
\(\bigwedge^2V\) given by
\[
 u\wedge v\ \longmapsto\ (x\mapsto B(v,x)u+B(u,x)v).
\]
In even dimension this is the alternating-matrix description. In odd dimension it gives
precisely the matrices with alternating polar block, arbitrary radical row and zero action
on the radical, as follows in a Witt basis. This is the Lie algebra of the smooth special
orthogonal group, which fixes \(z_0\).

For a bivector let \(I\) be the image of its contraction \(V^*\to V\), of even dimension
\(R\). It carries a nondegenerate alternating form inverse to the bivector. The square-zero
condition is equivalent to \(B|_I=0\). In even dimension this follows by composing
contraction with the polar isomorphism. In odd dimension write the bivector \(A+z_0\wedge
v\) on a fixed nondegenerate polar complement and identify \(A\) with its alternating
operator there. Squaring says \(A^2=0,\ Av=0\). The projection of \(I\) to that complement
is \(\operatorname{im}A+kv\), proving the assertion. In particular \(R\le n\) in even
dimension and \(R\le n+1\) in odd dimension.

If \(q|_I=0\), a symplectic basis for the contraction form gives a sum of \(s=R/2\)
disjoint long-root vectors, using a totally singular frame in a Witt basis. If
\(q|_I\ne0\), its square root is a nonzero linear functional on \(I\). Choose a symplectic
basis consisting of a pair \(u,v\) with \(q(v)=1,\ q(u)=0\), and all remaining vectors
totally singular and perpendicular to this pair. This is done by taking \(u\) dual to the
functional. If \(z_0\in I\), take \(v=z_0\). Otherwise one can take \(u=e_1,\ v=e_2+f_2\)
in even dimension, and \(u=e_1,\ v=e_2+z_0\) in odd dimension, with the remaining pairs on
unused singular coordinates. Here \(e_i,f_i\) are dual Witt vectors. The changes of basis
follow from Witt extension, or in odd dimension from the symplectic change on the polar
quotient with its unique correction preserving \(q\). In even dimension an outer isometry
can be absorbed by a change on a spare hyperbolic plane, or by interchanging \(e_2,f_2\) in
the nonsingular case. In the maximal totally singular case retain both orientations.

Thus the nonsingular case has \(R=2m+2\), and is homogeneous of degree two for the
displayed \(Q_m\) cocharacter. Place weight 2 on \(u\), weight 0 on \(v\) and weight 1 on
the other \(2m\) vectors. The singular case is homogeneous for \(P_s\). Conversely
\(D_k(P_s)\) consists of the tensors on totally singular \(2s\)-planes, including smaller
ranks and with the specified component at maximum. For \(Q_m\) the space in degrees at
least two consists of
\[
 e_1\wedge (V_0+V_1)+\bigwedge^2 V_1
\]
in the indicated grading. It has \(R\le 2m+2\). Every smaller nonsingular normal form fits
by extending its weight-one frame, with the following detail in odd dimension. When the
weight-zero complement is just the radical and \(v\ne z_0\), write \(v=z_0+e_j\) with
\(e_j\) an unused weight-one vector. This is possible for the smaller ranks. At \(R=n+1\)
the radical necessarily belongs to \(I\). The singular forms of rank at most \(2m+2\) fit
by placing one pair across weights 2 and 0 and the others in weight 1, or using just weight
1 at the smaller ranks. If the full singular rank occurs the required zero-weight Witt pair
exists. Both components fit when relevant by switching that pair. These descriptions prove
the saturation assertion, including all smaller ranks.

For trace detection the long-root pairs are simple factors of a Levi of type \(A_1^s\) up
to Weyl conjugacy. For the nonsingular pair in even dimension use the two fork roots
\(e_i-e_j,e_i+e_j\), together with the remaining disjoint pairs. Here and below the same
symbols denote the corresponding coordinate characters. In odd dimension with \(v=z_0\) use
the last short simple root and the other pairs. With \(v=e_2+z_0\) use a \(B_2\) Levi
factor and the remaining pairs. The element in that factor is the sum of a long root and a
short root, of weights 2 for the short coroot \((2,0)\). Under the simply connected
\(B_2=C_2\) identification these become a long and a short symplectic root with common
grading \((1,1)\). In the symmetric two-by-two matrix model their sum has one nonzero
diagonal and both off-diagonal entries nonzero, hence rank two. The symplectic argument
applies. Levi restriction and the tensor product theorem for tiltings under the diagonal
rank-one group therefore give the required rank-one trace test in every case. Here the
tensor product theorem used is closure under ordinary tensor products. In particular, when
two odd-orthogonal orbits give the same \(Q_m\), the support test is identical.

These descriptions finish \eqref{eq:1} and establish \eqref{eq:8} in the ranges treated in this section. For
clarity about taking unions, if \(O'\subseteq\overline O\) then \(D_k(O')\subseteq D_k(O)\)
in every characteristic. Over the integers take the closed image of the grading bundle in
the split Lie algebra. It is closed by properness, using its realization inside the product
with the projective flag variety. Its set of points in each geometric fiber is the image of
the corresponding bundle there. The inverse image of this closed set in the bundle for
\(O'\) contains its generic fiber by characteristic-zero inclusion, hence the entire bundle
by flatness. This proves the assertion. It also shows that no new closure-order assumption
at a bad prime is being used.

\section{A finite equivalence for the upper inclusion}\label{sec:5}

Even when we can describe the support in terms of a single column,
there are infinitely many columns to consider. The passage to a
finite test uses only the lower bound for each surviving term. In
particular, it applies without a rank-one criterion for freeness,
even when a piece in bad characteristic contains several orbits.

In the tests of Sections~\ref{sec:5} and~\ref{sec:10} we fix the
simply connected semisimple type and the prime. The
equivalences concern the full dominant weight lattice \(P^+\) of
each simple factor, with central torus characters omitted. By
\S~\ref{sec:9} these tests suffice for products and central quotients.
Our proof of the converse uses the full dominant lattice. We draw no such
conclusion from equality restricted to the weights of a given quotient.

Let \(\mathcal H=\mathbb C[\widetilde W]\) at parameter one and \(\mathcal H_U\) the span
of the ordinary basis elements in an orbit downset \(U\). This is a two-sided ideal. We
give the argument of Tang \cite[\S~4]{Tang} for the following generation result, deriving
it from Xi \cite[Theorem~3.1]{Xi1} and the equal-parameter asymptotic algebra.

\begin{generation}
The ideal \(\mathcal H_U\) is generated as a two-sided ideal by the \(C_v\) for \(v\) in a
finite standard parabolic and in \(U\).
\end{generation}

\begin{proof}
Xi's theorem gives generation for the asymptotic multiplication.
To pass to ordinary multiplication we work on a single two-sided
cell layer, modulo strictly smaller cells. On this vector space
the asymptotic multiplication \(*\) has a unit and the ordinary
specialized multiplication \(\mu\) satisfies
\[
 \mu(x*y,z)=x*\mu(y,z),\qquad \mu(x,y*z)=\mu(x,y)*z.
\]
These are the equal-parameter mixed associativity identity and its opposite, restricted to
the cell by the \(a\)-function order and equal-value property. Thus \(\mu(x,y)=x*d*y\) with
\(d=\mu(1,1)\). By Xi the finite parabolic subspaces generate for \(*\).
The point is that we can invert the compression of the intervening
element on each of these subspaces.

Indeed, by parabolic compatibility of the \(a\)-function each such
subspace is a sum of finite asymptotic cell algebras, with unit
\(e_i\), say. For ordinary multiplication it is a quotient of nested
ideals of a finite complex group algebra and hence also has a unit
\(u_i\). The formula for ordinary multiplication says precisely that
\(u_i\) inverts \(e_i*d*e_i\) in that subalgebra. An expression
\(1=\sum b_i*e_i*c_i\), with repetitions allowed, now gives
\[
 x=\sum_i\mu\bigl(x*b_i*u_i,\ \mu(e_i,u_i*c_i)\bigr).
\]
This proves generation for ordinary multiplication on the layer,
and induction on the cell order gives the assertion. Adjoining
the length-zero elements passes to the extended group, since they
preserve the labels.
\end{proof}

We next bound the translations on either side of a finite generator.
Let \(Z=\mathbb C[P]^{W_0}\) inside \(\mathcal H\) via translations and let
\[
 \mathcal B=\left\{u\sum_{i\in I}\omega_i:u\in W_0,\ I\subseteq\{1,\ldots,\operatorname{rank}G\}\right\}.
\]
The monomials \(e^\eta\), \(\eta\in\mathcal B\), generate
\(\mathbb C[P]\) over \(Z\). We give the reduction about an arbitrary
center \(c\in E\) for later use. For an exponent \(\gamma\) let
\(d=u(\gamma-c)\) be dominant. If
\(\langle d,\alpha_i^\vee\rangle>1\), put \(\omega=u^{-1}\omega_i\).
In the product of \(e^{\gamma-\omega}\) with the orbit sum of
\(\omega\), the term \(e^\gamma\) occurs once and is uniquely
farthest from \(c\). Indeed \(d-\omega_i\) is dominant, strictly
so at \(i\). Its pairing with the orbit of \(\omega_i\) is maximal
only at \(\omega_i\), since ties on reflecting to dominance come
from its wall reflections, all of which fix \(\omega_i\).
The exponent \(\gamma-\omega\) itself is nearer to \(c\) since
\((d-\omega_i,\omega_i)\ge0\). Solving for \(e^\gamma\) therefore
reduces the distance strictly. A bounded ball contains only finitely
many lattice points, so we reach exponents with every simple
pairing of \(d\) at most one. For \(c=0\) these pairings are
integers, giving exactly \(\mathcal B\).

Combining this observation with finite parabolic generation and
applying the left sign idempotent \(e_-\) of \(W_0\) and the right
averaging idempotent \(e_J\) of \(W_J\), we obtain
\[
 \tag{9}\label{eq:9}
 e_-\mathcal H_U e_J
 \text{ is generated over } Z\text{ by }
 e_-t_\eta C_v u t_\theta e_J
 \quad (\eta,\theta\in\mathcal B,\ u\in W_0)
\]
with \(v\) as in finite parabolic generation. Indeed finite factors on the far left can be
absorbed by the sign, and the central factors on both sides can be moved outside. The
lengths of the two translations are at most \(H\) each, by the formula
\(\ell(t_\eta)=\sum_{\alpha>0}|\langle\eta,\alpha^\vee\rangle|\). Every finite standard
parabolic has at most \(N\) positive roots, since the projection of its reflection group to
\(W_0\) is injective and maps its reflections to finite reflections. Thus
\(\ell(v),\ell(u),\ell(w_J)\le N\).

In the left sign module the longest length \emph{before} left projection in \eqref{eq:9} is at most
\(B=2H+3N\). Projection sends a standard term to the signed shortest member of its finite
left coset, and the projected canonical elements are unitriangular. Consequently the
expansion of \eqref{eq:9} uses only
\[
 \tag{10}\label{eq:10} e_- C_x,\qquad x\in\widetilde{\mathcal D}_J,\quad O_x\in U,\quad \ell(x)\le B .
\]
The tilde allows the extended group. The descent assertion follows by right invariance, as
in \S~\ref{sec:2}. The label assertion follows from membership in the ordinary based ideal before
projection. One can keep just the indices actually occurring in \eqref{eq:9}.

For a closed subset \(D\) of the rank cone let \(\mathcal T_D\) be the complex span
of characters of indecomposable tiltings supported inside \(D\). It is an ideal of the full
invariant character ring. Indeed tensoring by any tilting preserves that support bound for
every summand, and tilting characters form a vector-space basis by dominance triangularity.
In particular if an indecomposable character belongs to this ideal its support is inside
\(D\). The map \(L_a\) ignores left sign projection and right averaging, and
\[
 \tag{11}\label{eq:11} L_a(fF)=\psi_p(f)L_a(F),\qquad
 f\in Z,\quad\psi_p(e^\eta)=e^{p\eta}.
\]
This follows by bringing a Weyl-invariant sum of translations through the alternant.
Neither division by a stabilizer in \(k\) nor a tensor-filtration claim about Frobenius
twists is involved.

\begin{bounded}
For a simply connected simple type and \(p\) on the full \(P^+\), \eqref{eq:HC} is equivalent to the
upper inclusion for every weight with \(\ell(w)\le B\).
\end{bounded}

\begin{proof}
Assume the upper inclusions in the stated range. We first pass from
modular columns to the ordinary elements needed for generation.
For every admissible \(a,x\) of length at most \(B\), we claim that
\[
 \tag{12}\label{eq:12} L_a(C_x)\in\mathcal T_{D_k(O_x)}.
\]
We argue by induction on length. By \eqref{eq:2} and the hypothesis
the containment holds for \(C_x^{(p)}\). For every
surviving lower term \(C_y\) of its expansion, the lower bound of \S\S~\ref{sec:2}--4 and the assumed
upper bound give \(D_k(O_y)\subseteq D_k(O_x)\), without needing reflection of the closure
order from \(k\) to characteristic zero. The induction hypothesis
therefore allows us to subtract each lower term. Extended
elements are covered since \(x=x'\omega\) changes the input to \(\omega a\) and keeps
length and label.

For arbitrary \(w\), take \(U=\{O:O\subseteq\overline{O_w}\}\). By \eqref{eq:9}--\eqref{eq:12} and
specialization of saturation inclusions,
\[
 L_a(C_w)\in\mathcal T_{D_k(O_w)} .
\]
The virtual character on the left has the Weyl character of \(pwa-\rho\) as its unique top
term in the triangular ordering by length within the given affine block. Equivalently
invert the unitriangular transition on the projected \(J\)-invariant bases in the affine
component of \(w\). By \eqref{eq:2} the coefficient of \(\operatorname{ch}T_p(\lambda)\) is exactly
one. The coordinate-subspace property of \(\mathcal T_D\) proves the upper bound. Necessity
is immediate.
\end{proof}

There is a smaller exact test. For each eligible \(a\) and principal
downset we need only the indices actually occurring in the canonical
expansions in \eqref{eq:9}, together with those obtained by closing
this list downwards under surviving positive modular-to-ordinary
transitions in each fixed component and face. Length strictly drops at every proper step. It suffices to check the
upper bounds there, by the same induction. Among the resulting weights with \emph{the same}
\(D_k(O_x)\) keep just the minimal elements for coordinatewise order on fundamental-weight
coefficients. Indeed \(T(\mu+\nu)\) is a summand of \(T(\mu)\otimes T(\nu)\) for \(\nu\)
dominant, by top multiplicity one. The resulting smaller list is sufficient and is
necessary as a sublist of the proposed theorem. No assertion of computational tractability
of the largest lists is implicit here.

A second form can dispense with modular-column calculations.
For each \(a,U\) as above let \(D=D_k(O)\) for the maximal label
of \(U\). The equivalent condition is that \emph{the images under
the character map of the generators in \eqref{eq:9} belong to
\(\mathcal T_D\)}. Necessity follows from \eqref{eq:12} and
sufficiency from \eqref{eq:11} and the coefficient-one argument. These are finite tests in the
ordinary group algebra followed by expansion of finitely many
elements of the complexified character ring in the tilting basis
and by rank tests.

\section{\texorpdfstring{Classical types \(B,C,D\) in characteristic two}{Classical types B,C,D in characteristic two}}\label{sec:6}

Two tests on real faces will determine both the ordinary label and
the support without appealing to \S~\ref{sec:5}. The first detects
an orbit in the closure of the leading orbit. The second excludes
an orbit from the closure of every surviving term.

Let \(\Gamma\) be a set of mutually disconnected simple roots of a
Levi, up to finite Weyl conjugacy. Let \(h_\Gamma\) be the dominant
representative of the sum of their coroots. The corresponding
complex nilpotent is a sum of nonzero raising operators of these
factors.

For the positive test, suppose \(\Gamma\) is a subset of the given simple roots and each of
its simple coroot pairings with \(z\) is less than one. Then
\(O_{h_\Gamma}\subseteq\overline{O_w}\). In fact at a sufficiently large prime \(l\), with
any integral regular input in \(lA\), the shifted simple pairings at the output are
integers in \([1,l-1]\). The highest-weight Levi summand in the restriction has these
simple highest weights minus one. It exists by Levi restriction and the top weight, or by
taking the highest central-weight slice. Its dimension is prime to \(l\) and it is nonfree
on the sum. The large-prime equality now gives the assertion. The
argument works at any spacing, including a single simple root.

For the negative test we allow the point to move to a face of an
earlier alcove. Suppose a strictly dominant real \(z'\) satisfies
\[
 \tag{13}\label{eq:13} \lfloor\langle z',\alpha^\vee\rangle\rfloor
 \le\lfloor\langle z,\alpha^\vee\rangle\rfloor\qquad(\alpha>0).
\]
Suppose also that every finite Weyl translate of \(\Gamma\) has at least one root with
integral coroot pairing at \(z'\). Then \(C_w^{(p)}[h_\Gamma]\equiv0\) for every
coefficient prime.

\begin{proof}[Proof of the negative test]
The reason to move to this face is that its stabilizer pairs off
the terms of an alternating sum. Let \(xA\) be the far-side alcove
at \(z'\). By \eqref{eq:13} its index is a reduced prefix. The element
\(F=C_x^{(p)}\) is invariant on the right under the affine stabilizer
of \(x^{-1}z'\). For the cancellation we can take \(F\) to be any
element with this invariance.

Choose \(u\in W_0\) with \(u\sum_{\beta\in\Gamma}\beta^\vee=h_\Gamma\)
and let \(\Gamma'=u\Gamma\). The hypothesis ranges over all Weyl
translates, so we are free to make this choice. Orthogonality gives
\(\beta(h_\Gamma)=2\) for every \(\beta\in\Gamma'\). At auxiliary level
\(l\), we evaluate the numerator for a regular integral input
\(c\in lA\) on the family
\[
 t^\beta=\exp(2\pi i/l)\quad(\beta\in\Gamma').
\]
The preceding choice of roots ensures that \(t_{h_\Gamma,l}\) lies
in this family. We work on the component through that point. Grouping
the full alternating sum by the finite part \(\tau\) of \(\sigma v\),
where \(\sigma\in W_0\) comes from the alternant and \(v\) is a term
of \(F\), makes the cancellation visible. For fixed \(\tau\), some
\(\beta\in\Gamma'\) has \(\gamma=\tau^{-1}\beta\) with integral
pairing at \(x^{-1}z'\). Indeed the affine pullback changes the root
by a finite Weyl action and the pairing by an integer. The affine
reflection \(r\) in that level fixes \(x^{-1}z'\), so right invariance
gives equal coefficients in each pair
\[
 (\sigma,v)\ \longleftrightarrow\ (s_\beta\sigma,vr).
\]
The finite part stays \(\tau\), the sign reverses, and the exponent \(l(\sigma v)(c/l)\)
changes by an integer multiple of \(l\beta\) as one sees directly. If \(\sigma v=t_d\tau\)
and \(r=t_{j\gamma}s_\gamma\), the new translation is \(s_\beta d-j\beta\). Thus the
monomial does not change. This fixed-point-free involution proves that the numerator vanishes.

To divide by the Weyl denominator it suffices that it be generically
nonzero on the indicated component. A root constant
there must be in the span of \(\Gamma'\), the translated disconnected Levi subsystem, and
hence is one of its roots up to sign. None takes value one.
The quotient is regular after division, so it too vanishes at
\(t_{h_\Gamma,l}\). Formula \eqref{eq:3} and
density give \(F[h_\Gamma]\equiv0\).

By \eqref{eq:4} and calibration the kernel of the test satisfies the
right ideal lemma of \S~\ref{sec:2}. Thus vanishing passes to every
modular summand under successive right multiplications by \(1+s\).
Along a reduced suffix from \(x\) to \(w\) the leading coefficient
is one. This excludes the orbit from every surviving ordinary
closure by \eqref{eq:5}, without a lattice point on the prefix face.
\end{proof}

\subsection{The formulas}

In the usual orthogonal coordinates replace the last entry of \(b\) by its absolute value
in type D, remembering whether a sign was changed. Read the entries in \emph{increasing}
order \(b_1<\cdots<b_n\) for the rest of this section only. They differ by integers and
consecutive gaps are at least one. In C they are positive integers, in B positive integers
or positive nonintegral half-integers, and in D nonnegative integers or positive
nonintegral half-integers. Let \(M\) be the maximum number of disjoint adjacent pairs at
distance one. It is the sum of the floors of half the lengths of the runs of consecutive
entries. Write \(M'\) for the analogous count after removing the smallest entry.

\begin{itemize}
\item In C the label is \(S_R\), where \(R=2M+1\) if \(b_1=1\) and its run has odd length,
and \(R=2M\) otherwise.
\item In B the label is \(P_M\) if \(b_1>1/2\), and \(Q_{M'}\) if \(b_1=1/2\).
\item In D the label is \(Q_{M-1}\) if the first two entries are \(0,1\), and \(P_M\)
otherwise. For a maximal \(P_{n/2}\) use the orientation of the pairs of differences in the
absolute-value chamber, undoing the remembered sign change. The case with \(b_1=0\) and a
perfect matching necessarily has the fork pair and uses \(Q\).
\end{itemize}

Here the names denote complex partitions. The actual supports are exactly their saturations
in \S~\ref{sec:4}.

In C a short-root pair of coordinates gives two parts of size two and a last long simple
root contributes one. In B,D a long-root pair gives two parts of size two, and a short
simple root in B or both fork roots in D give a part of size three with the remaining
dimension filled by ones. These assertions follow by adding the coroots of the commuting
simple factors on the natural representation. The positive test applied to a maximizing set
of disjoint pairs therefore gives all the claimed lower labels. For C with the extra
singleton and B with the short root, reserve the smallest entry. For D with the fork pair
match \(0,1\) first, possible in a maximum matching. A signed change of chamber in D
corresponds to the diagram automorphism throughout the argument.

For the converse the following are the coroot pairings to use in \eqref{eq:13}, with \(z_i=b_i/2\).
All types have \(z_j-z_i,z_j+z_i\) for \(j>i\). C adds \(z_i\) and B adds \(2z_i\). A short
pair in C or a long pair in B,D can be moved to any signed coordinate pair subject to the
type D parity. A test on \(P_s\) needs \(s\) disjoint difference or sum roots. The \(Q_m\)
test in B uses \(m\) such pairs and one unpaired short root. In D it uses \(m\) such pairs
and the fork, which requires \emph{both} signs on an additional pair.

\subsection{Two real-face constructions}

We want many signed pairs to have integral pairing while preserving
the prefix inequalities \eqref{eq:13}. The first construction places
selected entries on equally spaced levels and interpolates between
them. A largest set of entries mutually separated by at least two
has size \(n-M\), since a run contributes the ceiling of half its
length. Successive selected positions have \(z\)-gaps at least one.
We give them levels
\[
 L,\ L+1,\ldots,L+k-1,\qquad k=\text{number selected},
\]
where \(L\) is zero, one half or one and is at most the first
selected \(z\). In each gap, including the one above the last selected
entry, an unselected position receives the preceding level plus a
fraction in \((0,1/2)\). These fractions increase strictly within
each gap, but every fraction in one gap exceeds every fraction in
a later gap. Disjoint small open subintervals give such a choice.

In the applications either the first entry is selected or just one
entry precedes the selection and \(L=1\) or \(1/2\). In the latter
case this entry receives a positive value below \(L\), at most its old
value. We regard it as lying in the gap after \(L-1\), with offset
larger than all later fractions. For \(L=1\) we take the value
\(1/2\). For \(L=1/2\) the offset from \(L-1\) exceeds \(1/2\), as is
allowed in this first gap.

All assigned coordinates are at most the old ones since the
original gaps are at least \(1/2\). This proves the sum and single-coordinate inequalities.
For differences, if two assigned endpoints enclose selected levels from \(a\) through
\(b\), their difference is less than \(b-a+1\), since for two unselected endpoints in
different gaps the earlier fraction is larger. If no selected level is enclosed their
difference is less than one. The old endpoints span at least \(b-a\), proving \eqref{eq:13}. Zero is
allowed only for the smallest D entry.

Any signed pair with both positions selected now has integral pairing. Hence at most
\(n-k\) disjoint pairs can avoid integrality. The following choices give the asserted
bounds.

\begin{itemize}
\item In C, if \(b_1\ge2\) we start at the smallest entry with
\(L=1\). If \(b_1=1\) and the first run has even length, we select
its even positions with \(L=1\). In either case a single long root
also needs an unselected coordinate, so at most \(2M\) parts of
size two can survive. For an odd first run beginning at 1, starting
at the smallest entry with \(L=1/2\) allows at most \(M\) pairs and
one singleton.
\item In D, starting at the smallest entry with \(L=0\) bounds the
number of pairs by \(M\). The fork
consumes an additional pair, so \(m+1\le M\) is necessary for \(Q_m\).
\item In B, if \(b_1\ge1\) we start at the smallest entry with
\(L=1/2\), giving \(s\le M\) for \(P_s\).
To exclude all \(Q_m\) we use \(z'_j=j/2\). The entries and differences can only
decrease, and every short-root pairing \(2z'_j\) is integral.
\item In B with \(b_1=1/2\) we omit the first entry from the
selection and begin at the second with \(L=1/2\). There are \(n-1-M'\) selected positions. The short root needs an unselected
position because \(2L\) is integral. Thus \(m\le M'\) for \(Q_m\), and \(s\le1+M'\) for
\(P_s\). These are exactly the upper bounds needed for containment in the closure of
\(Q_{M'}\). If there are no remaining entries the assertion is immediate.
\end{itemize}

Counting pairs alone leaves two questions in type D. Can both
signs on a fork avoid integrality, and which orientation can occur
in a perfect matching? To answer them we use the ascending coordinates
\[
 x,\ 1-x,\ 1+x,\ 2-x,\ 2+x,\ldots,\qquad 0<x<1/2 .
\]
For D with \(b_1>0\), take \(x=1/4\). This works directly for D since \(z_1\ge1/4\) and
successive gaps are at least \(1/2\), with equality allowed. For D with \(b_1=0,b_2\ge2\),
take again \(x=1/4\). All endpoints from the second on are at most the old endpoints, and
each sum involving the first is at most the old sum since \(z_j\ge j/2\) for \(j\ge2\).
First-to-other differences decrease. This proves \eqref{eq:13}. In D the two signs on a fork cannot
both avoid integrality with the alternating fractions. Moreover for \(n\) even each
avoiding perfect matching has an even number of sum roots. Indeed there are equally many
coordinates of residues \(x,-x\). Equal-residue pairs require a sum, opposite-residue pairs
a difference, and the number of equal-residue pairs is even. This excludes the other
orientation of the very-even partition.

This exhausts the labels of height less than four. In the ordinary closure order the
\(S_r\) form a rank chain, the \(P_s\) form a rank chain up to the two maximal
orientations, and \(Q_m\) contains \(P_s\) for \(s\le m+1\) and \(Q_j\) for \(j\le m\).
These statements follow directly by dominance of the partitions, or by the indicated Levi
degenerations. Thus every surviving ordinary label is below the stated one. The positive
tests show that the stated label is below \(O_w\). Since \(w\) itself survives, equality
follows. Now \eqref{eq:8} proves \eqref{eq:HC} at 2 in all three series.

\section{The exceptional rank-two group}\label{sec:7}

The negative test also applies in type \(G_2\). At the two smallest
primes a single prefix will exclude the short-root orbit for a
whole range of highest weights. At 3 one must also account for
the splitting of the short-root stratum.

In this section only, let \((a,b)\) be the dominant coefficients,
short node first. The complex orbit order is a chain from zero
through the long-root orbit, the short-root orbit,
the subregular orbit and the regular orbit. The nonzero heights are \(2,3,4,10\). We use
the small orbit classification in Hesselink \cite{Hes} in the following form. The only
split stratum is the short-root stratum at 3, whose larger orbit has a representative
\(e_{21}+e_{32}\) in root coordinates. Its smaller orbit is the short root. The closure of
the larger contains both six-dimensional orbits. The subregular has representative the sum
of the two long simple roots of the long \(A_2\) subsystem. The regular has a block of size
4 in characteristic two on the octonions, and a block of size 7 in odd characteristic. The
subregular has a block of size 3. Thus for \(p=2,3,5\) the restricted cone ends at the
short, subregular, subregular strata, respectively. The assertion for the short-root
stratum at 3 also follows by \S~\ref{sec:3} and homogeneity of restricted power. In odd
characteristic the seven-dimensional summand of the octonions is the module used in \S~\ref{sec:3}.

At 2 or 3 the following short-root exclusion will be useful. If \(a\ge p-1\) then
\(T(a,b)\) is free at the short root. It suffices to treat \(T(p-1,0)\) by tensor
monotonicity. Number the affine node 0 and the short and long nodes 1 and 2. In simple
pairing coordinates at level one the reflections are
\[
 s_0(x,y)=(1-x-3y,y),\qquad s_1(x,y)=(-x,y+x),\qquad
 s_2(x,y)=(x+3y,-y).
\]
The far-side words for \((p-1,0)\) at 2 and 3 are \(012121012\)
and \(01212101\). Indeed, acting in the displayed order on
\((1,1/p)+\epsilon(1,1)\) crosses a violated simple wall at each
step and ends in \(A\). The
common prefix ends in \(101\), the longest element on \(\{0,1\}\). Its stabilized vertex
\((0,1/3)\) has integral pairings on all short coroots, whose positive forms are
\(x,x+3y,2x+3y\). The proof of the negative test in \S~\ref{sec:6}
therefore applies directly to this prefix with \(\Gamma\) a single
short root. Taking \(u\Gamma\) with dominant coroot in the torus
calculation gives vanishing of the trace. Short simple-root restriction is tilting by the Levi
theorem, proving freeness.

At 2, if \(a=0\) the positive simple-root test supplies the short label. If \(a>0,\ b=0\)
it supplies the long label and the exclusion just proved rules out the short one. If both
are positive the Steinberg summand argument gives support zero. The lower theorem and the
indicated orbit order prove equality in all cases.

At 3 the seven-dimensional module and its second exterior power supply the two fundamental
tiltings as summands. In particular \(T(0,1)\) is free on the subregular representative.
Indeed under the long \(A_2\) the seven has natural, dual natural and trivial summands
(also immediate by grouping the three weight cosets modulo the long-root lattice). Thus the
Jordan form there is \(3,3,1\). The second exterior power is free, since its mixed products
have a free factor and the two individual exterior squares split off free tensors. If
\(b\ge1\) this rules out subregular support. If \(a\ge2\) the short-root exclusion already
rules it out. In these cases use the short simple root for \(a<2\), the long one for
\(b<2\) when \(a\ge2\), and the Steinberg argument when both are at least two. For the two
remaining weights \((0,0),(1,0)\) the words are \(012,01212\). Both have unique reduced
expression by the braid lengths \(3,6,2\) on \(01,12,02\). They are in the subregular cell
by the ordinary unique-expression characterization (equivalently strip successive letters
along the dihedral strings to reach a simple reflection of \(a\)-value one). Thus \eqref{eq:1}
supplies the whole restricted cone.

For \(p\ge5\) the finite affine parabolics have ordinary and modular canonical bases equal.
Here the only nontrivial rank-two input beyond type A is the finite dihedral group
\(I_2(6)\), with exceptional primes 2 and 3, as in the finite calculations of Elias--Jensen
\cite[appendix by Gibson]{EJ}. For an ordinary downset ideal \(I\)
the two-sided ideal \(I^{(p)}\) of \S~\ref{sec:2} thus contains the
generators of \S~\ref{sec:5}. Hence \(I^{(p)}=I\), and each modular
column indexed in the downset lies in it. At \(p\ge5\) the seven is
again simple by the short strings, and its exterior square again
supplies the second fundamental tilting.
On the subregular rank-one group the seven restricts as two three-dimensional simple
tiltings and a trivial. On the regular rank-one group, needed only for \(p\ge7\), all its
weights have absolute value at most six. A regular homomorphism for \(p\ge7\) exists by the
good-characteristic optimal \(\mathrm{SL}_2\) theorem for restricted nilpotents (see
McNinch \cite{McN}). The restriction is tilting by the small composition factors, and
exterior squares split. Root orbits use Levi restriction. Hence \eqref{eq:6} detects every possible
orbit and proves \eqref{eq:HC}.

\section{The sign projection and coefficient ideals}\label{sec:8}

The argument for the larger primes in the preceding section used
equality of two bases in finite parabolics. For the support problem
we can often get by with less. Only the terms surviving the sign
projection matter, and we may group all columns whose surviving
terms satisfy a given orbit bound. Right translation makes the
resulting spaces into ideals.

At parameter one we identify the extended left sign module with
\(R=\mathbb C[P]\) by
\[
 1\otimes t_\nu u\longmapsto\det(u)e^{u^{-1}\nu}.
\]
Translation on the right is ordinary monomial multiplication. The finite right action is
signed inverse Weyl action. For an ordinary downset \(U\) write \(\pi\) for this projection
and let \(I_U=\pi(\mathcal H_U)\). Let \(K_U^{p}\) be the span of the projected modular
basis elements whose projected ordinary expansion is supported in \(U\). Then
\[
 \tag{14}\label{eq:14}
 K_U^{p}\subseteq I_U,\qquad
 K_U^{p}\cap K_V^{p}=K_{U\cap V}^{p}.
\]
Indeed \(I_U\) is spanned by a subset of the ordinary sign basis,
so the right ideal lemma of \S~\ref{sec:2} makes \(K_U^p\) a right
submodule as well. These are therefore Weyl-stable ideals. The
intersection identity holds because the spans are coordinate subspaces in the \emph{same}
modular basis. The ideals are stable under the finite center acting by scalars on \(P/Q\),
since each basis element is supported in one such grading. These arguments do not require
\(p\) prime to the finite center.

If \(C_v^{(p)}\) in a finite parabolic has full ordinary expansion
in \(U\), the two-sided assertion of the same lemma places
\(\mathcal H C_v^{(p)}\mathcal H\) in \((\mathcal H_U)^{(p)}\).
Its projection lies in \(K_U^p\). In particular this applies to
\(C_v^{(p)}=C_v\) with label in \(U\).

\subsection{Type A at every coefficient prime}

In type A a longest element supplies a generator in each finite
cell, giving a short proof at every prime. By \S~\ref{sec:5} it suffices
that the finite
parabolic intersections with an ordinary downset ideal be generated as finite two-sided
ideals by permitted elements. Each finite parabolic is a product of symmetric groups. Its
intrinsic ordinary cells are indexed by Robinson--Schensted shapes, each giving one simple
matrix block in the exact layer. Each cell meeting the ambient downset lies wholly in it,
since finite cell equivalences give ambient equivalences. A longest element reversing
successive blocks of the conjugate shape lies in that cell by row insertion. Its Schubert
variety is smooth, so its modular and ordinary canonical elements agree at every prime. Its
nonzero class in the simple exact layer generates that layer as an ideal. Induction from the lower
finite cells proves the assertion, with products for reducible
parabolics. Thus the full ordinary
downset is generated by permitted elements, and positivity gives the comparison as in \S~\ref{sec:7}.
Together with \eqref{eq:8} this recovers \eqref{eq:HC} for A, including singular weights. The chain
description of the ordinary label is not needed for this argument.

\section{Passing to reductive groups}\label{sec:9}

The character arguments use the full weight lattice of a simply
connected group. To apply them to a quotient we must compare the
restricted cones even when the differential of the covering map
fails to be an isomorphism.

For a central isogeny \(f:\widetilde G\to G\) the flag varieties and the corresponding
pulled-back line bundles agree. Pullback preserves both filtrations and indecomposability,
since the map on algebraically closed points is surjective. The differential identifies
restricted cones homeomorphically on points even if the kernel is not smooth. Here are
details independent of type.

The Lie algebra of the diagonalizable kernel embeds as a restricted algebra in a torus and
has no nonzero restricted nilpotents. Any two lifts differ by a central element, so
restricted lifts are unique. Let \(X\in\mathfrak g\) be restricted nilpotent. Choose
compatible maximal tori and root subgroups. A central isogeny induces isomorphisms on root
subgroups, so the image \(L=df(\operatorname{Lie}\widetilde G)\) contains every root space.
It is a restricted ideal, since it is stable under all group points and hence under
differentiation. The quotient \(\mathfrak g/L\) is a restricted quotient of the Lie algebra
of a torus. Frobenius on a toral Lie algebra is bijective semilinear, and on any stable
subspace is surjective by dimension. Thus the quotient has no nonzero restricted
nilpotents. This places \(X\) in \(L\).

A linear section into \(\operatorname{Lie}\widetilde G\) gives a
lift \(Y\) of \(X\). Then \(Y^{[p]}\in\ker df\), where Frobenius is
again bijective. Subtracting the unique restricted root of this
power in the central kernel gives the required restricted lift.
It depends continuously on the point, since inverse Frobenius is
a homeomorphism. This proves the assertion.

The map is an isomorphism on the positive grading spaces, so it carries the indicated
saturations to their counterparts. For a simply connected cover times a central torus take
the exterior tensor product of the factor tiltings and a character. A sum of primitive
operators on this product is free precisely when some factor is free, by the argument in
\S\S~\ref{sec:2} and 4. Thus supports multiply and transport by \(df\). This proves descent of the
support formulas, including for mixed products and nonsmooth central quotients. In
particular full-lattice sufficiency descends. The proof of the
converse in \S~\ref{sec:5} uses the whole weight lattice of the
cover, including after the change \(a\mapsto\omega a\).

\section{A finite character test for singular blocks}\label{sec:10}

In the simply connected case, the argument of \S~\ref{sec:5} kept
the face fixed. Allowing the base point to vary absorbs the right
translations and gives a sharper bound on the weights. The characters
to be tested can be constructed entirely from finite \emph{ordinary}
parabolic data. To apply the test we must still decide whether
they belong to the prescribed tilting character ideals.

Define \(\operatorname{Alt}(e^\nu)=\mathcal A(\nu)\), extended linearly. For a maximal
finite standard affine parabolic \(W_I\), a member \(v\in W_I\) and \(\eta,\xi\in\mathcal
B\) of \S~\ref{sec:5}, form
\[
 \tag{16}\label{eq:16}
 Z_{v,\eta,\xi}=
 \frac{1}{\mathcal A(\rho)}
 \sum_{x=t_{\delta_x}u_x\in W_I}
 [x]C_v\,\det(u_x)\,\mathcal A\bigl(\xi+p u_x^{-1}(\eta+\delta_x)\bigr).
\]
Here \([x]C_v\) is just the ordinary finite Kazhdan--Lusztig coefficient at 1. The
subscript \(I\) need not be retained on this expression. Only one copy of each repeated
\(v\) is needed.

\begin{criterion}
For a fixed simply connected simple factor and prime on the full \(P^+\), \eqref{eq:HC} holds if and
only if
\[
 \tag{17}\label{eq:17}
 Z_{v,\eta,\xi}\in\mathcal T_{D_k(O_v)}
 \quad\text{for every triple in (16)}.
\]
\end{criterion}
For labels that have height at least \(2p\) in this test, use the definition of \(\mathcal
T_D\) by support contained in \(D\), equivalently in its intersection with the rank cone.
The actual dominant weights in \eqref{eq:HC} never have such labels.

\begin{proof}
The benefit of treating the integral bases together is that their
contribution becomes an arbitrary monomial multiplier before
alternation. For a downset \(U\), let \(\pi\) be the coefficient
projection of \S~\ref{sec:8}. At the given prime, with no regularity
assumption, consider the following space of characters with complex
coefficients.
\[
 \mathcal L_U=\mathcal A(\rho)^{-1}\operatorname{Alt}\big(R\psi_p(\pi\mathcal H_U)\big).
\]
It is the span of all \(L_a(F)\) with \(F\in\mathcal H_U\) as the integral base \(pa\)
varies over the closed fundamental alcove at level \(p\). In fact
\[
 \operatorname{Alt}\big(e^\xi\psi_p(\pi F)\big)
    =\sum_{x}f_x\mathcal A(p x(\xi/p)).
\]
This follows by moving the finite part of \(x\) through the alternant. An arbitrary
\(\xi/p\) can be written \(g a\) with \(g\in W\). Replacing \(F\)
by \(Fg\) and absorbing the scalar \(|W_J|\) therefore accounts for
the full multiplier space \(R\), spanned by the monomials \(e^\xi\).
Conversely these expressions include all \(L_a\).

By finite parabolic generation \(\pi\mathcal H_U\)
is spanned by right group translates of \(\pi(t_\eta C_v)\), first with arbitrary \(\eta\in
P\) and \(O_v\in U\), since the sign absorbs the finite left
factors. The generation argument over the center in \S~\ref{sec:5}
reduces \(\eta\) to \(\mathcal B\). Right translations can be absorbed
in \(e^\xi\) and right finite factors moved through the alternant with their signs. The
invariant central multipliers pull out as invariant characters after applying \(\psi_p\).
The same argument over the invariant ring now reduces \(\xi\) to
\(\mathcal B\). This
proves that \(\mathcal L_U\) is generated \emph{as a character ideal} by \eqref{eq:16} with \(O_v\in
U\). This proof uses the entire set of integral bases together and requires no Morita
equivalence at the small prime.

If \eqref{eq:HC} is true, the induction proving \eqref{eq:12} applies at every length. Projecting any
\(F\in\mathcal H_U\) by \(e_-,e_J\) leaves its \(L_a\) unchanged and expresses the image
using just the admissible \(C_x\) with labels in \(U\). Thus \(\mathcal L_U\) lies in the
tilting ideal with the required bound for each principal \(U\), proving \eqref{eq:17}. Conversely
\eqref{eq:17} and the ideal property give this containment. For
\(U=\downarrow O_w\), the coefficient of the desired tilting
character in \(L_a(C_w)\) is one, as in \S~\ref{sec:5}. This proves
\eqref{eq:HC}.
\end{proof}

\subsection{A bound in the dominance order}

The two exponents in the generators above can be reduced in
different translates of a Weyl polytope. We first describe the
region this will give for the highest weight. We write
\(b\preceq_{\mathbb R}b'\) if \(b'-b\) is a nonnegative real
combination of the simple roots. There is no root-lattice congruence
in this notation. Let
\[
 \Pi=\operatorname{conv}(W_0\rho),\qquad
 \Lambda_p=\{\lambda\in P^+:\lambda\preceq_{\mathbb R}p\rho\}.
\]
For dominant \(\lambda\) this is equivalent to
\(\lambda+\rho\in(p+1)\Pi\), by the supporting inequalities of the Weyl
polytope against the fundamental coweights and their translates.
In particular \(\Lambda_p\) is finite.

\begin{lem}[Moving the center]\label{lem:center}
For every \(c\in E\), the monomials \(e^\gamma\) with
\(\gamma\in P\cap(c+\Pi)\) generate \(R\) over \(Z\).
\end{lem}
\begin{proof}
The reduction of \S~\ref{sec:5} ends with \(d=u(\gamma-c)\)
dominant and all its simple coroot pairings at most one.
Thus \(\rho-d\) is dominant, hence in the positive root cone.
The supporting inequalities above give \(d\in\Pi\), or
equivalently \(\gamma\in c+\Pi\).
\end{proof}

\begin{result}[Finite dominance test]\label{thm:window}
For every downset \(U\), the character ideal \(\mathcal L_U\) is
generated by \(L_a(C_x)\) for admissible \(a,x\) with \(O_x\in U\)
and \(pxa-\rho\in\Lambda_p\). Consequently the upper inclusion on
\(\Lambda_p\) suffices for \eqref{eq:HC} on \(P^+\).
Every weight in this test satisfies
\(\ell(w_\lambda)\le H+\lfloor H/p\rfloor\).
More precisely, put
\[
 \delta(a)=\sum_{\alpha>0}\operatorname{dist}
       (\langle a,\alpha^\vee\rangle,\mathbb Z).
\]
For the particular base point \(a\) the length bound is
\(\lfloor H+H/p-\delta(a)\rfloor\).
For the separate fixed-face generation in \eqref{eq:10} one can use
\(\lfloor 2H-\delta(a)\rfloor\) in place of \(B\), with the
centered generators below.
\end{result}
\begin{proof}
For each finite generator \(C_v\) with \(O_v\in U\), a fixed point
\(q\) of its parabolic \(W_I\) cancels all translations at once.
Indeed for \(x=t_{\delta_x}u_x\in W_I\) we have
\[
 t_\eta x g a=(\eta+q)+u_x(ga-q).
\]
Lemma~\ref{lem:center} lets us put \(\eta+q\in\Pi\) and
\(ga-q\in\tau\Pi\), with two choices of scale \(\tau\).

In the generation of \eqref{eq:16} the two centers \(-q,pq\)
give \(\eta+q,\xi-pq\in\Pi\) independently, with multipliers in
\(\psi_p(Z)\) and \(Z\), respectively. Writing \(\xi/p=ga\) with
\(g\in W\), \(a\in\overline A\), gives \(\tau=1/p\) and
\(p(\eta+x(\xi/p))=p(\eta+q)+u_x(\xi-pq)\in(p+1)\Pi\).
The generator is \(|W_J|L_a(t_\eta C_v g)\).

On a fixed face in \eqref{eq:9}, \(g=u t_\theta\). Both reductions
are over \(Z\), now with centers \(-q,u^{-1}q-a\). Thus
\(ga-q=u(\theta+a-u^{-1}q)\in\Pi\), giving \(\tau=1\).

In either case every standard term of \(e_-t_\eta C_v g e_J\)
sends \(a\) into \((1+\tau)\Pi\), since \(W_J\) fixes \(a\) and
\(W_0\) preserves \(\Pi\).

For triangular subtraction, consider a descending
Bruhat step \(r y<y\) by an affine reflection. Its wall separates
\(A\) and \(yA\). Orient the root so the wall has level \(j\ge0\)
and the origin is on the side of \(\overline A\), choosing the
orientation at level zero so that
\(t=\langle ya,\alpha^\vee\rangle\ge j\).
Then \(rya=ya-(t-j)\alpha\) lies on the segment from \(ya\) to
\(s_\alpha ya\). Convexity and Weyl invariance preserve the bound
along the segment and hence along any descending Bruhat chain.
We may thus carry out triangular subtraction in the full group
algebra on \(e_-t_\eta C_v g e_J\), which still belongs to
\(\mathcal H_U\). Its ordinary expansion has labels in \(U\) and the
right descents in \(J\).
Only admissible indices survive the sign projection.

For any such index \(y\) the far-side length satisfies
\[
 \ell(y)=\sum_{\alpha>0}\lfloor\langle ya,\alpha^\vee\rangle\rfloor
 \le\lfloor(1+\tau)H-\delta(a)\rfloor .
\]
Indeed the unfloored sum is at most \((1+\tau)H\) on \((1+\tau)\Pi\).
The fractional parts sum to at least \(\delta(ya)=\delta(a)\),
since finite Weyl transformations and weight translations preserve
the sum of distances to integers.

For \(\tau=1/p\) we have \(pya\in(p+1)\Pi\), so
\(\lambda=pya-\rho\in\Lambda_p\) and the bound is
\(\lfloor H+H/p-\delta(a)\rfloor\). Conversely all the indicated
characters belong to \(\mathcal L_U\) by its definition. The segment argument also
keeps every surviving lower transition inside this region on its
face. Hence the induction in \eqref{eq:12} applies within
\(\Lambda_p\), placing the ideal for each principal downset in the
required tilting ideal. Sufficiency follows by the coefficient-one
argument.

For \(\tau=1\) the bound in \eqref{eq:10} becomes
\(\lfloor 2H-\delta(a)\rfloor\). The induction of \S~\ref{sec:5}
applies with this cutoff on each face, since length-zero changes of
base preserve \(\delta\). In both estimates one may even replace
\(\delta(a)\) by
\(\min_{u\in W_0}\sum_{\alpha>0}
\{\langle ua,\alpha^\vee\rangle\}\), with braces denoting fractional
parts. Indeed the actual sum of fractional parts is one of these
sums, and the minimum is at least \(\delta(a)\).
\end{proof}

\subsection{Minimal exclusions}
There is also an exact geometric way to remove redundant checks. For every nonzero orbit
representative \(X\) in the restricted cone form the finite set
\[
 \tag{18}\label{eq:18}
 A_X=\min_{\mathrm{coord}}
 \{\lambda\in\Lambda_p:X\notin D_k(O_{w_\lambda})\}.
\]
At this stage the list includes one representative of \emph{every}
orbit. Within a fixed membership pattern for the
sets \(D_k(O)\), it suffices to test every minimal orbit in the specialization order
\(X'\preceq X\) if \(X'\in\overline{G X}\). The lists agree within a pattern, and a closed
nonfreeness locus containing \(X\) contains all its specializations. Testing just a dense
orbit for freeness requires a separate proof of constancy or another argument. The actual
adjoint nilpotent orbit set is finite by the standard orbit classification, including the
exceptional cases treated by Holt--Spaltenstein \cite{HS}. For each \(X\) it suffices to test freeness at the weights in
\(A_X\). Tensor monotonicity for the individual operator gives the
remaining exclusions in the bounded region, and
Theorem~\ref{thm:window} gives the assertion on the full lattice. One may also use the original
length cutoff \(2H+3N\) of \S~\ref{sec:5} in place of \(\Lambda_p\).
The antichain in \eqref{eq:18} is
the unique minimal list generating the required exclusions in the bounded box by
coordinatewise monotonicity alone. One may further group together closures and discard a
test at \(X\) if freeness at an already required specialization of \(X\) implies it. All
such tests are exact rank equalities
\[
 \tag{19}\label{eq:19}
 p\,\operatorname{rank}\big(dT_p(\lambda)(X)^{p-1}\big)=\dim T_p(\lambda).
\]
This equality counts the free Jordan blocks. The character version \eqref{eq:17} and the rank
version \eqref{eq:18}--\eqref{eq:19} are equivalent tests. Either one suffices.

\section{Completed coefficient ideals}\label{sec:11}

To compare ordinary and modular columns without decomposing the
characters of \S~\ref{sec:10} into tilting characters, we complete
the two coefficient ideals of \S~\ref{sec:8} at a point of the torus.
We first bound the Springer orbits of the local types detected by
the finite blocks generating the ordinary ideal. Multiplication can
introduce other types even in rank one, where the ideal generated by
a linear form of sign type contains its invariant square. We then
determine which polynomial copies suffice to generate the resulting
upper bound, keeping track of orders of vanishing.

Here and in \S\S~\ref{sec:19}--20 the ground field is \(\mathbb C\),
regardless of the prime indexing the basis. Let
\(T=\operatorname{Hom}(P,\mathbb C^\times)\), with coordinate ring
\(R\). In this section \(G\) denotes the simply connected complex
simple group. Our Springer convention assigns the trivial Weyl
representation to the regular orbit.

\subsection{Blocks and the sign}

We identify a finite standard affine parabolic \(H\) with its
linear part. In the \emph{positive} Kazhdan--Lusztig convention a
finite type \(F\) indexes the block of \(\det_H\otimes F\) in the
group algebra. Let \(J(H,F)\) be the projection \(\pi\) of the two-sided
ideal this block generates in \(\mathcal H\). Its bound \(B(H,F)\)
is the orbit attached to the ordinary two-sided cell of this
finite family in the affine group. If \(d_G(C)\) denotes Springer
fiber dimension, then
\[
 d_G(B(H,F))=a_H(F).
\]
Here and below we use the equal-parameter finite cell and family theorem, parabolic
invariance of \(a\), strict increase of \(a\) on strictly lower comparable cells, and the
affine \(a\)-dimension formula (Lusztig \cite[Ch.~4]{LusChar}, \cite[P4, P11 and P12 in
the equal-parameter case]{LusHecke} and \cite[\S\S~4--7]{LusCells}). In particular all
blocks whose family has bound in \(U\) generate \(I_U\) after projection. Indeed the
intersection of the based ideal with each parabolic algebra is a sum of its family layers,
equivalently of the corresponding simple blocks, by finite semisimplicity. Now apply \S~\ref{sec:5}.
Every finite standard parabolic is in a maximal one.

Call a block \emph{available} if it is contained in \(P_{\downarrow c}\) of \S~\ref{sec:16} for its own
finite family \(c\). By \eqref{eq:14} and \S~\ref{sec:16},
\[
 J(H,F)\ \subseteq\ K^p_{\downarrow B(H,F)}.
\]
Here availability refers to the finite ideal \(P_{\downarrow c}\),
before projection. The rules in \S~\ref{sec:19} certify a subset of
the available blocks. Products over components preserve availability. If a type on a
standard subparabolic is available, every constituent on induction with the \emph{same}
\(a\) is available. In fact the induced block is hit by the embedded subparabolic ideal by
restriction and semisimplicity. Thus its family is below or equal to the image family.
Equality of \(a\)'s makes these families equal in the larger parabolic. This argument
applies to any constituent, including a nonspecial one.

\subsection{Calculation at a torus point}

Let \(y\in T,\ M=W_{0,y}\) and \(S=\widehat R_y\). The centralizer \(G_y\) is connected by
Steinberg's theorem, so \(M\) is its Weyl group. In logarithmic coordinates
\(S\) is a formal power series ring with linear \(M\)-action. For a natural polynomial type
\(E\) write \(S[E]\) for the isotypic subspace. Choose \(r_z z=y\) for \(z\in W_0 y\), and
let \(H\) fix \(\xi\) in the affine space, so its lifts are \(t_{\delta_h}h\),
\(\delta_h=\xi-h\xi\in Q\). Then
\[
\begin{split}
 n_{H,F;y,E}
 &=\frac1{|H|}\sum_{h\in H}\chi_F(h^{-1})
    \sum_{\substack{z\in W_0y\\hz=z}}
           z^{\delta_h}\chi_E(r_z h r_z^{-1}),\\
 J(H,F)^{\wedge}_y
 &=\sum_{E:\ n_{H,F;y,E}>0} S\,S[E].
\end{split} \tag{15}\label{eq:15}
\]
In particular membership here is membership in an ideal of power series with its full
orders of vanishing.

\begin{proof}[Proof of \eqref{eq:15}]
The point of completing \(R\rtimes W_0\) over \(R^{W_0}\) at the orbit
is that we can remove the nonconstant part of the affine action. Finiteness and the
Chinese remainder theorem give one copy of \(S\) at each \(z\). Transport by the \(r_z\)'s
gives the matrix algebra over \(S\rtimes M\), since each arrow is uniquely an arrow between
two representatives with an element of \(M\). The entry from \(z\) to \(hz\) equals
\[
 (hz)^{\delta_h}\exp(r_{hz}\delta_h)\,[r_{hz}h r_z^{-1}].
\]
Here \(\exp(\nu)\) denotes the formal character with linear term \(\nu\), allowing real
exponents. Conjugating by the diagonal with entries \(\exp(r_z\xi)\), using its inverse on
the left, removes the exponential. Thus up to an inner automorphism our generator belongs
to the \emph{constant} semisimple subalgebra over \(\mathbb C[M]\). Its two-sided ideal
there is the sum of exactly the matrix blocks on which it acts nontrivially. Extension to
the completed algebra and undoing the conjugation generate the same two-sided ideal, since
an inner automorphism preserves every such ideal. On a simple constant module indexed by
\(\det_M\otimes E\), the multiplicity of \(\det_H\otimes F\) is the first line of \eqref{eq:15}, by
taking the trace. The two determinants cancel on every fixed summand.

Finally multiply the sign row module by this ideal and select the column at \(y\). The row
module is the direct sum of the power series spaces at the orbit, with right action from
\S~\ref{sec:8}. Constant matrix units move between the columns. On the selected column a constant
\(M\)-projector acts through the signed inverse action, hence projects to the natural
\(E\)-isotypic space (Weyl types are self-dual). Further right multiplication gives its
ideal. This proves \eqref{eq:15}. Equivalently the first line is a sum over double cosets of
restriction inner products with the indicated stabilizer character. The summands are
nonnegative integers.
\end{proof}

\subsection{Local types and simple subquotients}

Let \(O_M(E)\) be the local Springer orbit of \(E\) in \(\mathfrak g_y\), with its local
system forgotten. The following implication is the geometric input to both
the exceptional and classical comparisons.

\begin{prop}[Orbit bound for a local block]\label{prop:orbit}
One has
\[
 n_{H,F;y,E}>0 \quad\Longrightarrow\quad G O_M(E)\subseteq\overline{B(H,F)}.
 \tag{15a}\label{eq:15a}
\]
\end{prop}
\begin{proof}
We must identify the Springer pair on the simple factor detected by the block.

Xi's basis theorem is over \(\mathbb Q[v,v^{-1}]\), so specialization
at \(v=1\) needs no division by \(v-1\).
By \cite[Theorem~1.5 and the normalization in \S~1.4]{Xi2}, every positive KL vector in
the principal ideal for \(\overline B\) lifts in rational equivariant \(K\)-theory to the
Steinberg correspondence supported over \(\overline B\). Specialize such a lift at Hecke
parameter one. Only this direction of the theorem is used, so no injectivity under
specialization is needed. The resulting element annihilates the standard homology module at
\((y,x,1)\) for a nilpotent \(x\in\mathfrak g_y\) outside \(\overline B\). Indeed in the
fixed-point construction of this action the two Springer projections have the same
nilpotent coordinate. Restriction of the supported class to the open complement is zero
before convolution. Fixed-point localization commutes with this open restriction, and the
inverse normal factors, Chern character and Todd classes in the comparison with
Borel--Moore homology preserve this vanishing. Equivalently one may restrict the whole construction
to the open set before convolution with the fiber at \(x\). This is the standard
convolution construction of Chriss--Ginzburg \cite[\S\S~7.2, 8.1, 8.6 and 8.8]{CG},
including proper pushforward from closed supports. Exponentiation identifies the nilpotent
and unipotent versions in characteristic zero.

For the comparison at parameter one we use Aubert--Baum--Plymen--Solleveld
\cite[Remark~4.1, Theorem~8.2 and the proof in \S~12 at (91)]{ABPS}.
We need a \emph{simple subquotient} of the standard module in the
component-group multiplicity for the Springer pair \((x,\mathcal L)\).
The distinction matters because translations can mix homological degrees.
For example, for \(y=1,x=0\) in rank one, capping
\([\mathbb P^1]\) with the Chern character of a line bundle of degree one
adds a point class.

Let \(V\) be that multiplicity space in the standard homology module.
To locate the constituent, we decompose the variety of Borels
containing \(y\) and \(\exp(x)\) by the map \(\theta\) of \cite[(45)]{ABPS}.
Its values are the points \(z\in W_0y\). On the branch \(z=y\)
one can choose the conjugating element in \(G_y\), so intersection
with \(G_y\) identifies that branch with the Springer fiber of \(x\)
in \(G_y\). Indeed the stabilizer there is \(B\cap G_y\) and the
condition on \(\exp(x)\) is precisely the Springer fiber condition.
The other branches use conjugate Borels. On the branch over \(z\),
a translation \(t_\nu\) acts by \(z^\nu\) times cap product with
the ordinary Chern character of the corresponding line bundle.
The positive-degree part lowers homological degree. Thus each branch
is exactly the generalized translation weight space for its point.
These identifications commute with the centralizer of the pair.

We first locate the requisite finite Weyl type on top homology,
using the action identified after (91) in \cite{ABPS} together with
the scalar action (45) of translations.
The resulting action on the component-group multiplicity is (46).
By \cite[Theorem~8.2(2), (50)--(51)]{ABPS} this is induction from
the local Springer multiplicity, equivariantly for the translation
lattice as well as the finite Weyl group. In this induced model only
the identity coset of \(M\) has character \(y\). Thus its \(y\)-space
is precisely the local multiplicity, with the determinant twist of
\cite[Remark~4.1]{ABPS}. This gives the finite \(M\)-constituent
\(\det_M\otimes E_{x,\mathcal L}\) in \(V_y\).
Taking component-group multiplicities is exact in characteristic zero.
The centralizer \(G_y\) is connected, so there is no further extension
by components of \(G_y\). This does not require the centralizer of \(x\) in \(G_y\) to
be connected. For instance the regular orbit gives sign, on which \(C_s=1+s\)
acts by zero. At the zero orbit the signed top type is trivial. We make no assumption
of a trivial component action for general pairs.

To pass from this finite type to a simple subquotient for the
affine group, we return to the actual translation action.
Let \(\mathfrak m_y\) be the maximal ideal of \(y\) in \(\mathbb C[P]\).
Since \(V_y\) is a finite-dimensional generalized weight space, the filtration
\[
 V_y\supseteq\mathfrak m_y V_y\supseteq
 \mathfrak m_y^2 V_y\supseteq\cdots\supseteq\mathfrak m_y^r V_y=0
\]
is finite and \(M\)-stable. Translations evaluate at \(y\) on each graded piece.
Semisimplicity over \(\mathbb C[M]\) preserves every \(M\)-constituent
on passage to the associated graded. The filtration transports
unambiguously to all weights in \(W_0 y\), since \(M\) stabilizes
the filtration at \(y\). Inducing the indicated constituent in its
graded piece gives the simple factor
\[
 \operatorname{Ind}_{P\rtimes M}^{P\rtimes W_0}
 \bigl(y\otimes(\det_M\otimes E_{x,\mathcal L})\bigr).
\]
Indeed its translation weight spaces have distinct characters, are
permuted transitively, and are irreducible for their stabilizers.
This identifies the constant simple module used in \eqref{eq:15} without choosing
an affine-invariant splitting by homological degree. In a right-module
convention one dualizes the same calculation.

A class annihilating the entire standard module annihilates this
subquotient. Thus if \(x\) lay outside \(\overline{B(H,F)}\), the
supported ideal above would annihilate the factor for \(E=E_{x,\mathcal L}\).
Every vector of the signed block indexed by \(F\) belongs to that
ideal by the ordinary family filtration. By linearity the entire block
would annihilate the factor. Yet the block acts nontrivially
on the factor when \(n_{H,F;y,E}>0\). This proves \eqref{eq:15a} for all
Springer pairs, including nontrivial local systems.
\end{proof}

\subsection{Generators of the upper bound}

\begin{prop}[Generators in the completed ring]\label{prop:local}
For a local downset \(D\), let \(U_C\) be the first polynomial copy of the Springer type
for the \emph{trivial} local system on \(C\). We will use
\[
 \sum_{O_M(E)\in D} S\,S[E]=\sum_{C\in D} S\,U_C,\qquad
 \deg U_C=d_{G_y}(C),                                             \tag{15b}\label{eq:15b}
\]
with multiplicity one in that degree.
\end{prop}
\begin{proof}
An equality of graded characters would tell us the multiplicities
of the local types but would leave the question of generation open.
For this we need the heads of the successive quotients in the
Springer filtration. We work first in the polynomial ring \(S_0\)
on the reflection space, with \(A=S_0\rtimes M\). As an \(A\)-module,
\(S_0\) is the projective of the trivial type. We use the ordinary
Springer block of Kato \cite[Theorems~3.1 and 3.5]{Kato1} and \cite[Theorem~1.8,
Remark~1.9, Corollary~3.12 and Theorem~4.1]{Kato2}.

Choose a linear extension of the orbit order from closed to open,
putting \(D\) first. If \(e_i\)
is the sum of the matrix idempotents for all pairs on orbit \(C_i\), the trace of their
projectives through step \(j\) in \(S_0\) is \(F_j=\sum_{i\le j}Ae_i S_0\). All grading
shifts are allowed. Taking the whole central block gives the same trace as a primitive
idempotent, by matrix units. In the proof of Kato's Theorem~4.1, the kernels of the
successive quotient maps (4.3) are sums of shifted standard modules \(\widetilde K\) for
the stratum being removed. Indeed, in his notation \(e^j\) sums over
the strata strictly preceding \(j\), so for the trivial type
\(P_{\mathrm{triv}}^{(j)}=S_0/F_{j-1}\) and
\(\ker_{\mathrm{triv}}^j=F_j/F_{j-1}\), for any such linear extension.
The standards
are generated by their degree-zero irreducible heads and have no earlier types. The
reciprocity multiplicity for our projective is read from the trivial isotypic space in the
corresponding normalized Springer homology. The only invariant in Springer cohomology is
the copy in \(H^0\) with trivial component action (Borho--MacPherson \cite[\S\S~2.3,
2.9]{BM}). Thus the kernel is a single standard with trivial-local-system head in
polynomial degree \(d_{G_y}(C_j)\), dividing the homological grading by two and measuring
from top homology.

For one orbit we can put its entire closure first. All earlier standards then start in
strictly higher degree and all later ones omit its head type. This proves uniqueness and
minimality of the stated copy in \(S_0\).

Returning to the order with \(D\) first, we can lift each head
through \(F_j\) by finite-group semisimplicity. The lift must be
that copy. Since
it generates the quotient, \(F_j=F_{j-1}+S_0 U_{C_j}\). This proves \eqref{eq:15b} by induction.
Trivial variables and completion follow by flat extension. The same proof works factor by
factor.
\end{proof}

\subsection{Passage back to the torus}

For a global downset \(U\) put \(D_y=\{C:G C\in U\}\) in the local cone. By \eqref{eq:15a}, \S~\ref{sec:5} and
\eqref{eq:15b}, the completion of \(I_U\) is contained in the right side of \eqref{eq:15b} for \(D_y\). For a lower bound, let \(L^0_V\) be the sum of the available
\(J(H,F)\) with bounds in a downset \(V\). Define
\[
 L_U=\sum_{\bigcap_i V_i\subseteq U}\ \bigcap_i L^0_{V_i}
\]
over nonempty families of downsets. There are only finitely many
distinct choices. The one-term family \(U\) gives \(L^0_U\subseteq L_U\).
By \eqref{eq:14}, each intersection lies in \(K^p_{\bigcap_i V_i}\), so
\[
 L_U\subseteq K_U^p\subseteq I_U.
\]
It suffices to supply each \(U_C\) for \(C\in D_y\) in the completion of \(L_U\),
\emph{only at full-rank points}, meaning that the roots taking value one span the root
space.

To see why full rank suffices, stratify \(T\) by the exact set
of roots of value one and take connected components.
The stabilizer is constant on each such component. In \eqref{eq:15}, model the orbit by the same
coset representatives throughout it. Each phase on a fixed summand has finite order
dividing the order of \(h\), by telescoping \(\delta_h\), hence is constant. Therefore the
completed ideals of each block identify in logarithmic coordinates throughout that
component. This applies to \(I_U\) by \S~\ref{sec:5} and to \(L_U\) by flatness for sums and finite
intersections. All modules are finite over \(R\). If the quotient \(I_U/L_U\) has a point
in its support, the whole component is in its support by faithful local completion. Its
closure contains a full-rank point. In fact the closure is a coset of a subtorus, since we
excluded only finitely many proper root loci. Choose further roots restricting to
independent characters spanning the rational character space of the subtorus. Their map to
a torus of the same dimension is surjective, so we can set their values to one
simultaneously. Closedness of the support proves the assertion.

Full-rank points are torsion, and up to the Weyl group they are the vertices of the closed
fundamental alcove for \(Q^\vee\rtimes W_0\), since the cocharacter lattice is \(Q^\vee\).
In the simply laced cases the two alcoves, for finite sources and for points of the torus,
are identified by the normalized root form. The proof here uses no auxiliary prime,
multiplication of sheaves at different levels or equality of spaces of functions on reduced
sets.

\section{Graded strings in exceptional types}\label{sec:12}

Before applying the local criterion we return to the other part
of the upper bound. We need a way to recognize nonfreeness from the
trace in exceptional types. At a small good prime it suffices to
control the gradings of the short Jordan strings on a few tensor
generators. This gives \eqref{eq:8} for the primes in the middle
column below. The last column records just those cases in which the
finite-parabolic basis equality cited in \S~\ref{sec:7} then gives
\eqref{eq:HC} directly.

\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Type & \eqref{eq:8} by strings & \eqref{eq:HC} by finite parabolics \\
\midrule
\(F_4\) & \(5,7,11\) & \(5,7,11\) \\
\(E_6\) & \(5,7,11\) & \(11\) \\
\(E_7\) & \(5,11,13,17\) & --- \\
\(E_8\) & \(11,13,17,19,23,29\) & --- \\
\bottomrule
\end{tabular}
\end{center}

For the primes in the middle column the remaining condition is
exactly that every surviving ordinary label in each relevant
modular column lie below the top label. This is necessary by Proposition~\ref{prop:lower} and the good-characteristic closure
order, and sufficient by \eqref{eq:8}. The bounded test still applies.

\subsection{A criterion with no rank-one subgroup hypothesis}

Call a graded string centered if its degrees are \(1-j,3-j,\ldots,j-1\) for its length
\(j\). For an operator of degree two with \(D^p=0\), consider the property that \emph{every
string of length less than \(p\) is centered}. Homogeneous Jordan decomposition follows by
the ordinary choice of Jordan chains with homogeneous bases of the kernel and image
quotients, separately in each parity. The multiset is intrinsic, since the ranks between
individual degrees count the strings covering each interval and finite differences recover
its endpoints. Thus the property passes to direct summands with graded projections, and to
duals. It is preserved by tensor products. A free tensor factor gives only free strings.
Two centered short strings are the graded raising operators on small simple
\(\mathrm{SL}_2\)-modules, and their tensor product is tilting. The rank-one argument of
\S~\ref{sec:2} gives exactly this property on its direct summands, since all high summands are free
and the small simples centered. For a module with this property, the formal trace of \S~\ref{sec:2}
detects nonfreeness. Each centered short string contributes a strictly positive sine ratio.

We explain how to recognize this property by open rank conditions.
A power one less than the characteristic sees only free strings,
and its rank from a given degree counts precisely the free strings
starting there. This observation allows us to remove the outer
strings in pairs.

In a symmetric dimension vector let \(m\) decrease from the largest
occupied degree through \(p-1\). At step \(m\) let \(c\) be the remaining
dimension at \(-m\). We skip the step when \(c=0\). Otherwise
\Source{profile} asks for rank at least \(c\) on the \((p-1)\)-st
power starting at \(-m\) and at \(m-2(p-1)\). The first map starts
at the lowest remaining degree and the second ends at the highest.
Earlier free strings have different starts and contribute to neither
rank. Consequently the two bounds force \(c\) free strings at each start.
We remove them, counting a coincident start only once.

The remaining degrees lie between \(-(p-2)\) and \(p-2\). For
\(1\le j\le p-2\) the required lower bound on the rank of the
\(j\)-th power from \(-j\) to \(j\) is the remaining dimension at
\(j\) plus the number of removed strings spanning both degrees.
Thus the residual maps are isomorphisms, including in dimension
zero. By injectivity and surjectivity any string meeting one endpoint
must meet the other, so every residual string is centered. All these
conditions are lower bounds on ranks. The verifier exhibits an
element of degree two over the prime field satisfying them whenever
the diagram in question is genuine.

For the good primes in the table and the two further tests at 7,
a restricted nilpotent has associated grading of height at most
\(2p-2\) by McNinch \cite[Proposition~30]{McN}. Its orbit meets
degree two in a dense open set by associated cocharacter theory.
For a fixed diagram we may therefore test the generators separately.
Their finitely many nonempty open sets of witnesses have a common
point on that orbit by irreducibility. We use only lower bounds and
\(D^p=0\) on the entire space, never an upper rank bound from a sample.

\subsection{The representations and the finite data}

The representations used for the test admit integral models in
terms of roots. For \(E_6,E_7\) the degree-one part of \(E_7,E_8\),
respectively, for the deleted last node gives the minuscule 27 or
56. Indeed the roots with last coefficient one restrict to a single
minuscule orbit, with multiplicity one. In \(E_6\) we include the
dual as well. For \(F_4\) we restrict the same 27 along the pinned
fold of \(E_6\). For \(E_8\) we use the adjoint module, which is simple
in these characteristics.

In the first three cases the entries of the raising operator are the
brackets of a degree-two root of the smaller group with the indicated
roots of the larger one, with the signs of \S~\ref{sec:3}. In
\(E_8\) the basis consists of all root vectors and the simple coroots.
The entries use the same signs, the opposite-root bracket and
\([E_a,H_i]=-\langle a,\alpha_i^\vee\rangle E_a\). These models
are integral. The adjoint calculation is included even though the optimal rank-one theorem
also supplies information there.

The script tries all candidates of \S~\ref{sec:3} below height \(2p\). The associated diagram lifts
integrally to the coroot lattice because a complex triple integrates from the simply
connected rank-one group into the simply connected group. In the folded case the repeated
simple labels are evaluated in the ambient lattice. The script discards nonintegral lifts.
Failure to find a witness is allowed only with a rational open-orbit rejection as in \S~\ref{sec:3}.
For folded rejection, the negative-root orbit sums have the same signs as the positive
ones, since opposite brackets preserve the paired Cartan elements. The Cartan target is
expressed in ambient simple-root pairings. For \(E_8\) the rational rejection is carried
out first. The following are the nonzero candidate-diagram witness counts in increasing
prime order, including the two additional runs at 7 used in \S~\ref{sec:14}.

\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Type & Primes tested & Witnesses \\
\midrule
\(F_4\) & \(5,7,11\) & \(10,13,14\) \\
\(E_6\) & \(5,7,11\) & \(13,17,19\) \\
\(E_7\) & \(5,7,11,13,17\) & \(22,33,40,42,43\) \\
\(E_8\) & \(7,11,13,17,19,23,29\) & \(41,55,61,64,66,67,68\) \\
\bottomrule
\end{tabular}
\end{center}

\subsection{Generation of the fundamental tilting modules}

A representation with the graded string property need only generate the fundamental
tiltings by tensor products, sums and summands. The grading comes from the group, so all
the projections involved are graded. Top multiplicity one then gives all tiltings.

For \(F_4\) we use Bourbaki numbering, with long nodes 1 and 2.
To pass from the order of folding orbits in \S~\ref{sec:3} to this
order, we read the second, fourth, third and first entries in turn. The 27 has weights the short
roots once and zero three times, by restricting the listed weights. The Weyl character of
the highest short root \(\omega_4\) has the short roots once and zero twice, by Weyl's
formula. This Weyl module is simple at \(p\ge5\). Indeed the adjacent short simple roots
generate an \(A_2\) whose highest-root vector of the corresponding weight generates its
adjoint module, simple away from 3. This follows by taking the short root that is the sum
of those two simple roots, with no further raising string in those two directions. Hence
the two-dimensional zero space is in this adjoint and contains no fixed vector. Any proper
submodule would have to lie in the zero space, since the short extremal weights are
conjugate and the highest generates. Thus the restricted 27 has only tilting composition
factors and contains \(T(\omega_4)\) as a summand. The adjoint splits from its
endomorphisms. The trace form on a long coroot has value 12 by counting the short weights,
a unit for these primes, and its radical on the simple Lie algebra is an ideal. The trace
pairing therefore splits off the image of the differential. Exterior squares of the
short-root and adjoint modules have top weights \(\omega_3,\omega_2\) respectively. This
follows by subtracting the unique lowering simple root from twice the highest weight.
Exterior squares split since \(p\ne2\).

In types E it is enough to separate certain highest weights by
linkage. The script forms successive powers of the indicated
character (its sum with the dual for \(E_6\)). For each Weyl term
\(\chi_\mu\) multiplication of the alternating numerator amounts
to adding every weight of the factor, with multiplicity, to
\(\mu+\rho\), reflecting to dominance with the determinant sign,
and discarding wall terms. At the first power containing
\(\chi_{\omega_i}\), every strictly dominating Weyl term \(\chi_\nu\)
is a possible obstruction. Unless
\[
 \tag{20}\label{eq:20}
 \frac{(\nu,\nu+2\rho)-(\omega_i,\omega_i+2\rho)}{2}
 \equiv0\pmod p
\]
there can be no linkage. Roots have squared length two. The difference is integral by the
root-lattice dominance test, and congruence is necessary by evenness of the root lattice
and invariance of norm. If there is no such dominating term in the linkage class,
\(T(\omega_i)\) must occur in the tensor power by triangularity and linkage.

The first powers in node order are \(1,2,2,3,2,1\) for \(E_6\), \(2,3,4,4,3,2,1\) for
\(E_7\), and \(2,3,4,5,4,3,2,1\) for \(E_8\). All required congruences are excluded in the
asserted ranges with the following substitutions.

\begin{itemize}
\item For \(E_7,E_8\) obtain node 3 from the exterior square of \(T(\omega_1)\). All
weights below \(\omega_1\) differ by a positive sum involving the first simple root. Indeed
any lower dominant highest weight with difference supported off node 1 would have
nonpositive simple pairings for the difference on its support, contradicting positive
definiteness. The highest line itself has the nonzero first lowering. Thus the top weight
is \(2\omega_1-\alpha_1=\omega_3\).
\item For node 2 in \(E_n\), with \((n,p)=(7,5),(8,7)\), the
smaller product \(\chi_{\omega_1}\chi_{\omega_n}\) suffices.
Every Weyl term of this product occurs in \(\chi_{\omega_n}^3\)
since \(\chi_{\omega_1}\) occurs in the square and Weyl character
multiplication is positive. By signed shifted addition the script
finds \(\chi_{\omega_2}\) in the product, but all conflicts in the
cube lie outside the bound \(\omega_1+\omega_n\). Linkage thus
gives the summand once we have a tilting of character \(\chi_{\omega_1}\).
In \(E_7\) the adjoint splits from the endomorphisms of the 56 as in
\(F_4\), with trace value 24. In \(E_8\) we obtain this tilting in
\S~\ref{sec:14}.
\end{itemize}

This proves the tensor generation needed for the table. The two cases \(E_7,E_8\) at 7
require the extra modules of \S~\ref{sec:14}. The string criterion now proves \eqref{eq:8}. In \(F_4\) all
finite affine parabolics have basis equality for \(p>3\) by the finite calculations in
Elias--Jensen \cite[Appendix, \S\S~5.1--5.4]{EJ}, and in \(E_6\) the same holds for
\(p>7\). The finite parabolic argument of \S~\ref{sec:7} proves the last column.

\subsection{All larger good primes}

We apply the same test at the following primes. The third column counts
nonzero diagram witnesses at each prime. The last gives the largest
absolute weight of the generating representation.

\begin{center}
\small
\begin{tabular}{@{}lcrr@{}}
\toprule
Type & Further primes & Witnesses per prime & Max. absolute weight \\
\midrule
\(F_4\) & 13 & 15 & 16 \\
\(E_6\) & 13 & 20 & 16 \\
\(E_7\) & 19, 23 & 44 & 27 \\
\(E_8\) & 31, 37, 41, 43, 47, 53 & 69 & 58 \\
\bottomrule
\end{tabular}
\end{center}

The maxima refer to the integer Dynkin gradings of the candidates in the test, including
every actual diagram. In the tensor-generation check every prime divisor at least 5 of the
positive integer in \eqref{eq:20} is tested, up to that integer itself. This removes any cutoff on
that argument. For primes larger than the last column, take an optimal \(\mathrm{SL}_2\)
for a nonzero restricted element, with associated grading as in McNinch \cite{McN}. These
primes are very good and the existence and associated-cocharacter theorems apply. Every
composition factor of the generating representation has highest weight strictly less than
\(p\) on this subgroup. Such factors are tilting for \(\mathrm{SL}_2\), hence the
restriction is tilting by extension closure. The same follows for its tensor summands,
giving the string test for every tilting. The origin is immediate. This proves \eqref{eq:8} in all
these ranges. The finite comparisons at these primes follow from the published finite
calculations above in \(F_4\), \S~\ref{sec:17} in \(E_6\) and \S~\ref{sec:19} in \(E_7,E_8\).

\section{The exceptional modular-column formula at two}\label{sec:13}

In characteristic two the restricted-power equation itself allows
us to reduce to root configurations in Levis. On these configurations
we already know how to detect nonfreeness. This will give the
modular-column formula independently of the comparison of cells
and without a good-characteristic parametrization of orbits.

\subsection{Peeling off a root in a simply laced system}

Let \(X^{[2]}=0\). For \(X\ne0\) some root coefficient is nonzero,
since a torus has no nonzero restricted nilpotent. We first suppose
one such root \(\theta\) has maximal length, as is automatic in
the simply laced case. In the \(\theta^\vee\)-grading the extreme
spaces are the root lines in degrees \(\pm2\). After scaling the
coefficient of \(e_\theta\) to one, conjugation by the degree
\(-1\) root groups kills degree 1. Indeed each degree-one root
\(\beta\) belongs to the two-term string \(\beta-\theta,\beta\)
by maximal length, so the bracket coefficient is \(\pm1\).
These changes are independent, since higher terms have degree
at most zero. We obtain
\[
 X=e_\theta+A+B+c e_{-\theta},\qquad \deg A=0,\quad \deg B=-1.
\]
The degree 2 and 1 components of \(X^{[2]}\) say \([e_\theta,A]=[e_\theta,B]=0\). The same
root-string isomorphism kills \(B\). The toral part of \(A\) has zero differential pairing
with \(\theta\), and the roots in \(A\) are perpendicular to \(\theta\). Thus \(A\) is
fixed by both root groups. The degree-zero equation is \(A^{[2]}=cH_\theta\), where
\(H_\theta\) is the coroot differential. The usual rank-one conjugation by
\(x_{-\theta}(\sqrt c)\) changes the expression to \(e_\theta+A'\) with \(A'=A+\sqrt c
H_\theta\) and \((A')^{[2]}=0\). These identities are polynomial rank-one identities in
characteristic two.

We can repeat the argument inside the orthogonal root system.
Its conjugations fix every root vector
already separated, since perpendicular roots in a simply laced system are strongly
orthogonal. Only a toral element can be left at the end, and it is zero. Thus \(X\) is
conjugate to a sum of pairwise orthogonal root vectors.

If the real span of these roots contains another root, that root is a signed half-sum of
exactly four of them. Indeed normalize squared lengths to two and project onto the
orthogonal frame. A different root up to sign has inner products in \(\{0,1,-1\}\), so the
squared norm forces four nonzero contributions. These four roots and the half-sums generate
a \(D_4\) subsystem, as is seen by using the first four roots as an orthogonal frame and
reflecting the half-sum in them. The corresponding closed subsystem group is an image of
the simply connected \(D_4\), by the root subgroup relations. It commutes with the other
root vectors. In \(D_4\) put the frame in the form \(e_1\pm e_2,e_3\pm e_4\), allowing
independent choices of positive signs on the four roots by reflections. The sum in the
matrix model is
\[
 e_1\wedge(e_2+f_2)+e_3\wedge(e_4+f_4).
\]
It has nonsingular contraction image of dimension four, meaning \(q\) is nonzero there. By
the normal form of \S~\ref{sec:4} it is conjugate to \(e_1\wedge(e_2+f_2)+e_3\wedge e_4\), a sum of
\emph{three} orthogonal root vectors. The conjugacy lifts to the simply connected group by
\S~\ref{sec:9}. This strictly shortens the list.

After iteration the span contains only the given roots and their negatives. A generic
linear functional vanishing on the span therefore cuts out exactly this root subsystem.
Moving the functional into a closed Weyl chamber identifies this
as a Levi subsystem. The root
vectors are simultaneously conjugate to simple raising vectors of disconnected nodes. For
their summed coroot the height is below four, since a fourth nonzero inner product would
give a half-sum root by equality in the projection estimate. The grading has \(X\) in
degree two and the restriction to the diagonal rank-one group is tilting by Levi
restriction. Thus nonfreeness forces nonzero trace, and \eqref{eq:6} puts \(X\) inside the union of
\eqref{eq:8}. Combined with the lower theorem this proves \eqref{eq:8} in particular in \(E_6,E_7,E_8\) at 2.

\subsection{\texorpdfstring{The two root lengths in \(F_4\)}{The two root lengths in F4}}

The long roots are \(\pm e_i\pm e_j\), the short roots \(\pm e_i\)
and all signed half-sums of the four coordinates. We claim that every
\(X\) with \(X^{[2]}=0\) is conjugate into a Levi of type \(C_3\).

If a long root \(\theta\) occurs, the preceding argument separates
it, since perpendicular roots commute with both its root groups.
The remainder lies in the derived Lie image of the perpendicular
\(C_3\) Levi by \S~\ref{sec:9}. Its symmetric form in \S~\ref{sec:4}
has rank at most three. A nonzero alternating form gives one short
root. Otherwise the form is diagonalizable, giving disjoint
long roots. Indeed a unit line absorbs an alternating plane since
the diagonal unit form in three variables splits this way along
the all-ones vector and its orthogonal complement.

If there is no long-root component, perform the peeling within the short roots and the
torus. The short roots form a simply laced \(D_4\) configuration. Their subspace together
with the torus is preserved by the short root subgroups in characteristic two. In the only
possible leakage, two perpendicular short roots add to a long one, the coefficient is
\(\pm2\) and there is no further positive step. Opposite roots use the rank-one identity.
This justifies each peeling step, including commutation with the already separated vectors.
Two orthogonal short vectors can be replaced by one by using the long root subgroup for
their difference. The affected string has length two and unit coefficient, so the second
coefficient can be canceled. The other orthogonal short roots are fixed by this long
subgroup. Thus this case reduces to a single short vector or zero.

It remains to find a long root perpendicular to the resulting
configuration. Four orthogonal long roots reduce to three in the
closed long \(D_4\) as above. Any shorter long frame extends to four,
since perpendicular long roots have equal or disjoint supports.
For a short root alone or with a perpendicular long root the
coordinates may be taken as \(e_1\) and, when present, \(e_2+e_3\).
In either case \(e_2-e_3\) is perpendicular to the configuration.
This proves the claim.

By Levi restriction the symplectic test of \S~\ref{sec:4} now
applies throughout. Each long root occupies one coordinate and a
short root a disjoint pair. Two perpendicular long roots span a
\(B_2\) Levi with the short half-sums and half-differences
and give rank two. Three long roots and the mixed pair both give
rank three. At rank \(r\) the grading is the sum of \(r\) orthogonal
long coroots, the Dynkin grading of the same symplectic blocks in
characteristic zero. For \(r=2\) this is a short coroot, and for
\(r=3\) it is conjugate to \((2,1,1,0)\). The heights are at most
three, including the single-root and zero cases. This proves
\eqref{eq:8} for \(F_4\) at 2. For \(G_2\) it already follows from
\eqref{eq:HC} and the lower bound.

Consequently at this point in the argument, at characteristic two for \emph{every type}, it
suffices for \eqref{eq:HC} to prove containment of the saturated ordinary constituents in the
saturation of the top label. This statement includes singular weights and does not identify
distinct bad-characteristic orbits by their dimensions.

\section{Rank detection in the remaining exceptional cases}\label{sec:14}

Two cases of the rank argument remain. At the bad odd primes we
can work in Levis, and at 7 we can complete the list of tensor
generators used in the graded string argument. Both give the
formula \eqref{eq:8} for the entire modular column independently
of the later comparison with its ordinary leading term.

\subsection{Bad odd primes}

We use the following classification input. In \(F_4,E_6,E_7,E_8\) at 3 and in \(E_8\) at 5
every nonzero restricted class has a representative distinguished in a Levi whose simple
constituents are regular \(A_r\) with \(r<p\), allowing also \(D_4(a_1)\) in \(E_8\) at 5.
The label refers to the class \emph{in the Levi}. See Goodwin, Pengelly, Stewart and Thomas
\cite[proof of Proposition~2.2, pp.~167--168]{GPST} and Stewart's tables \cite{Stewart}. We
use the restricted-class inspection at the start of the bad-prime part of that proof. The
proposition as stated has a triple hypothesis. We do not infer that hypothesis for
arbitrary restricted elements from the proposition. The excluded extra class there is in
\(G_2\) at 3, already dealt with in \S~\ref{sec:7}. Isogeny issues are covered by \S~\ref{sec:9}.

The type A elements use the irreducible block of size \(r+1\). The distinguished
\(D_4(a_1)\) element uses orthogonal blocks of sizes 5 and 3. All these sizes are at most
\(p\). The product of the homomorphisms of \S~\ref{sec:4}, with a
common rank-one group as source, has cocharacter the sum of the
corresponding cocharacters. A tilting restricted to the Levi
and then pulled back to the simply connected factors decomposes as a sum of external
products. In the type A factors the restriction to the chosen rank-one group preserves
tiltings by \S~\ref{sec:4}. We check the Spin factor directly to ensure positivity even when the Levi
restriction has several central characters.

In this \(D_4\) case the two half-spin modules restrict to tiltings too. Indeed the two
spin nodes and the vector node are permuted by triality. The partition \((5,3)\) has
diagram with 0 at the branching node and 2 on each arm. Under triality the cocharacter is
unchanged up to conjugacy, so the eight-dimensional modules have exactly the vector
character on the diagonal torus. Their largest weight is 4. Every rank-one module with
those weights is semisimple at 5, by linkage within \([0,4]\) and absence of
self-extensions of simples. The remaining fundamental weight is the highest root, obtained
as the top of the exterior square of the vector module, a tilting summand of its tensor
square. This proves preservation of tiltings on the simply connected \(D_4\) factor. The
same holds for the diagonal in the product, by tensor closure. Thus the trace is
nonnegative and is positive exactly for nonfreeness.

The cocharacters used here are Dynkin cocharacters in characteristic zero by the same block
construction. The following bounds include every possible Levi embedding, without requiring
distinct labels for distinct bad-characteristic classes.

\begin{center}
\small
\begin{tabular}{@{}lcrr@{}}
\toprule
Type & Prime & Nonzero dominant diagrams & Max. height \\
\midrule
\(F_4\) & 3 & 7 & 5 \\
\(E_6\) & 3 & 8 & 5 \\
\(E_7\) & 3 & 11 & 5 \\
\(E_8\) & 3 & 11 & 5 \\
\(E_8\) & 5 & 26 & 9 \\
\bottomrule
\end{tabular}
\end{center}

The enumeration in \Source{levi\_diagrams} runs through subsets of the simple system,
retaining components which are single-edged paths of the allowed sizes and the indicated
four-node star. For \(A_{ij}=\alpha_j(\alpha_i^\vee)\), the equation
\(A_{II}^{t}h_I=d_I\) with the indicated local labels determines the
local cocharacter. Extending by zero in the coroot basis and reflecting
to dominance gives the ambient diagram. The values of all positive
roots on this representative give the heights in the table, each
strictly below \(2p\).

The element lies in degree two. If the tilting is nonfree there, the trace is
positive, so \eqref{eq:3} and \eqref{eq:6} put this element in the saturation of a surviving ordinary label.
This proves the upper half of \eqref{eq:8}. The lower half is \S~\ref{sec:3}.

\subsection{The two missing generators at 7}

The two additional modules needed in \S~\ref{sec:12} are
\(V=\Delta(\omega_2)\) of dimension 912 in \(E_7\) and
\(V=\Delta(\omega_1)\) of dimension 3875 in \(E_8\). Both are simple
tiltings at 7. To see this, let \(C\) denote the symmetric Cartan
matrix. If \(b\le a\) are dominant weights in Dynkin coordinates, then
\[
 0\le b_i\le (C^{-1}a)_i/(C^{-1})_{ii}.
\]
This follows from dominance and entrywise nonnegativity of
\(C^{-1}\). We retain the weights in this box for which the
difference in root coordinates is integral and nonnegative. In
\(E_7\) the only strictly
lower weight is \(\omega_7\), with half-Casimir gap 12. In \(E_8\) the lower weights are
\(0,\omega_8\), with gaps \(48,18\). None passes \eqref{eq:20}. The dimensions are also checked by
Weyl's formula.

For the rank calculation we realize these simple modules inside
tensor products. In \(E_7\) the ambient module is the adjoint
tensored with the 56, realized by the grade-one roots of \(E_8\)
for the last node. In \(E_8\) it is the adjoint square. In the
specified highest weight space the verifier finds a nonzero
vector in the common kernel of the positive simple generators.
This is a highest weight vector for the group. Indeed the degree in
the root parameter in either
tensor representation is at most four, below seven, so vanishing of the linear term on the
vector kills every positive term by the divided-power identities. Consequently the simple
Weyl module maps injectively into the tensor representation. This argument needs no
splitting of that injection.

Successive applications of the negative simple operators to this
line span the module. Indeed, retaining independent vectors in each
weight space gives the dimension just computed. The matrix entries of a
root action are obtained by applying the tensor derivation with the
brackets of \S~\ref{sec:3} and reducing in the target weight space.
Every remainder is checked to be zero.

For a diagram \(d\), the degree of a weight \(b\) is \(b^t C^{-1}d\).
In \Source{WIT} a pair \((i,c)\) gives the coefficient \(c\) of the
zero-based \(i\)-th root of degree two. The roots are ordered first
by increasing height and then lexicographically in the simple-root
basis. Unspecified coefficients are zero. Sparse elimination over
\(\mathbb F_7\) gives the ranks of the required powers.

\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Type & Dimension & Diagrams & Rank inequalities \\
\midrule
\(E_7\) & 912 & 33 & 310 \\
\(E_8\) & 3875 & 41 & 556 \\
\bottomrule
\end{tabular}
\end{center}

These tests cover every candidate of height below 14 except those
excluded by the rational open-orbit test of \S~\ref{sec:3}. By the
open-set argument of \S~\ref{sec:12} the two generators in each
type have centered short strings at a common point of the dense orbit.

Apart from node 3 and the new generator in each type, the
first-power test at 7 leaves just one conflict in \eqref{eq:20},
namely \(\omega_7+\omega_8\) above \(\omega_2\) in the \(E_8\)
adjoint cube. It lies outside the bound \(\omega_1+\omega_8\).
The smaller product of \S~\ref{sec:12} therefore gives the desired
summand of \(V\otimes T(\omega_8)\). This requires no splitting
of \(V\) in the adjoint square. Node 3 uses the exterior square in both types.
This completes generation and proves \eqref{eq:8} in both cases.

Formula \eqref{eq:8} now holds for all fourteen pairs in
\S~\ref{sec:1}. It remains to control which saturations the column can supply. The next three
sections settle \(F_4,E_6\) without the exceptional coverage calculations. Sections~\ref{sec:18}--20
prove the remaining comparisons in \(E_7,E_8\).

\section{\texorpdfstring{A direct argument for \(F_4\) at 2}{A direct argument for F4 at 2}}\label{sec:15}

The height bound leaves four possible ordinary labels, ordered
by closure. The question left by the tests on real faces is whether
the largest label can occur when the predicted label is the
short-root orbit. Two traces will rule this out. We use Bourbaki
numbering, with long nodes 1 and 2, and write four digits for
fundamental-weight coordinates. The chain is
\[
  0 \,<\,A_1 \,<\,\widetilde A_1 \,<\,A_1+\widetilde A_1 .
\]
Indeed the three nonzero candidates in \S~\ref{sec:3} have diagrams \(1000,0001,0100\), respectively.
They are realized by a long root, a short root and a disconnected long-short pair. The
mixed orbit contains both single-root orbits in its closure by torus scaling. The long
orbit is minimal, or one can degenerate a short root to a long one inside the complex
\(B_2\) Levi using the short-root string. The saturations are nested by \S~\ref{sec:4}. Call the
trace at the last diagram the mixed trace, so the torus parameter is \(i\). It is
nonnegative on every tilting by restriction to the diagonal of a disconnected Levi, or by
\eqref{eq:3} and \eqref{eq:5}.

The two vanishings we need are
\[
 \tag{21}\label{eq:21}
 \operatorname{tr}_{0100}T(1001)=
 \operatorname{tr}_{0100}T(1100)=0 .
\]

\subsection{A split highest-weight line in a tensor product}

To prove the first vanishing we shall find a second summand in a
tensor product and show that it accounts for the entire mixed trace.
The modules come from the pinned folding \(E_6\to F_4\), with
diagram involution \(\sigma=(1\,6)(3\,5)\).
The four simple rank-one subgroups of \(F_4\) correspond in order
to the nodes \(2,4,\{3,5\},\{1,6\}\), with the same parameter at
both nodes of each pair. The usual folding embedding can also be constructed
integrally by these simple group homomorphisms. The rank-one and disconnected relations are
immediate, the single edges are the \(A_2\) relations, and the double edge is the standard
\(\mathrm{Sp}_4\subset\mathrm{SL}_4\) folding of \(A_3\). This gives the pinned
homomorphism after base change. We consider the three modules
\[
 M=\mathfrak e_6|_{F_4},\qquad B=M^\sigma,\qquad U=M/B .
\]
The root and toral basis gives \(\dim B=52\) and \(\dim U=26\). The differential of the
folding maps the four simple coroots to the four orbit sums, and its root lines to the
corresponding singleton or two-term sums by Weyl conjugation. These are independent, so
\(B\) is the adjoint of \(F_4\).

The highest long vector generates \(B\). The long extremal lines are conjugate. Bracketing
a long simple vector with the adjacent short simple vector gives a short root with
coefficient a unit. All short lines then occur, and opposite brackets give the simple
coroots. The Weyl dimension 52 identifies \(B=\Delta(1000)\). The weights of \(U\) are the
short roots once and zero twice. Its short lines are conjugate, and applying each of the
two opposite short simple generators to its positive line gives the corresponding nonzero
toral class. These classes form a basis of weight zero, as is seen in the quotient of the
two paired Cartan planes. On them the two positive short simple actions have the \(A_2\)
Cartan matrix modulo 2, of determinant 1. Thus there is no invariant line in weight zero
and any submodule meeting a short line is the whole module. We obtain
\(U=\Delta(0001)=T(0001)\) by the Weyl dimension 26. This gives \(M\) a Weyl filtration. It
is self-dual by the simply laced invariant form with Cartan determinant 3, so is tilting.

To distinguish a split summand we shall compute the norm of a
highest weight vector. On \(M\) the contravariant form for Chevalley
transpose has orthonormal root vectors and toral matrix the Cartan
matrix in characteristic two. This is the invariant
form composed with the Chevalley involution, with signs immaterial here. It is
\(\sigma\)-invariant. The corresponding form on \(U\) is
\[
 (\bar x,\bar y)_U=(x,(1+\sigma)y)_M .
\]
It is well-defined and nondegenerate since \(1+\sigma\) is self-adjoint with kernel \(B\).
We equip \(M\otimes U\) with the product form.

The unique top line of weight \(1001\) accounts for a summand
\(T(1001)\). We claim that there is also a summand \(T(0010)\).
A highest weight vector for this second summand, of norm one, is
the sum of
\(E_a\otimes\overline{E_b}\) over the following pairs of roots in simple-root coordinates
of \(E_6\).

\begin{center}
\small
\begin{tabular}{@{}lc@{}}
\toprule
\(a\) & \(b\) \\
\midrule
122321 & 101110 \\
112321 & 111110 \\
112221 & 111210 \\
011221 & 112211 \\
111221 & 112210 \\
\bottomrule
\end{tabular}
\end{center}

For this calculation, representatives in the second factor are the lexicographically larger
roots in nontrivial pairs. On \(E_{-\alpha_j}\) the \(j\)-th positive simple group adds
\(tH_j+t^2 E_{\alpha_j}\). On another root it adds \(tE_{a+\alpha_j}\) if the sum is a
root. On \(H_i\) it adds \(tC_{ij}E_{\alpha_j}\). Composing these operations along each
folding orbit and projecting the second factor gives the action on
the proposed vector. In characteristic two identical terms cancel
in pairs. For each positive simple root subgroup,
\Source{f4\_product} checks that the vector coefficient of every
positive power of \(t\) vanishes. It also checks the weight and norm
of the proposed vector.

\begin{proof}[Proof of the splitting]
A highest vector of weight \(\nu\) and nonzero
norm gives maps from \(\Delta(\nu)\) and to \(\nabla(\nu)\) with nonzero composite, by
contravariance. These extend to maps from and to \(T(\nu)\) by the Weyl-filtered
cokernel of \(\Delta(\nu)\hookrightarrow T(\nu)\), the good-filtered kernel of
\(T(\nu)\twoheadrightarrow\nabla(\nu)\), and Ext vanishing against the corresponding
filtrations. The composite endomorphism of \(T(\nu)\) is nonzero on the one-dimensional top
weight. It is invertible by indecomposability and Fitting's lemma. This proves the
splitting.
\end{proof}

\subsection{A lower bound from the mixed trace}

The weights give \(\operatorname{tr}_{0100} M=\operatorname{tr}_{0100} U=2\). We need a
lower bound of 4 on the mixed trace of \(T(0010)\). It comes from its \emph{ordinary
leading column}. For \(b=(1,1,2,1)\), the far-side length is 63, \(2a=(0,0,0,1)\) and
\(J=\{0,1,2,3\}\) with affine node 0. The calculation is
\[
 \tag{22}\label{eq:22} L_a(C_w)=\chi_{0010}+\chi_{0001}+\chi_{0000},
 \qquad \operatorname{tr}_{0100}=(1+2+1)=4 .
\]

\begin{proof}[Calculation of \eqref{eq:22}]
The stabilizer of the origin is the finite Weyl group. Hence
\(x^{-1}0\) determines the coset \(W_0x\), and a simple
reflection \(s\) sends this point to \((xs)^{-1}0\). Thus
\Source{f4\_affine} enumerates the minimal representatives by
breadth-first search at level one. At level \(q\), node 0 replaces the fourth
coordinate \(d\) of \((a',b',c',d)\) by \(q-2a'-4b'-3c'-d\), using
the highest short root. Folding \(100b+\rho\) into the fundamental
alcove at level 200 selects the far-side alcove, since the coroot
height bound ensures that the perturbation crosses no further wall.

For the ordinary sign-module recursion our convention is \(C_s=H_s+v\).
On a standard vector \(N_t\) the action is zero for a stationary
coset, and otherwise \(N_{ts}+v^{\pm1}N_t\), with \(+1\) for an
ascent. For an ascent \(x=zs\), multiplication of the canonical
vector for \(z\) introduces constant terms indexed by \(t<z\)
with \(ts<t\). For each such \(t\), let \(m_t\) be the coefficient
of \(v\) in the \(t\)-coordinate of the canonical vector for \(z\).
We subtract \(m_t\) times the canonical vector for \(t\).
Bar invariance and positive degree below the leading term characterize
the result. A stationary coset contributes no constant term.

The implementation encodes Laurent monomials with \(v=2^{84}\).
All divided coordinates have zero constant term. Final coefficients
are nonnegative and individually bounded by \(2^{\ell(x)}\), since
we can project the full ordinary basis and bound its value at 1 by
the corresponding product of simples. Hence digit extraction is
exact. At parameter 1 the digit sum here is reduction modulo \(2^{84}-1\).

The longest indices for \(J\) in \eqref{eq:2} give precisely the
three shifted weights \(1121,1112,1111\), each once.
The traces are obtained by the differentiated alternant in \eqref{eq:3}, grouping by the finite
translates of \(h\) and taking exponents modulo four. The perpendicular discriminant can
use coroot pairings since the constant factors cancel. In particular this step does not
presume a modular character at length 63.
\end{proof}

By \eqref{eq:3}--\eqref{eq:6} the other ordinary terms of the modular column add nonnegative traces. Thus
\(T(0010)\) accounts for at least 4 of the total \(2\cdot 2\). All other summands have
nonnegative trace. This proves the first vanishing in \eqref{eq:21}.

\subsection{Propagation and all weights}

The second vanishing will follow from the first if we can pass
between the two indices by positive right multiplication. Let
\(x_\lambda\) denote the far-side index at 2. The first vanishing makes
\(C_{x_{1001}}^{(2)}[0100]\) identically zero by strictness on the face. From \(x_{1001}\)
to \(x_{1100}\) the following list gives right multiplications, with the signs recording
length changes.
\[
 +4,\ +3,\ +2,\ +1,\ +3,\ +2,\ +3,\ +4,\ +3,\ +2,\ +1,\ +3,\ +2,\ -4,\ +0 .
\]
The lengths start at 67 and end at 80. Each ascent gives the leading
summand. The descent and the exclusions of \S~\ref{sec:18} both
depend on how the two bases restrict to a coset.

\begin{lemma*}[Restriction to a parabolic coset]
For \(b\) shortest in a coset \(bW_I\) of a finite standard parabolic, projection onto
the standard terms in this coset followed by left multiplication by
\(b^{-1}\) sends \(C_{bu},C_{bu}^{(p)}\) to \(C_u,C_u^{(p)}\),
respectively, for \(u\in W_I\) at parameter one. On the span of cosets with minimum
length at most \(\ell(b)\) it extracts the \(bW_I\) coefficients
in either basis.
\end{lemma*}
\begin{proof}
Over the open cell of the partial Schubert variety indexed by \(b\),
the full flag projection is a stratified product with the finite
flag fiber. Restriction to this open preimage is surjective on
endomorphisms of a parity extension. The obstruction in degree one
between the star and shriek restrictions to the boundary vanishes
by parity and even cohomology of the strata. Thus the nonzero
restriction still has local endomorphism ring and is the shifted
parity extension for \(u\) on the fiber. This gives the two
identities, using characteristic zero for the ordinary one
\cite[Theorem~3.9 and Corollaries~3.10, 3.13]{Jensen}. By the
subword criterion any term below \(bu\) outside \(bW_I\) omits
a letter of \(b\), so has shorter coset minimum. This triangularity
over the cosets proves the last assertion.
\end{proof}

From 80 to 79 the descents on \(\{3,4\}\) change from \(\{4\}\)
to \(\{3\}\), so the relative factors are \(s_3s_4,s_3\). Projection
commutes with right multiplication by \(C_3\), which acts within
each coset, geometrically along the fibers. In this \(A_2\) the
length-two Schubert variety is smooth, so \(C_{34}^{(2)}=C_3C_4\).
The identity \(C_3C_4C_3=C_{343}+C_3\) in the modular basis
therefore gives the lower summand with coefficient one even at 2.

Vanishing now propagates along the whole path by \eqref{eq:4}
and the right ideal lemma of \S~\ref{sec:2}, just as in the negative
test of \S~\ref{sec:6}. Evaluation at the final base by \eqref{eq:3}
gives the second vanishing in \eqref{eq:21}.

Both vanishings persist on coordinatewise increasing the weight. Indeed \(T(\lambda+\mu)\)
splits off \(T(\lambda)\otimes T(\mu)\) and mixed traces of all summands are nonnegative.
The following table determines both the ordinary label and the support, with the support
understood as \(D_k\) of the entry.

\begin{center}
\small
\begin{tabular}{@{}lc@{}}
\toprule
Condition on the coefficients of \(\lambda\) & Label \\
\midrule
All four positive & \(0\) \\
Some long zero and both short positive & \(A_1\) \\
A short zero and a disconnected long-zero, short-zero pair & \(A_1+\widetilde A_1\) \\
A short zero and no such pair & \(\widetilde A_1\) \\
\bottomrule
\end{tabular}
\end{center}

In the first row \(T(\lambda)\) is a summand of the Steinberg
module tensored with \(T(\lambda-\rho)\), by top multiplicity one,
and is therefore projective on \(G_1\).
The positive test in \S~\ref{sec:6} gives the lower label in every other row. In the second row take
\(z'=(1/2,1/2,1,1)\le z\) in simple pairing coordinates. Every short-root coroot has even
coefficients at both long nodes. The negative test of Section~6 excludes the short label and
everything above it. The third row already reaches the maximum. In the last row either both
long nodes are positive, or only the second long node can vanish and the fourth node must
be positive. Hence the weight dominates \(1100\) or \(1001\) \emph{coordinatewise} and \eqref{eq:21}
excludes the mixed label by \eqref{eq:6}. The nesting of the saturations
and \eqref{eq:8} now prove \eqref{eq:HC} at 2 on every face, including
the singular ones.

\section{Certifying ordinary elements by modular supports}\label{sec:16}

The preceding trace argument used the short chain of possible
labels. For the other comparisons we return to the finite parabolic
generators. To obtain a given ordinary element it suffices to express
it in modular columns whose ordinary supports stay within the
required downset. Often we can do this without finding their
multiplicities.

All spans in this section are in characteristic zero at Hecke
parameter 1. The coefficient prime indexes the parity basis.
For a finite Weyl group \(H\) let
\[
 S_p(x)=\{y:[C_y]C_x^{(p)}>0\}.
\]
For a two-sided ordinary downset \(D\) in \(H\), set
\[
 Q_D=\operatorname{span}\{C_x:x\in D\},\qquad
 P_D=\operatorname{span}\{C_x^{(p)}:S_p(x)\subset D\}.
\]
The ordinary cell ideal \(Q_D\) is spanned by a subset of the
ordinary basis, so \(P_D\subseteq Q_D\) is a two-sided ideal by
\S~\ref{sec:2}. Likewise, for an affine ordinary downset \(U\)
containing the images of the permitted finite supports, parabolic
compatibility places each permitted \(C_v^{(p)}\) in \(\mathcal H_U\);
applying the positivity lemma of \S~\ref{sec:2} to \(\mathcal H_U\)
gives \(\mathcal H C_v^{(p)}\mathcal H\subseteq (\mathcal H_U)^{(p)}\),
just as in \S~\ref{sec:8}. Indeed ordinary comparisons persist there
by restriction of multiplication to a standard parabolic, and the
modular basis restricts by the Schubert variety identification.

For the argument of \S~\ref{sec:8} it therefore suffices to show
that \(C_x\in P_{\downarrow x}\). We may take linear combinations
\emph{after} applying positivity to the individual modular generators.
By complex semisimplicity every matrix block on which \(C_x\) acts
nontrivially then lies in \(P_{\downarrow x}\). For a block in the
family of \(x\), this is precisely availability in the sense of
\S~\ref{sec:11}. No individual modular generator need equal \(C_x\).

\subsection{The recursion}

The recursion uses both left and right multiplication in the full
group algebra. On the subspace of right \(W_J\)-invariants we use
only left multiplication. By the descent property both canonical
bases of this subspace are indexed by the maximal representatives
\(x=u w_J\) of the cosets in \(H/W_J\). Let \(D_L,D_R\) be the
full descent sets.

Each predecessor gives an upper bound on the support by positivity.
We construct an envelope \(A(x)\supseteq S_p(x)\) for each \(x\)
in order of increasing length, starting with \(A(w_J)=\{w_J\}\) by
smoothness of the parabolic flag variety. For each simple \(s\)
with \(z=sx<x\) still maximal in its coset, the product
\(C_s C_z^{(p)}\) contains \(C_x^{(p)}\) with leading coefficient
one. Every ordinary term in this summand must therefore occur in the
product. This allows us to impose
\[
 \tag{23}\label{eq:23}
 A(x)\subseteq \bigcup_{a\in A(z)}\operatorname{supp}_C(C_s C_a).
\]
The intersection of these right sides still contains the required
support. Invariance and triangularity allow us to discard every
candidate \(y\) for which either \(D_L(y)\not\supseteq D_L(x)\) or
\(D_R(y)\not\supseteq D_R(x)\). In the full group
the analogous restrictions from right multiplication hold as well.
Only the support of the ordinary product is needed. It is given by
\[
 C_s C_a=
 \begin{cases}
 2C_a & s\in D_L(a),\\
 C_{sa}+\sum_{y<a,\ s\in D_L(y)}\mu(y,a) C_y & s\notin D_L(a).
 \end{cases}
\]
These formulas keep \(x\) itself and all other candidates have strictly smaller length.
Every noninitial index has at least one such predecessor by deleting the first letter of
\(u\).

\subsection{Finite arithmetic and indexing}

The indices in the tables depend on the order of the cosets. The
routine \Source{quotient} numbers them from \emph{one}, starting at
the weight with simple coordinates zero on \(J\) and one off \(J\).
The orbit is traversed in breadth-first order, with left reflections
tried in increasing node order. Each coset receives its number on
first appearance. The stored word is the minimal \(u\), and the
omitted-node string specifies the complement of \(J\). A stationary
reflection is a descent for the maximal
representative. Right descents are computed using the signs of \((u w_J)^{-1}\rho\). The
Cartan rows used for reflecting a weight list the coordinates of the simple roots. In
\(D_r\) the two end nodes at the fork are \(r-1,r\).

The routine \Source{mus} computes the ordinary polynomials \(P_{y,x}(q)\) on
maximal elements. It uses ordinary Bruhat order, normalized by \(P_{x,x}=1\), and \(\mu\)
is the coefficient in degree \((\ell(x)-\ell(y)-1)/2\) when integral.
The full calculation in type \(E_6\) involves all 51,840 elements. Three
observations reduce the cost of computing and storing the polynomials.

\begin{itemize}
\item The lower intervals are bit sets. For \(x=sz\) as in \eqref{eq:23}, the coatoms are \(z\) and
the \(st\) for coatoms \(t\) of \(z\) with a strict coset ascent under \(s\). This follows
by deleting one letter in the minimal word for the quotient. If the shorter suffix were
nonminimal, prepending a letter to a reduced expression could not remove its right descent
in \(J\). The quotient is graded, so the union of the lower intervals of the coatoms gives
the strict lower interval.
\item Ordinary descent invariance preserves \(P\) when the lower
argument is raised along a descent of the upper argument missing
from the lower one. Outside the interval the polynomial is zero. In
particular a non-coatom with nonzero leading coefficient must contain the descents tested
in this way, by the degree bound. For stored pairs with \(s\) a descent of both arguments
the usual recurrence is
\[
 P_{y,x}=P_{sy,z}+qP_{y,z}
 -\sum_{\substack{t<z\\st<t}}\mu(t,z)
 q^{(\ell(x)-\ell(t))/2}P_{y,t}.
\]
When \(sy\) is in the same coset, right invariance at \(z\) permits replacing \(sy\) by
\(y\) in the first term. Only maximal \(t\) contribute. Indeed \(C_s C_z\) is right
invariant and its ordinary expansion has that basis. A strict length-ordered prefix of the
quotient suffices to compute all columns in the prefix.
\item A single integer suffices to store each polynomial, namely
its value at \(2^{m+1}\) for \(m\) the maximum \emph{minimal} word
length processed. At 1, the ordinary canonical element is bounded
coefficientwise by the product of the \(\ell(u)\) simple canonical factors times
\(C_{w_J}\). The latter starts with all coefficients on the parabolic equal to one. At each
step the largest coefficient at most doubles. Positivity bounds every polynomial
coefficient by \(2^m\). Consequently digit extraction in the recurrence is exact, with
ordinary integer arithmetic including the subtractions.
\end{itemize}

On the full list the graph of nonzero ordinary products gives the appropriate preorder by
reachability. Its strongly connected components are the ordinary cells for the chosen
sides. For a maximal-coset calculation all left products stay in the list, so reachability
implies the ambient two-sided comparison as well. If \(A(x)\subseteq\downarrow x\) for the
whole list, triangular inversion \emph{within each downset} gives \(C_x\in P_{\downarrow
x}\).

\section{Two full parabolic calculations}\label{sec:17}

We illustrate two ways to deal with a candidate support that is
too large. In the first calculation linear relations suffice to
prove ideal membership. In the second we determine the remaining
multiplicities by intersection forms and recover the entire
modular basis.

\subsection{\texorpdfstring{\(E_6\) at every coefficient prime}{E6 at every coefficient prime}}

In type \(E_6\) the recursion leaves 50 pairs \((x,y)\) with
\(y\in A(x)\) outside \(\downarrow x\). To prove ideal membership
we can also use the relations given by simple left and right
products. Fix a cell \(c\) and \(D=\downarrow c\), proceeding from
smaller cells to larger ones. We call an index \(x\in D\) known once we have proved
\(C_x\in P_D\). Since the ideals \(P_D\) are nested, induction gives
all the strictly smaller cells to begin with. There are two ways
to enlarge the set of known indices.

\begin{enumerate}
\item If \(A(x)\setminus\{x\}\) is entirely known, then \(S_p(x)\subseteq D\). Subtraction
of the lower ordinary terms of \(C_x^{(p)}\) proves \(C_x\in P_D\). In this rule the
support containment follows from the premise and \(x\in D\).
\item For \(x\) known, if a simple left or right product of \(C_x\) has just one unknown
ordinary term, that term is known by subtracting all the others and dividing by its nonzero
coefficient. Every term belongs to \(D\).
\end{enumerate}

An initial pass in increasing length uses the first rule alone.
Iterating both rules until the set stabilizes gives the following
counts from \Source{finite\_full} and \Source{isolate}.

\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Statistic & Value \\
\midrule
Full group elements & 51,840 \\
Ordinary two-sided cells & 17 \\
Nonzero \(\mu\) pairs including covers & 846,476 \\
Total cardinality of the sets \(A(x)\) & 109,994 \\
Pairs in those sets outside the principal downset & 50 \\
Nonzero counts of unknowns after first pass, sorted & 4, 26, 30 \\
Unknowns after closure, summed over the cells & 0 \\
\bottomrule
\end{tabular}
\end{center}

Thus \(P_D=Q_D\) for all ordinary downsets. By the coefficient-one
implication of \S~\ref{sec:2}, every modular column in finite \(E_6\)
respects the ordinary two-sided order. This allows substantial
changes \emph{inside} an ordinary cell.

Deleting nodes from affine \(E_6\) gives maximal finite diagrams of types
\(E_6,A_5+A_1,3A_2\). The latter two only require type A parabolic-longest sources, as in
\S~\ref{sec:8}. By finite parabolic generation (\S~\ref{sec:5}), all required ordinary coefficient ideals are
therefore spanned at the correct bounds. In detail, each ordinary downset ideal in every
maximal parabolic maps into the span of permitted elements in the affine algebra, and so
does the affine ideal it generates. After left sign projection,
triangularity therefore places the labels of all surviving ordinary
constituents below the leading label. Formula \eqref{eq:8} proves
\eqref{eq:HC} for \(E_6\) at \(2,3,5,7\).

\subsection{\texorpdfstring{\(F_4\) at 3}{F4 at 3}}

Here we determine the \emph{whole} geometric basis at parameter
one, independently of any table of corrections. This will also
determine the graded corrections. Every nonzero lower coefficient
turns out to specialize to 1, so positivity and self-duality force
its Laurent polynomial to be 1.

Suppose by induction on length that all shorter columns are known.
Each possible last simple canonical factor gives a product with a
known predecessor column, and the same holds on the left. Let
\(A_x\) be the intersection of the lower ordinary supports of these
products, with both descent conditions of \S~\ref{sec:16} imposed and
\(x\) itself excluded. In \Source{f4\_modular} these products are
computed by \Source{get} and the intersection by \Source{poss}.
An empty intersection determines the column. Otherwise we need only
the multiplicities of the summands indexed by \(y\in A_x\) in the
Bott--Samelson product for the stored reduced word of \(x\).

A single coefficient identity also explains the two measurements
in \(E_8\) below. For a parity direct image with top summand \(x\)
of multiplicity one and all other summands indexed by \(t<x\),
write \(b_y,m_y\) for its ordinary and modular coefficients at one.
With \(a_{yt}=[C_y]C_t^{(p)}\), triangularity gives
\[
 b_y=m_y+a_{yx}+\sum_{y<t<x}m_t a_{yt}\qquad(y<x).
\]
All terms are nonnegative. For the Bott--Samelson product we
proceed in decreasing length, subtracting each \(m_t\) times the
entire lower part of the known column at \(t\). Off \(A_x\) we have
\(a_{yx}=0\), and on \(A_x\) we measure \(m_y\). This determines both
terms. The program checks the resulting shape at each step.

The multiplicities used by \Source{pairing} have the following
geometric interpretation. Let a Bott--Samelson variety of dimension
\(m\) with word \(s_1,\ldots,s_m\) map to the full complex flag
variety. At the point \(y\) we restrict to the opposite cell
transverse to the Schubert cell of dimension \(l=\ell(y)\).
The unipotent product chart along the Schubert cell shows that the
preimage of the transverse cell is smooth of dimension \(m-l\)
along the compact fiber \(F\).

Here and in \S~\ref{sec:18} the multiplicity on a cell is the sum
of the ranks of the costalk-to-stalk maps on a normal slice
\cite[Propositions~2.11, 2.26 and \S~3, especially Corollary~3.5]{JMW}.
Indeed deleting the boundary of the cell makes it closed, and
each surviving indecomposable parity summand stays indecomposable.
A nonzero entry splits off a shifted skyscraper by adjunction, so
no summand of larger support contributes. For the smooth resolved
slice above, these maps are the complementary-dimensional
intersection pairings on \(H_*(F)\).

A fixed gallery is a sequence \(q_0=1,\ q_i\in\{q_{i-1},q_{i-1}s_i\},\ q_m=y\). The
successive projective-line bundles give tangent weights \(-q_i\alpha_{s_i}\). The
equivariant Euler class of the resolved slice at that gallery is their product divided by
the product of the \(l\) cell weights at \(y\). A common nonzero
factor and the common sign have no effect on ranks. The positive tangent weights count the dimension of the
attracting cell for a regular dominant cocharacter. Those with endpoint \(y\) give a
filtration by affine cells of the inverse image of the Schubert cell, by the projective
Bia\l ynicki-Birula decomposition restricted to this inverse image. That inverse image is
the product of the cell with \(F\), by its simply transitive root subgroup coordinates and
equivariance. Compactly supported cohomology thus shows that \(H^{2h}(F)\) has one basis
index for each such gallery with
\[
 h=\#\{i:q_i s_i<q_i\}-l
\]
and odd cohomology vanishes. This also proves equivariant freeness by the spectral
sequence, with homogeneous lifts of a basis.

We work over \(\mathbb F_{81}=\mathbb F_3[t]/(t^4-t-1)\). The program
checks inverses for all nonzero elements and verifies that every root
has nonzero value when the four simple roots take the values
\(1,t,t^2,t^3\). The entries \(q_i\alpha_{s_i}\) on galleries are the
restrictions of equivariant first Chern classes of the line bundles
from the \(i\)-th partial product. Independent rows of monomials in
these classes, selected in increasing degree, attain precisely the
Betti numbers above in every calculation.

Why does evaluation at a single point suffice? In any homogeneous
free basis over the equivariant polynomial ring the determinant of
the selected classes has degree zero, since the two lists of degrees
agree. Invertibility after restriction and evaluation shows that
this constant determinant is a unit. Thus the classes give an
ordinary basis after forgetting equivariance.

Let \(A\) have those classes as rows and fixed points as columns. The columns of \(A^{-1}\)
are their dual homology basis in localized fixed-point coordinates. Intersecting the
supported cycles in the smooth resolved slice thus gives
\[
 (A^{-1})^{t}\operatorname{diag}(e_q)A^{-1},
\]
where \(e_q\) is the slice Euler class. This follows from self-intersection of the fixed
points. The localized basis calculation also follows by duality from the invertible
restriction matrix, since the dual classes come from the equivariantly free compact fiber.
Entries of complementary dimensions are constants, so evaluating computes \emph{ordinary}
ranks. In other dimensions the ordinary pairing to a number vanishes. This explains both
the degree selection and the omitted common factor. Extension of the coefficient field
preserves ranks. The chosen Cartan orientation has \(C_{23}=-2\) with simple roots in rows.
Reversing the arrows rescales roots by units at 3, or one can reverse the diagram.

There are 110 ambiguous columns, requiring 112 pairings with at
most 260 fixed galleries in any one pairing. We find
\emph{72 single corrections and 1,080 diagonal columns}. All
corrections lie within the same ordinary two-sided cell of size
684. The script prints the pairs and computes an index digest
after reconstruction, without an input list of corrections.

The other maximal affine parabolics have factors of type A or of
types \(B,C\) of rank at most four. Type A was treated in \S~\ref{sec:8}.
A second calculation in \(B_4\) leaves seven candidate pairs, with at
most 35 fixed points in a fiber. All seven give zero corrections,
so all 384 columns are diagonal. The smaller diagrams are parabolic
subdiagrams, and interchanging B and C is harmless at odd primes by
the moment-graph argument in \S~\ref{sec:20}. The same generation
argument as for \(E_6\) now proves \eqref{eq:HC} for \(F_4\) at 3.

\section{\texorpdfstring{The finite sources in \(E_7\) and \(E_8\)}{The finite sources in E7 and E8}}\label{sec:18}

In the two largest exceptional types it suffices to find finite
sources for the local generators of \S~\ref{sec:11}. Here we prove
that the selected elements \(C_x\) belong to \(P_{\downarrow x}\)
at the coefficient primes needed below. Section~\ref{sec:19}
identifies the ordinary blocks they supply at their cell bounds
and shows that these suffice.

We denote entry \(r\) of the quotient of \S~\ref{sec:16} in type
\(H\) with omitted nodes \(J^c\) by \(H:J^c:r\). Each entry denotes
the \emph{maximal representative}. We call an entry exact if
\(C_x^{(p)}=C_x\).

\subsection{Two cone calculations at odd primes}

The entries \(D_6:2:29\) and \(E_6:2:35\) are exact for every odd prime. Both quotients are
adjoint varieties. The highest root is \(\omega_2=\theta\), and the minimal words for the
entries are \(34654312\) and \(4563451342\), respectively. In each case
\(u\theta=\alpha_2\).

\begin{proof}
We can treat both entries by examining a single singular point in
each of two complex Schubert varieties as the coefficient field
varies. In the grading of the Lie algebra by the coefficient of
\(\alpha_2\), the top graded piece is the line \(e_\theta\)
of degree 2. The Levi of the stabilizer of this line has a closed orbit \(Y\) on
\([e_{\alpha_2}]\) in degree one, since this is a lowest weight line for the semisimple
Levi. The restrictions of \(-\alpha_2\) to the Levi simple coroots are 1 at the neighbors
and zero elsewhere. Thus \(Y\) is respectively \(\mathbb P^1\times Q^6\) with Segre
hyperplane bundle, and \(\mathrm{Gr}(3,6)\) with Plücker bundle. Here \(Q^6\) is a smooth
quadric, using the exterior node of \(D_4\) and triality. The radical of the parabolic adds
the entire top line to a vector on this orbit, since \(\theta-\alpha_2\) is a root. There
are no higher terms. Its projective orbit closure is the projective cone over \(Y\) with
vertex \([e_\theta]\). It contains the desired Schubert variety, and equality follows from
irreducibility and dimension \(8,10\), respectively.

Off the vertex these cones are smooth. The punctured normal chart at the vertex is the
complement of zero in \(\mathcal O_Y(-1)\). The Gysin sequence computes the link cohomology
from multiplication by \(h=c_1(\mathcal O_Y(1))\) on the free even cohomology of \(Y\). In
Chow degree \(i\), the gcd of the maximal minors detects which
primes can change the rank of the map from \(i\) to \(i+1\). In order
the two lists of gcds are
\[
 (1,1,1,2,1,1,1),\qquad (1,1,1,1,2,1,1,1,1).
\]
For the quadric the two middle classes receive a column of ones and map out by a row of
ones, with other adjacent entries 1. The product adds the unit
shift on \(\mathbb P^1\). On the Grassmannian the matrix records
one-box inclusions of partitions in the \(3\times3\) square. The function
\Source{cone} constructs these maps and checks the words and minors.

It follows that over every field of odd characteristic the maps are injective before the middle and
surjective thereafter, with unchanged ranks. For the unshifted middle extension the link
truncation retains degrees strictly below the complex dimension of the cone. In this range
the odd groups are kernels of injective maps, and the even groups are the corresponding
cokernels. Consequently the IC stalk is even with the rational ranks, and the same holds
for the costalk by duality. This proves parity for the Schubert stratification in the
normalization shifted by dimension. The indecomposable parity extension therefore has the
ordinary character. Normalized smooth pullback to the full flag gives the maximal element.
We use here the parity description of the geometric basis, as in
Juteau--Mautner--Williamson \cite{JMW} and Jensen--Williamson \cite{JW}.
\end{proof}

\subsection{Excluding five specific corrections}

For \(x=bu,\ y=bv\) as in the coset lemma of \S~\ref{sec:15},
restriction of the ordinary expansion gives
\([C_y]C_x^{(p)}=[C_v]C_u^{(p)}\).
Thus exactness of the upper relative factor excludes every
\(y\ne x\) in this coset from \(S_p(x)\). The standard coefficient
at \(y\) is likewise unchanged, since restriction gives the same
relative vector. Any positive \(C_y\) contribution would increase it.
Inversion gives the same rule on the other side.

The following five eliminations apply at odd primes. Each line uses earlier lines, the cone
calculation or the rank-one image calculation in \S~\ref{sec:20}. The pair is in the quotient
specified in the first column. To strip a factor, write the full elements as \(b m,b' m\)
with \(m\) minimal on the left for the listed nodes. The node order lists the embedding of
the smaller diagram in its own numbering. In the last line the factorization is taken after inverting
\emph{both full elements}.

\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Quotient & Upper and lower & Nodes & Exact relative element \\
\midrule
\(E_6:2\) & 34, 8 & 13425 & \(b=D_5:2:19\) \\
\(E_7:2\) & 239, 100 & 123456 & \(b^{-1}=E_6:2:34\) \\
\(E_7:17\) & 1104, 538 & 765432 & \(b=D_6:2:29\) \\
\(E_8:1\) & 1296, 845 & 1234567 & \(b^{-1}=E_7:17:1104\) \\
\(E_8:2\), inverted & 1589, 347 & 1234567 & \(b^{-1}=E_7:2:49\) \\
\bottomrule
\end{tabular}
\end{center}

The first row and one further row needed below use the rank-one images of \S~\ref{sec:20}. For
\(D_5:2:19\) and \(D_6:3:35\) respectively take \(R=2,3\), \(A=3\) in the even orthogonal
Grassmannian there. The minimal words \(354312\) and \(4654123\) take the base set
\(1,\ldots,R\) to the signed set \(2,\ldots,R,-(R+1)\), so their fixed points belong to
\(X_{R-1}\). The open rank-one stratum has dimension \((R-1)+4+1\) by the kernel, quadric
line and graph descriptions, exactly the lengths 6 and 7. This identifies the Schubert
varieties and proves exactness at odd primes by the Euler argument of \S~\ref{sec:20}. The routine
\Source{final\_forms} verifies these signed-set and length tests, and
\Source{factored\_pair} checks the full factors. In the last row the minimal word for entry
49 is \(4563451342\), the same as \(E_6:2:35\). The partial Schubert variety is contained
in the smaller Levi flag variety and is identical there with that Schubert variety, stratum
by stratum. Smooth pullback on the two sides proves the desired inflation, since IC is
preserved by normalized smooth pullback. This step concerns the minimal word. The two
longest suffixes have different lengths.

For each pair \Source{factored\_pair} computes the two full elements on \(\rho\), strips
simple left descents among the specified nodes until the pairings there are positive, and
tests equality of the residual images of the regular weight \(\rho\). It checks the factor
against the full smaller element by both length and action. At each row only the indicated correction
is removed in \eqref{eq:23}, and the recursion continues in that
same quotient. For comparison the table shows the \emph{unrefined}
possible supports. Every entry in the last column becomes
the singleton consisting of its own index after the indicated eliminations.

\begin{center}
\small
\begin{tabular}{@{}lrl@{}}
\toprule
Quotient & Entry & Unrefined support \\
\midrule
\(E_6:2\) & 34 & 8, 34 \\
\(E_7:2\) & 43 & 43 \\
\(E_7:2\) & 259 & 100, 259 \\
\(E_7:17\) & 1104 & 538, 1104 \\
\(E_8:1\) & 418 & 418 \\
\(E_8:1\) & 1356 & 845, 1356 \\
\(E_8:2\) & 509 & 509 \\
\(E_8:2\) & 1221 & 1221 \\
\(E_8:2\) & 2611 & 606, 2611 \\
\(E_8:18\) & 1540 & 1540 \\
\bottomrule
\end{tabular}
\end{center}

The roles of predecessors matter. For instance we eliminate the pair \((239,100)\) before
computing entry 259, and \((1589,347)\) before entry 2611. We make no assertion of
exactness of a whole quotient from these few entries.

\subsection{The two quotients needed even at 2}

At \(E_7:7\) the 56 possible supports have total size 56. At \(E_8:8\) the 240 possible
supports have total size 324. In both lists the number of pairs outside the principal
ordinary \emph{left} downset is zero. Thus \S~\ref{sec:16} supplies all the ordinary vectors at their
respective bounds for every prime, including entries 191 and 232 in \(E_8:8\). We only need
membership in the indicated ideal for those two entries.

\subsection{\texorpdfstring{The last \(E_8\) column at every \(p>3\)}{The last E8 column at every p>3}}

For the last source we shall use a direct image in which each of
two lower supports has ordinary coefficient three at parameter one.
If three shifted summands already account for this coefficient at
each support, positivity leaves no room for a correction from the
leading summand. This is why only two local calculations will be
needed.

Let \(o,b,a,c,z\) denote entries \(1,277,509,1221,2794\) in \(E_8:2\).
We work on complex varieties with coefficients in a field of
characteristic zero or \(p>3\). We use the contact and Fourier
constructions of Tang \cite[\S~8]{Tang} to measure \emph{two
unprojected forms}. The argument requires neither integral primitive
projectors nor a decomposition at support five.

After the preceding refinements \Source{finite\_spherical} gives
the \(E_8\) envelope \(\{o,b,c,z\}\) for \(z\). For \(z,c\) the common coset test on nodes
\(1234567\) gives, up to inverse, the upper factor \(E_7:2:57\)
with envelope \(\{6,57\}\). In turn 57 and 6 factor on nodes
\(765432\) with upper factor \(D_6:3:35\), exact at odd primes by
the rank-one image calculation above. The routine \Source{final\_forms}
checks both factorizations and the \(E_7\) envelope. Thus entry 57
is exact, and the same coset test excludes \(c\) from \(S_p(z)\).
Only \(o\) and \(b\) remain as possible corrections.

Let \(P=P_J\), \(J=\{1,3,4,5,6,7,8\}\), \(K=J\setminus\{7\}\), and
\(Q\) the inverse image in \(P\) of the parabolic of its Levi on \(K\).
With \(X_i\) denoting the partial Schubert closures, consider
\[
 f:P\times_Q X_a\longrightarrow G/P.
\]
The input is the associated IC complex with base shift 12. The
minimal representative \(u_a=a w_J\) lies on nodes \(1,\ldots,6\)
and has length 20. Thus \(X_a\) is the Schubert divisor in the
21-dimensional \(E_6\) adjoint variety. The left descents of
\(a\) give stability under \(Q\). More explicitly the radical roots outside this \(E_6\) keep a positive
coefficient at 7 or 8 on conjugation by the subgroup, so their root groups fix that
subvariety. The remaining positive radical groups are in its Borel. The successive left
increases \(765431876543\), applied in the written order, reach \(z\). Since
\(P/Q=\mathrm{Gr}(6,8)\) has dimension 12, the closed irreducible image is \(X_z\).

Exactness of \(a\) gives its IC character over the coefficient field. Indeed positivity and
self-duality upgrade the equality at 1 to graded equality, and the strict IC stalk bounds
and the dual bounds characterize middle extension. This argument also works on the partial
flag by smooth pullback with connected flag fibers. The direct image is parity, with
unchanged character. One way to see both statements is to replace \(Q\) by the Borel in the
domain. The new map is the convolution with the longest parabolic object of \(J\). The
intermediate projection is a \(Q/B_{\mathrm{Bor}}\)-bundle pulled back from the partial flag of
the Levi. Its constant pushforward splits with the shifted flag cohomology by the relative
cell classes (or Leray--Hirsch), and the input pulls back smoothly. The convolution is
parity by the flag convolution theorem. Cancelling the flag Poincaré polynomial, the
character is the product of \(c_a\) with \(\sum_{u\in W_J^K}v^{12-\ell(u)}H_u\) on the
left. Here \(c_i\) denotes the ordinary spherical canonical vector. The 28 terms and all
Laurent coefficients are computed by \Source{spherical\_induction}, using the standard
action \(v^{-1}\) on a stationary coset, with the extra term \(v^{-1}-v\) at a genuine
descent. The answer is
\[
 \tag{24}\label{eq:24} c_z+(v+v^{-1})c_c+(v^2+1+v^{-2})(c_b+c_o).
\]
In this computation \(c_z\) has 897 standard indices.

At parameter one there is a unique leading summand. In the
coefficient identity of \S~\ref{sec:17}, applied to the spherical
basis by smooth pullback, we have \(x=z\) and
\(b_y=3\) for \(y=b,o\). Each shifted copy counts once in \(m_y\).
Thus \(m_y\ge3\) forces \(a_{yz}=0\) at both supports without
determining any intervening multiplicities.

By the normal-slice argument of \S~\ref{sec:17}, the ranks of
the costalk-to-stalk maps count these copies degree by degree.
Here we need only lower bounds on the ranks.

\subsection{The opposite chart and the finite projection}

The two local maps are easier to compare on a space of trivectors.
We first describe a finite projection to that space and check what
it does on the two strata. In exponential coordinates on the opposite
cell at \(o\) we grade by minus the coefficient of root 2.
With \(V=\mathbb C^8\) for the Levi \(A_7\), the first two pieces are
\(\bigwedge^3 V,\bigwedge^6 V\). To check this, \(-\alpha_2\) is a highest weight at the
third node in the chain \(1,3,4,5,6,7,8\). In degree two start with the negative highest
root of the \(E_6\) on nodes 1 through 6, with coefficients \(1,2,2,3,2,1\). Its Levi
pairing is fundamental at the sixth position. The two minuscule orbits have sizes 56 and
28, accounting for these grades by listing the roots. The \(E_6\) subspaces are
\(\bigwedge^3 W,\det W\) for the coordinate six-plane \(W\), since the Levi chain there is
\(A_5\). Central scalings can be taken to be those of \(\mathrm{GL}(V)\) up to isogeny.

The equation of the divisor on this chart comes from the adjoint
embedding. We consider the coefficient at the lowest root of \(\exp(\operatorname{ad}(\omega+\eta))e_\theta\), for
\(\omega\in\bigwedge^3 W,\ \eta\in\det W\). Its vanishing cuts out the Schubert divisor.
The lowest coordinate hyperplane is Borel-stable, nontrivial and of fundamental class in
the Picard group. The degree-four expression has nonzero \(\eta^2\) term by the root triple
and no mixed term since the invariant pairing of two trivectors is alternating. Its quartic
in \(\omega\) is nonzero. For example take the two negative root vectors for
\(\alpha_2,\theta-\alpha_2\). They form the two simple negative directions in an \(A_2\),
and \((\operatorname{ad}(e_{21}+e_{32}))^4 e_{13}=6e_{31}\). Their Levi weights are
complementary triples. On the open orbit of their sum, the quartic is determined up to
scalar by relative invariance. In detail, for a sum of two complementary volume vectors the
map
\[
 W^*\longrightarrow\bigwedge^5W=W^*\otimes\det W,\quad
 \lambda\longmapsto(\iota_\lambda\omega)\wedge\omega
\]
has two distinct opposite eigenvalues after trivializing the determinant. Its eigenspaces
recover the unordered splitting. The stabilizer is
\((\mathrm{SL}_3\times\mathrm{SL}_3)\rtimes\mathbb Z/2\), giving an orbit of dimension 20.
The trace of the square of the displayed map is a nonzero relative
invariant of weight \(\det^2\), unique up to scalar by the open
orbit. Dividing the equation of the divisor by the nonzero
coefficient of \(\eta^2\) and writing \(Q_W\) for the resulting
quartic in \(\omega\), we obtain
\[
 \eta^2+Q_W(\omega)=0.
\]
The quartic vanishes for support smaller than six by scaling a complement. The support is
the smallest subspace carrying \(\omega\), given by the image of double contraction.

The Levi preserves the chart. Thus the restriction of the incidence variety is exactly the
displayed hypersurface varying over \(W\in\mathrm{Gr}(6,V)\), with the higher grade
coordinates zero, mapped by the two linear inclusions. Forgetting \(\eta\) on the image is
finite. Indeed the map to \(\bigwedge^3V\) before forgetting \(W\) is proper, being a
finite map followed by a closed bundle incidence over a projective base. Its image with
\(\eta\) retained is closed and proper over the trivector space as well, by proper
surjectivity or the valuative criterion. There are at most two choices of \(\eta\) on
support six, and only zero on smaller supports. This gives finiteness and a unique point
over \(o\) and over any nonzero decomposable trivector.

Such trivectors occur in the open orbit of \(X_b\). In fact the interval of \(b\) consists
of the base and the 56 indices of the \(W_J\)-orbit of the first step. The root line at
that step and its Levi translates give exactly the decomposable cone on this chart by
dimension 16. The interval calculation in \Source{final\_forms} checks the parabolic orbits
on the fixed points of \(X_z\), with sizes \(1,56,280,560\) and maxima \(o,b,c,z\). In
particular the \(P\)-orbit of \(b\) is smooth of dimension 16 and contains its Schubert
cell as an open subset. We can compute transverse multiplicities anywhere in this orbit by
equivariance. At the two chosen supports proper base change for stalks and its dual for
costalks identify the local maps after finite projection, since the inverse point is
unique. For a transverse slice take its inverse image first. The decomposition directions
for the orbit are unchanged, since on the nonzero decomposable orbit the projection is an
isomorphism and the slice equations are transverse by the Levi action.
Here uniqueness of the inverse point refers to the image before
resolution. The incidence fiber can have positive dimension.
The comparison respects the map from sections supported at the point
to the stalk by naturality of the open-complement triangle. Thus we
identify the maps themselves on the two slices.

\subsection{A proper model with smooth source}

Over each \(W\) the contact double cover is finite, hence small. Its IC pushforward splits
as the constant IC plus the IC of the sign system on the open orbit, since interchanging
the two volumes negates the determinant coordinate. This is valid over every field here by
middle extension under a finite map and invertibility of 2.

To compute local maps for the sign IC, we shall realize it inside
a direct image from a smooth variety. The starting point on the
dual side \(\bigwedge^3 W^*\) is the resolution of the decomposable
cone by the total line \(\det U\) on \(\mathrm{Gr}(3,W^*)\), with
normalizing shift 10. The only non-open fiber is the zero section, whose forms are
multiplication by the Plücker class up to sign. The nine maximal-minor gcds above give
total rank 17 in our fields. The shifted point summands account for these 17 ranks and the
remaining object is the IC of the cone by the same link computation as in \S~\ref{sec:18} above.

We need this splitting as \(W\) varies. The maps from and to shifted
point objects are represented by classes on the zero section and
their Gysin maps. Schur classes of the tautological bundles lift
bases for the nondegenerate minors in each degree to
\(\mathrm{GL}_6\)-equivariant cohomology. Their composite matrix has diagonal blocks the
ordinary invertible minors and off-diagonal entries only in strictly positive cohomological
degree, by homogeneity. Ordered by shifts it is triangular by blocks, so its inverse uses a
finite sum. This splits the point summands equivariantly. The complement is the equivariant
middle extension by the stalk and costalk bounds after forgetting equivariance.

The normalized Fourier--Sato transform takes this splitting to the
trivector space. We use the equivalence on conic perverse sheaves
and the linear subbundle formula. For the field-coefficient formalism see
Achar--Henderson--Juteau--Riche \cite[\S~2.7]{AHJR1} and \cite[\S~2.4]{AHJR2}. The
subbundle formula also follows fiberwise by compact support cohomology of a half-space,
which vanishes off the annihilator, and the complex orientation on it. The line goes to its
annihilator of rank 19, hence the new proper direct image is shifted by \(9+19=28\). The 17
point summands become shifted constants. The remaining simple perverse sheaf has generic
rank one. Indeed at a sum of complementary volumes the fiber is the Plücker hyperplane in
\(\mathrm{Gr}(3,6)\) with Euler characteristic 18. The determinant-one tori of the two
triples fix exactly the 20 coordinate planes except for the two triples themselves on this
hyperplane, and Euler characteristic equals that of the fixed points. Each of the 17
constant summands has positive Euler sign there, since the original point summands are
evenly shifted and the vector space has even dimension. The residual Euler characteristic
is 1. On the open orbit equivariance now gives a rank-one system. The trivial system would
give the constant IC, whose inverse transform has point support. The component group
computed above leaves only the sign. This proves the identification equivariantly, so one
can descend on the frame bundle of the varying six-plane. Alternatively perform the linear
subbundle transform relatively. These arguments use the field version of Fourier
equivalence and do not use a characteristic-zero decomposition theorem with modular
coefficients.

After pushforward of the families to \(\bigwedge^3 V\), the family
of constants has \emph{zero} local maps on both transverse slices in
question. Indeed \(\operatorname{Tot}(\bigwedge^3
W)\) over \(\mathrm{Gr}(6,V)\) maps by a small resolution of the support-at-most-six locus.
Its dimension is 32 and support recovers \(W\) regularly on support six. For supports
\(5,3,0\) the fiber dimensions are \(2,6,12\) and the codimensions \(7,16,32\). On a
five-space dualize to alternating two-forms of rank four or two to get these strata, of
dimensions \(25,16,0\) in the ambient space. The strict inequalities give the IC bounds on
each transverse slice and force the map to vanish. Thus adding or dropping copies of these
shifted constants does not change any measured rank. We are reduced to the proper
projection to \(\bigwedge^3 V\) from the smooth variety
\[
 Y=\{(W,U,\omega):\dim W=6,\ U\in\mathrm{Gr}(3,W^*),
   \ \omega\in\bigwedge^3 W,\ (\det U)(\omega)=0\},
 \qquad \dim Y=40 .
\]
The base shift 12 was included. The identification concerns ranks of canonical maps, so it
does not require fixing the scalar of a self-duality.

\subsection{Two integral pairings}

We compute the intersections of supported cycles integrally and
only then reduce to the coefficient field. The rational expressions
from localization evaluate integers, so none of their denominators
has to be inverted in that field. With the ordinary complex
orientations we may ignore a common sign in each integral. Our
notation is \(D(I,L)=\prod_{i\in I,j\in L\setminus I}(j-i)\),
\(s(I)=\sum_{i\in I}i\), and \(e_2(I)=\sum_{i<j\in I}ij\).

At zero the fiber is the smooth flag base of dimension 21. We pair
its fundamental class with itself cut by \(c_1(W)^2\), or put
\(c_1(W)\) on each side. Both give the same Euler integral of the
rank-19 bundle times \(c_1(W)^2\). With \(L=\{1,\ldots,8\}\) it has
absolute value
\[
 \left|\sum_{|J|=6,\ I\subset J,\ |I|=3}
 \frac{s(J)^2\prod_{K\subset J,\ |K|=3,\ K\ne I}s(K)}
 {D(J,L)D(I,J)}\right|=18 .
\]
The sign from the dual Grassmannian is constant. The dimensions paired are \(21,19\) and
\(20,20\) in a smooth 40-fold.

At the decomposable point write \(V=A\oplus Q_0\), with \(\dim A=3\), and take the volume
of \(A\). Fix its \(\bigwedge^3 A\) component and set the \(\bigwedge^2 A\otimes Q_0\)
component to zero. These 16 coordinates are tangent coordinates on the decomposable orbit.
Equivariance makes the inverse slice smooth along its fiber, of dimension 24. The fiber is
inside the 15-dimensional relative Grassmannian
\[
 Z=\{J\in\mathrm{Gr}(3,Q_0),\ U\in\mathrm{Gr}(3,(A\oplus J)^*)\}
\]
and is defined by noninvertibility of \(U\to A^*\). In fact \(W\) must contain \(A\) and so
equals \(A\oplus J\). On the complement of the fiber, the bundle \(U\) is isomorphic to
\(A^*\). Consequently
\[
 z_2=c_2(U)-c_2(A^*)
\]
capped on \(Z\) lifts to a supported cycle of dimension 13 by the localization exact
sequence in Chow groups. This works equivariantly for the diagonal torus with determinant
one on \(A\), by the same exact sequence. Multiply the lift by \(h=c_1(J)\) and \(h^2\). We
pair the lift with its \(h^2\) multiple and the \(h\) multiple with itself.

Here are the localization details, including the singular fiber. Its fixed points are the
coordinate \(J\)'s and triples \(I\subset A\cup J\) with \(I\ne A\), using the dual
coordinates for \(U\). The coefficients of the localized supported class are determined by
pushing to smooth \(Z\), since fixed-point inclusions there are injective after
localization. They are \((e_2(I)-e_2(A))/(D(J,Q_0)D(I,A\cup J))\) up to sign. For the
resolved slice the tangent character is that of \(Z\), plus the triples in \(A\cup J\) with
at most one \(A\) coordinate, minus the line \((\det U)^*\). Indeed the additional base
directions \(\operatorname{Hom}(A,Q_0/J)\) cancel the corresponding orbit directions using
\(\det A=1\). The other orbit directions cancel the triples with at least two \(A\)
coordinates. The one equation from the annihilator bundle subtracts the indicated line.
Multiply the two fixed-point coefficients by the slice Euler class to intersect in the
smooth slice. With weights \(A=(-7,2,5)\), \(Q_0=(11,17,23,31,41)\), and \(X=A\cup J\), the
resulting absolute value in both cases is
\[
 \left|\sum_{\substack{J\subset Q_0,\ |J|=3\\I\subset X,\ |I|=3,\ I\ne A}}
 \frac{s(J)^2(e_2(I)-e_2(A))^2
          \prod_{K\subset X,\ |K|=3,\ |K\cap A|\le1}s(K)}
      {D(J,Q_0)D(I,X)s(I)}\right|=9 .
\]
The dimensions paired are \(13,11\) and \(12,12\). The localization formula used here is
ordinary equivariant self-intersection, or Edidin--Graham \cite{EG} applied to supported
classes. Noncompactness of the smooth ambient space causes no issue since the intersections
have proper support. Both sums are evaluated by \Source{final\_forms}.

For a short check of both numbers, the equivariant integrals on a
point have degree zero, so we can specialize the rational functions.
The following eight weights work for both integrals.
\[
 A=(-3,1,2),\qquad Q_0=(-5,-1,0,3,4),\qquad L=A\cup Q_0.
\]
In the second sum first cancel \(s(I)\) whenever \(|I\cap A|\le1\).
Otherwise \(s(I)=q-a\) with \(q\in Q_0,\ a\in A\), since \(s(A)=0\)
and \(I\ne A\). Thus all remaining denominators are nonzero.

The zero-sum triples of \(L\) are \(A\) and the five triples in the
last five rows of the middle column below. Their pairs in \(Q_0\)
form the cycle \((-5,3,0,-1,4,-5)\). Hence every three-set in \(Q_0\)
contains such a pair. Every six-set in the first sum contains a
zero-sum triple too. Indeed if it omits a member of \(A\) and one
of \(Q_0\), at most four edges are lost. If it omits two members of
\(A\), the remaining one occurs on some edge. In either case a term
survives only if the relevant triple is unique and is \(I\).
The entries below are the summands with the signs as displayed in
the formulas. For the first three one can cancel the nine factors
from triples meeting \(I\) twice, leaving
\[
 \frac{\prod_{K\subset J,\ |K|=3,\ K\ne I}s(K)}{D(I,J)}
 =s(J)\prod_{i\in I,\ r\in J\setminus I}(s(J)+i-r).
\]
\[
\begin{array}{c|rcr|r}
  &\multicolumn{3}{c|}{I}&\text{term}\\ \hline
 L\setminus J=(1,3)    &-3&-1&4& 9/4\\
 (-3,1)                 &-5& 2&3&-9/2\\
 (-5,-3)                &-1& 0&1&81/4\\ \hline
 J=(-5,-1,0)            &-1& 0&1&9/5\\
 (-5,-1,3)              &-5& 2&3&9/5\\
 (-5,0,4)               &-5& 1&4&-3/10\\
 (-1,3,4)               &-3&-1&4&-9\\
 (0,3,4)                &-3& 0&3&147/10
\end{array}
\]
The two blocks sum to \(18\) and \(9\), respectively.

The first pairing and its transpose give two different graded ranks at each point. The
middle pairing gives a third. Since 18 and 9 are units in the fields in question, \eqref{eq:24}
forces zero leading-column corrections at \(o\) and \(b\), as claimed. Together with the
removal of \(c\) this proves \(C_z^{(p)}=C_z\). In particular this proof includes
\(p=5,7\).

\section{Generation in the two largest exceptional types}\label{sec:19}

We seek a finite source for each required local generator with
the correct orbit bound. We can recognize such a source by
comparing two integers. One comes from the finite representations
seen by the source, the other from the dimension of a Springer
fiber. The orbit bound of \S~\ref{sec:11} orders these integers
even before we compute either of them.

Fix a vertex \(y\) and a local trivial-system type \(E\).
For each maximal affine parabolic \(H\), write \(\mathcal A_p(H)\)
for the types available by ideal membership in \S\ref{sec:11}
and \(\mathcal C_p(H)\) for the list certified by the rules below.
For a collection \(\mathcal S\) of such sets put
\[
 m(\mathcal S,E)=\max\{a_H(F): H\text{ maximal},\,
 F\in\mathcal S(H),\ n_{H,F;y,E}>0\}.
\]
The identity at the regular orbit bound supplies degree zero if needed.
For every local type tested below the program finds at least one
listed source with positive multiplicity. Define
\[
 m_{\mathrm{list}}(E)=m(\mathcal C_p,E),\qquad
 m_p(E)=m(\mathcal A_p,E),\qquad
 d(E)=d_G(G O_M(E)).
\]
Then
\[
 \tag{25}\label{eq:25} m_{\mathrm{list}}(E)\le m_p(E)\le d(E).
\]
The first inequality uses only \(\mathcal C_p(H)\subseteq\mathcal A_p(H)\).
The second follows from \eqref{eq:15a} and the Springer dimension formula.
If a listed source attains \(d(E)\), its bound is exactly \(G O_M(E)\).
Indeed \eqref{eq:15a} gives containment in the closure, and a proper boundary
orbit has strictly larger Springer dimension. This argument also
distinguishes incomparable orbits of equal dimension.

We shall prove equality at the two ends of \eqref{eq:25} whenever
the ambient Springer fiber dimension is at least the cutoff in
Proposition~\ref{prop:cutoff}. The two calculations give multisets
indexed in quite different ways. The pointwise inequality will
let us compare their upper tails without matching individual
representations to diagrams.

\subsection{Reconstructing the finite data}

We begin with the character tables and families needed to recognize
the sources. The routines \Source{WeylTable}, \Source{Sub} and
\Source{etab} require no imported character values, family lists,
Springer assignments, coverage rows, cutoffs or closure tables.

In type A the characters are obtained from partitions by the
Murnaghan--Nakayama rule on beta numbers. In type D the signed
cycle types \((x,y)\) have an even number of negative cycles. Their ordinary
signed-group centralizer size is \(2^{\ell(x)+\ell(y)}z_x z_y\), \(z_x=\prod_i
i^{m_i}m_i!\). A class splits precisely for \(y=\varnothing\) and every part of \(x\) even.
The permutation representative specifies the positive split class,
and conjugation by one sign change gives the other. Equivalently,
we can propagate signs around each cycle to conjugate it to a
positive permutation. The product of the propagating signs is
well defined on the split types, since the ambiguity is even.

For an ordered bipartition \((\alpha,\beta)\), the induced character
from the diagonal sign subgroup and its little group is a sum over
assignments of whole cycles to the two colors of the required sizes.
Each assignment contributes the product of the two symmetric group
characters, with a minus sign for each negative cycle assigned to the
second color. Unordered distinct pairs give the restrictions to D.
For \(\alpha=\beta\) the two values are half the induced character
plus or minus half the trace of color interchange. This trace is
zero on nonsplit classes and
on the positive split class equals \(2^{\ell(x)}\chi_\alpha(x/2)\). Indeed every cycle must
alternate colors to contribute to the trace after interchange, with two choices. Tracing
the swap of the tensor factors gives the character of the square on one color. Odd
conjugation negates that trace. The first polynomial degree is
\(2n(\alpha)+2n(\beta)+\min(|\alpha|,|\beta|)\), where \(n(\alpha)=\sum(i-1)\alpha_i\).
This follows by sorting monomials according to the odd exponents and using the first Specht
degrees in the squared variables. For equal colors the two halves have the same first
degree by odd conjugation.

In type E we start with words in simple reflections from the
conjugacy representatives in Chevie.jl \cite{Chevie}. We need no
assumption about the words. The cycle partitions of their root
permutations, supplemented in \(E_7\) by the partition after
multiplication by \(-1\), give respectively 25, 60 and 112 distinct
conjugacy invariants. These are the full numbers of classes by
Carter \cite{Carter}. The invariants therefore identify the class
of any product without a class fusion table. If \(R_{ij}\) counts
reflections taking representative \(i\) into class \(j\) by
multiplication, class sizes follow from \(s_i R_{ij}=s_j R_{ji}\)
starting with \(s_1=1\). The graph is connected since reflections
generate the group. The totals are \(51840,2903040,696729600\).

The same counts give a central operator. The reflection sum acts
on class functions by \(R\). Its eigenvalue on an
irreducible is an algebraic integer and is rational since a reflection has eigenvalues
\(\pm1\), so the spectrum is in \([-N,N]\cap\mathbb Z\). The delta function at the identity
has every irreducible component nonzero. Applying products of \(R-t\) to it, allowing
scalar rescaling, therefore finds all eigenvalues. On characters,
however, the denominators of the Lagrange projectors are essential.
The exact projectors preserve integral irreducible multiplicities
even when several irreducibles share an eigenvalue.

We begin with the exterior powers of the reflection character,
computed by Newton identities, and the root permutation character.
After removing known components by scalar products we repeat the
calculation with tensor products. A residual virtual character of
squared norm 1 is irreducible up to sign, and positive dimension
fixes the sign. Only such rows are retained. Their number reaches
the number of classes, and the program checks full orthogonality
in every table. Inverting the alternating exterior series gives
the symmetric powers and hence the first degree \(b\) in which
each row occurs. The pair \((\dim,b)\) separates these E rows.

In each irreducible simply laced type other than A, let \(a'(F)\)
be the maximum family degree on restriction to the maximal proper
standard parabolics. The recursion for the family degree is
\[
 a(F)=\max\{a'(F),\,a'(F\otimes\det)-N\chi_F(s)/\dim F\}.
\]
This is the equal-parameter recursion of Geck--Iancu \cite[\S~2]{GI}.
Maximal parabolics suffice by transitivity and monotonicity.
Suppose \(E_1,E_2\) belong to the same family of a maximal proper
standard parabolic and \(F_i\) is a constituent of the induction
of \(E_i\). We join \(F_1\) and \(F_2\) when \(a(F_i)=a(E_i)\)
for each \(i=1,2\). In that case we also join their determinant
twists. Taking the transitive closure gives the families, as in
Geck \cite[Definition~2.7 and Theorem~2.8]{Geck}.
A step from a smaller parabolic factors through a maximal one with
equal degrees. Each family has exactly one
\(a=b\) member, its special type. In A all families are singletons with \(a=b=n(\alpha)\).

For the comparison we need only the \emph{set} of trivial-local-system
types. By Lusztig \cite[Theorem~1.5(a) and \S~1.9(c)]{LusUnip} these
are the special types and their minimum-degree inductions from the
proper full-rank one-node deletions of the extended diagram. A node
of mark one gives the full group again. For each special input
the constituent with unchanged \(b\) is unique, as the calculation
also verifies. The relevant diagrams are simply laced. Disconnected
diagrams give Cartesian products.

The extra node in the code is minus the highest root, listed last. Subsystem embeddings are
made by substituting simple roots. To restrict a character, evaluate on the resulting
products of ambient reflection permutations and take the ordinary inner products. In
particular the two occurrences
\[
 \left.\phi_{175,36}\right|_{E_6+A_2}\supseteq\phi_{10,9}\boxtimes[3],
 \qquad
 \left.\phi_{175,36}\right|_{A_2+A_1+A_5}
       \supseteq [3]\boxtimes[2]\boxtimes[3,3]
\]
are verified directly, each with multiplicity one. These are useful cross-checks. The
computation below uses the entire restriction and phase matrices.

\subsection{An independent ordinary block calculation}

The ordinary block calculation asks whether a selected spherical
element acts nontrivially on a given block and whether that block
has the least family degree among those it meets. The data needed
from the character calculation are the dimensions, family degrees
and character values on two conjugacy classes, represented by a
reflection and a product of adjacent simple reflections. The routine
\Source{central\_test} combines these data with the coset action and
the coefficients of the spherical vector at parameter one.

On the coset permutation module with orthonormal basis \(\delta_i\), form the self-adjoint
central operator
\[
 T=\sum_{\alpha>0}s_\alpha+
 257\sum_{\substack{\alpha,\beta>0\\\alpha+\beta\in\Phi}}s_\alpha s_\beta .
\]
The second sum uses ordered pairs. Every \(A_2\) has a unique positive simple system and
gives its two oriented rotations. All these products are conjugate by the Weyl group, as
any \(A_2\) span in a simply laced group is a Levi root system and the edges are conjugate.
The two counts \((r,t)\) are \((63,672)\) and \((120,2240)\). On the positive
representation \(\det\otimes F\) the scalar is
\[
 \lambda_F=(-r\chi_F(s)+257t\chi_F(st))/\dim F .
\]
The number 257 separates the two integer class scalars since the first has absolute value
at most 120. The program checks directly that each target has a unique scalar. Repetitions
elsewhere are allowed.

Let \(\Lambda\) be the set of distinct scalars,
\(f_\lambda(X)=\prod_{\mu\ne\lambda}(X-\mu)\) with \(\mu\in\Lambda\), and
\(z=f_{\lambda_F}(T)\delta_1\). It suffices to compute \(z\) on \(W_J\)-orbits of cosets,
since \(\delta_1\) is the base coset and the operator is central. For \(C_x\) in the
spherical ideal write \(q=\sum_i q_i\delta_i\), with \(q_i\) its standard spherical
coefficients at 1. This identifies \(H_{u_i}C_{w_J}\) with \(\delta_i\) at 1. The check
\((q,z)\ne0\) proves that \(C_x\) has nonzero action on the target. For the three
nontrivial \(E_7/E_6\) targets we just need occurrence in the permutation module, verified
by \(z_1\ne0\).

To check the ordinary family too, for \(a=a(F)\) let
\[
 P(X)=\prod_{\mu:\ \min_{\lambda_D=\mu}a(D)\ge a}(X-\mu).
\]
All blocks of strictly smaller \(a\)-value survive this polynomial. A collision across the
cutoff can only strengthen the test. With \(u=P(T)^2\delta_1\),
exact integer evaluation gives
\[
 \|P(T)q\|^2=\sum_{i,j}q_iq_j\,u(u_i^{-1}u_j W_J)=0
\]
in all ten action checks. This identity uses centrality and the minimal coset words
\(u_i\). Thus no block of smaller \(a\)-value occurs. The ordinary finite cell filtration
identifies the blocks in each two-sided layer with its family after determinant twist. The
ideal generated by \(C_x\) has a nonzero projection to its own layer, and every strictly
smaller layer has strictly larger \(a\)-value. Hence the least detected \(a\) is \(a(x)\),
and any detected block at that value gives the family of \(x\). The resulting \(a\)-values
in the nine rows of the table below are \(22,25,32,74,91,32,47,52,32\). The dimension
comparison below needs only the family degree, even when two orbits have the same
dimension.

\subsection{Accounting for the source blocks}

The nine source choices and their ten target blocks are those of
Tang \cite[Table~3 and Proposition~7.4]{Tang}. We recompute the actions
and certify the larger ranges of coefficient primes indicated here.

\begin{center}
\small
\begin{tabular}{@{}lcl@{}}
\toprule
Entry & Standard block & Justification \\
\midrule
\(E_7:2:43\) & \(\phi_{189,22}\) & \eqref{eq:23} \\
\(E_7:2:259\) & \(\phi_{15,28}\) & \S~\ref{sec:18} at odd primes \\
\(E_8:18:1540\) & \(\phi_{1400,32}\) & \eqref{eq:23} \\
\(E_8:8:191\) & \(\phi_{35,74}\) & \S~\ref{sec:18} left order \\
\(E_8:8:232\) & \(\phi_{8,91}\) & \S~\ref{sec:18} left order \\
\(E_8:2:2611\) & \(\phi_{1050,34}\) & \S~\ref{sec:18} at odd primes \\
\(E_8:1:418\) & \(\phi_{560,47}\) & \eqref{eq:23} \\
\(E_8:1:1356\) & \(\phi_{210,52},\phi_{50,56}\) & \S~\ref{sec:18} at odd primes \\
\(E_8:2:2794\) & \(\phi_{175,36}\) & \S~\ref{sec:18}, \eqref{eq:24} and both forms for \(p>3\) \\
\bottomrule
\end{tabular}
\end{center}

In addition the \(E_7:7\) quotient supplies \((7,46),(27,37),(21,36)\) at every prime. To
justify the use of the quotient as a whole, \( \mathbb C[H] C_{w_J}\) and every ordinary
family downset have bases given by subsets of the ordinary canonical basis. Their
intersection therefore has the common subset as basis. A block occurring in the quotient
has a nonzero row in this intersection for its own downset, by semisimplicity. The left
order test of \S~\ref{sec:18} supplies every vector in that intersection at the stated bound. The
same reasoning works for the two spin quotients in D. In ranks 4 through 8
\Source{final\_forms} checks that every column in both has singleton envelope, even at 2.
By the sign-subgroup calculation in \S~\ref{sec:20} these supply all unordered pairs of single
columns, including both halves of a balanced pair.

\subsection{A certified list of sources}

The routine \Source{valid} constructs the list \(\mathcal C_p(H)\)
in \eqref{eq:25} for each irreducible group \(H\). For a product
of groups, \Source{subvalid} takes the Cartesian product of the
certified lists of the factors. The initial entries are as follows.

\begin{enumerate}
\item At every prime we include all types in A and \(E_6\), and all
one-dimensional types. In the irreducible simply laced groups here
the latter are the identity and longest blocks.
\item Each D factor contributes the blocks from the spin quotients
just considered. At \(p\ge5\) we include also
\(\{(2,2,2),\varnothing\}\) in \(D_6\) and \(\{(2,2,2,1,1),\varnothing\}\) in \(D_8\),
proved in \S~\ref{sec:20} with \((A,R)=(3,3),(5,3)\). No full type D basis comparison is assumed.
\item In \(E_7\) and \(E_8\) we include the blocks above at the
indicated primes.
\end{enumerate}

For each maximal proper finite standard parabolic \(H'\subset H\)
and each recursively certified type \(F'\in\mathcal C_p(H')\), we
include every constituent \(F\) of \(\operatorname{Ind}_{H'}^H F'\)
with \(a_H(F)=a_{H'}(F')\). This is the propagation rule of \S~\ref{sec:11}
applied only to the certified lists. These lists need not exhaust
the available blocks. In particular we make no inference about
parity at an untested smaller prime by change of coefficients.
In vertex order \(1,\ldots,n,0\) the resulting counts for maximal
affine parabolics are

\begin{center}
\small
\begin{tabular}{@{}lcl@{}}
\toprule
Type & Prime & Counts of certified blocks \\
\midrule
\(E_7\) & 2 & 72, 22, 33, 50, 33, 72, 56, 56 \\
 & 3 & 72, 22, 33, 50, 33, 72, 57, 57 \\
 & \(\ge5\) & 74, 22, 33, 50, 33, 74, 58, 58 \\
\addlinespace[3pt]
\(E_8\) & 2 & 94, 30, 44, 66, 49, 90, 75, 112, 95 \\
 & 3 & 94, 30, 44, 66, 49, 90, 75, 114, 99 \\
 & \(\ge5\) & 97, 30, 44, 66, 49, 90, 75, 116, 101 \\
\bottomrule
\end{tabular}
\end{center}

\subsection{Two independent calculations at each vertex}

At a fixed vertex the certified list and the local multiplicities
give \(m_{\mathrm{list}}(E)\) for each local trivial-system type
\(E\). The diagrams give the multiset of values of \(d(E)\)
independently, without assigning a diagram to each \(E\).

To compute \(m_{\mathrm{list}}\) in \eqref{eq:25}, \Source{orbit} enumerates the orbit modulo the
coroot lattice of the vertex \(\omega_i^\vee/\theta_i\), where \(\theta_i\) is the mark.
The affine deletion gives zero. The factors \(\theta_i\) in \(E_8\)
and \(2\theta_i\) in \(E_7\) clear the denominators. The orbit
sizes are checked against group indices, and breadth-first paths
give transporters.

For each source conjugacy representative \Source{affine\_part}
computes its translation. The generator at node 0 acts by reflection
in the highest root followed by translation by that root. The
program stores the pairings of the translation with the simple
coroots. At each fixed vertex in the orbit we classify the transported
linear action in \(M\). Ordinary conjugacy counting gives
\(|W_0|s_j^M/(|M|s_i^{W_0})\) for the count of local class \(j\)
inside ambient class \(i\). This checks the counts and also
simplifies the case of a single possible class and zero translation.

In the trace formula \eqref{eq:15} each phase may be replaced by
its Galois average, since the multiplicities are rational integers
and the other coefficients are rational. At orders \(1,2,3,4,5,6,8\)
the averages multiplied by four are \(4,-4,-2,0,-1,2,0\), respectively.
All divisions are checked and all multiplicities are nonnegative.

Interchanging the vertices transposes the matrix. Indeed, writing
the sum
with a factor \(1/(|H||M|)\) over \(w\in W_0,\ h\in H,\ m=whw^{-1}\in M\),
we choose \(w\) to move the orbit point to the base. If \(y=\exp(2\pi i\zeta)\) then the phase exponent is
\[
 \langle\zeta,(1-m)w\xi\rangle
   =\langle\xi,(1-h^{-1})w^{-1}\zeta\rangle .
\]
Interchanging \(w,h,m\) with \(w^{-1},m^{-1},h^{-1}\) preserves
the real character values. This proves the transpose identity used
in \Source{matrix}, which also checks symmetry on the diagonal and
ordinary restriction at the zero vertex.

For the right side of \eqref{eq:25} we compute the \emph{multiset}
independently by listing local complex orbits. Type A gives all
partitions with their \(\mathfrak{sl}_2\) strings. Type D gives
partitions of \(2n\) with even parts of even multiplicity. After
sorting the upper half of the vector eigenvalues, we include both
signs of the last coordinate when it is nonzero, precisely the
very-even case. In type E we include zero and the candidates left
by the necessary conditions and rational rejections of \S~\ref{sec:3}.
Every genuine diagram occurs, so agreement with the number of
trivial-system types computed above proves completeness and rules
out spurious diagrams. This count says nothing about completeness
of the source list.

The components are independent. Solving for the ambient cocharacter
in the embedded root basis gives its values, which are checked
for integrality. The dimension in question is
\[
 d_G=\#\{\alpha>0:\alpha(h)=0\}
       +\frac12\#\{\alpha>0:|\alpha(h)|=1\}.
\]
Indeed the centralizer dimension is \(\dim\mathfrak g(0)+\dim\mathfrak g(1)\) by the
strings of a triple, and \(2d_G\) is this dimension minus the rank. This counts each orbit
once, including the signs at a D fork. The two algorithms need never identify which local
diagram goes with which type.

As an additional check, the verifier records which local entries have a unique maximizing
source among the computed candidates equal to the last \(E_8\) or pure \(D_8\) block. For
\(p\ge5\) these are precisely \((10,9)\boxtimes[3]\) and \([3]\boxtimes[2]\boxtimes[3,3]\)
above at degree 32 for the \(175\), and \(\{(3,3),(1,1)\}\) on \(D_8\) and
\(\{(3,1),(1)\}\boxtimes[4]\) on \(D_5+A_3\) at degree 24 for the pure \(D_8\) block. This
is uniqueness within the enumerated list only. Here square brackets on type A factors
denote Specht shapes.

\subsection{Pointwise equality from the upper tails}

\begin{prop}[Generation above the cutoff]\label{prop:cutoff}
In \(E_7,E_8\), if each orbit in \(U\) has Springer fiber dimension
at least the cutoff \(c\) below, then \(L^0_U=K^p_U=I_U\).
\end{prop}

\begin{proof}
For \(p=2,3\) the cutoff \(c\) is the minimum of the ambient
dimensions \(d_G\) among diagrams of height strictly less than
\(2p\), computed at the zero vertex by \Source{hstat}. For
\(p\ge5\) we take \(c=0\). At \emph{each} vertex \Source{verify}
compares the multiplicity of every degree at least \(c\) in the
multisets of \(m_{\mathrm{list}}\) and \(d\), and checks the
difference of the upper-tail sums below. Only the totals over
all vertices are displayed in the table.

\begin{center}
\small
\begin{tabular}{@{}lccrr@{}}
\toprule
Type & Prime & \(c\) & At or above \(c\) & All local entries \\
\midrule
\(E_7\) & 2 & 28 & 91 & 352 \\
 & 3 & 18 & 175 & 352 \\
 & \(\ge5\) & 0 & 352 & 352 \\
\addlinespace[3pt]
\(E_8\) & 2 & 56 & 98 & 567 \\
 & 3 & 36 & 259 & 567 \\
 & \(\ge5\) & 0 & 567 & 567 \\
\bottomrule
\end{tabular}
\end{center}

For \(x_+=\max(x,0)\), equality of the two upper tails at the fixed
vertex gives
\[
 \sum_{E}
 \Bigl((d(E)-c+1)_+-(m_{\mathrm{list}}(E)-c+1)_+\Bigr)=0 ,
\]
where \(E\) ranges over its local trivial-system types. Each summand is
nonnegative by \eqref{eq:25}. If \(d(E)\ge c\), the first positive part is
strictly positive, even for \(d(E)=c\). Equality of the two terms
therefore forces
\[
 m_{\mathrm{list}}(E)=m_p(E)=d(E)\qquad(d(E)\ge c).
\]
A source in the certified list attains this value. We need no
assumption that this list is exhaustive. The discrepancies printed
below \(c\) compare the list alone with the dimension multiset and
establish no failure of the unrestricted comparison. For example, degree
32 in \(E_8\) at \(p=3\) lies below the cutoff 36. The height bound
in \S\ref{sec:3} applies to a label attained at an actual integral
base. We do not apply it to an unrestricted finite parabolic index.

Now let \(U\) be any downset in the stated degree range. At each
full-rank point and for every \(C\in D_y\), let \(E\) be its
trivial-system type. The ambient orbit belongs to the downset,
so a listed source attains \(d(E)\). By \eqref{eq:25} its block
has bound exactly \(G C\). Thus \eqref{eq:15} supplies \(U_C\)
in the completion of \(L^0_U\).

The completed sum of individual block ideals already contains
all the required local generators. The full-rank argument of
\S~\ref{sec:11} applies directly to the quotient \(I_U/L^0_U\).
Its support is empty, so \(L^0_U=I_U\). In particular,
\[
 I_U=L_U=K_U^p .
\]
Here the intersections allowed in the middle ideal were unnecessary.
\end{proof}

For \(p\ge5\) the proposition applies to every downset. For 2
and 3 we need it for \(U=\downarrow O_w\) at an actual integral
base. Each orbit there has \(d_G\ge d_G(O_w)\ge
c\) by the height bound and the definition of the cutoff. By
triangularity the leading modular vector belongs to \(K_U^p\).
Formula \eqref{eq:8} and the saturation comparison of \S~\ref{sec:4}
give \eqref{eq:HC} for both types, subject only to the pure D blocks
proved next.

\section{\texorpdfstring{The odd classical series and the \(D_8\) input}{The odd classical series and the D8 input}}\label{sec:20}

The first three subsections supply the orthogonal blocks still
needed in the exceptional types. We calculate the intersection
forms and recognize the ordinary families by restricting to the
subgroup of sign changes. We then turn to the classical groups in
arbitrary rank, adapting the column choices of Tang \cite{Tang}.

Here the use of intersections in \eqref{eq:14} allows different
sources for different column prefixes. For example, a pair of
columns of heights four and two has the same total as two columns
of height three. The latter pair gives the required sum at the
second column but falls short at the first. We shall use another
source for that first inequality. To combine the two bounds we
must exhibit the same local polynomial in both completed ideals.

\subsection{Conventions and elementary sources}

Let \(B_m\) denote the signed permutation group and \(D_m\) its
even-sign subgroup. We write \([a]=1^a\), so \([a]+[b]\) denotes
the \emph{rowwise sum} of two single-column partitions. Thus we
can specify either component of a bipartition by listing its column
heights. In the usual little-group convention the second color
corresponds to the nontrivial sign of an individual coordinate.
Tensoring with determinant transposes and interchanges colors in B,
and transposes the unordered pair in D. All labels for available blocks below are in the
natural convention of \S~\ref{sec:11}.

The polynomials that will occur in several ideals are products of
two kinds of factors. On disjoint sets of coordinates let
\[
 D_a(I)=\prod_{i<j\in I}(t_i^2-t_j^2),\qquad
 B_b(J)=\prod_{i\in J}t_i\,D_b(J).
\]
For \((\alpha,\beta)\) a minimum polynomial is the product over columns \(\prod_j
D_{\alpha'_j}B_{\beta'_j}\). Indeed diagonal signs separate choices of odd variables, and
after removing their product the least copies are ordinary column Specht polynomials in the
squares. Their uniqueness follows from the first Specht degree \(n(\alpha)\) and
multiplicity one, or from the divisibility by column Vandermondes at equality in the degree
bound. The total degree is \(2n(\alpha)+2n(\beta)+|\beta|\). On restriction to D, choose
the ordering with \(|\alpha|\ge|\beta|\). For the distinguished labels below, equality of
sizes forces equal partitions. In the equal case the span contains both minimum halves,
interchanged by an odd change of sign. In rank two \(D_2=A_1^2\), and \(D_3=A_3\). A formal
\(D_1\) is a free coordinate with identity group. Empty factors are omitted.

For every odd prime all the blocks \(([a],[b])\) and \(\{[a],[b]\}\), including both
balanced D halves, are available. To see this, consider the
permutation parabolic \(S_{a+b}\) at a spin node.
By Baine \cite[Theorem~9.1]{Baine}, the spherical columns are ordinary at these primes for
the minuscule realization. For B/C interchange, the finite flag moment graphs over any
field of odd characteristic have the same edge ideals and satisfy GKM. Their nonparallel
root lines \(e_i,e_i\pm e_j\) are distinct and 2 is invertible. Thus Fiebig--Williamson
\cite{FW} gives the same full-flag parity characters. Normalized smooth pullback of the
spherical characters gives exact maximal representatives, by positivity or by middle
extension. In the sign-subgroup decomposition of the signed-subset permutation module
\(B_m/S_m\) there is one \(((m-i),(i))\) for each \(0\le i\le m\), by the subsets of \(i\)
odd coordinates. For D restrict these representations. In the balanced case the two fork
embeddings exchange halves, giving both. After twisting by determinant, the intersection of the ordinary
spherical ideal with the family downset gives availability as in
\S~\ref{sec:19}. The small ranks also follow from type A. In D the same argument applies at 2 whenever the quotient
calculation of \S~\ref{sec:19} supplies exactness.

To identify the family of a source we use the finite symbols
of Lusztig \cite[Ch.~4]{LusChar}. The two partitions are padded
with zeros to lengths \(l+1,l\) in B and \(l,l\) in D. Adding the
decreasing staircases ending at zero and pooling the entries gives
the multiset of the family. For its special representative we
distribute the entries in decreasing order alternately between the
rows, beginning with the first, and subtract the staircases. A repeated identical row
in D retains the fork label. The \(a\)-value is \(b\) of the special representative. In
particular in B the pair \(([x],[y])\) has special column heights
\(\min(x,y+1),\max(y,x-1)\), while in D a pair of single columns is special in the
decreasing orientation.

\subsection{Integral forms for orthogonal rank conditions}

We shall also need blocks in which two columns occur in the
same color. To obtain these blocks we
use a rank condition on an orthogonal Grassmannian. We first
compute the ranks of its local intersection forms over all fields
of characteristic zero or odd characteristic.

Fix \(A\ge R\ge1,\ n=A+R\). In a quadratic space of dimension \(2n+\epsilon\) take an
isotropic \(R\)-plane \(Z\), with \(Z^\perp=Z\oplus V,\ \dim V=2A+\epsilon\) and \(V\)
nondegenerate. Here \(\epsilon=1\) for B and 0 for D. In the isotropic Grassmannian take
\[
 X_i=\{U\subset Z^\perp:\dim U=R,\ U\text{ isotropic},\ \dim(U\cap Z)\ge i\}.
\]
We consider \(r\le R\) in B and \(r\le R-1\) in D, where \(r=R-i\).
The latter restriction keeps the image planes below maximal
isotropic dimension, even when the two parameters agree. The rank \(j\)
stratum for projection to \(V\) is a vector bundle with fibers
\(\operatorname{Hom}(L,Z/K)\) over \(\mathrm{Gr}(R-j,Z)\times\mathrm{OG}(j,V)\), for kernel
\(K\) and image \(L\). It is simply connected with even cohomology. The stabilizer of \(Z\)
is transitive there by its Levi and graph translations. The closed image of
\[
 Y_r=\mathrm{Gr}_{\mathrm{OG}(r,V)}(R,Z\oplus\mathcal U_r)
 \longrightarrow X_{R-r}
\]
is the stated variety, and the map is birational by uniqueness of the image plane at rank
\(r\). It is a Schubert closure since it is irreducible and stable by the Borel of a flag
containing \(Z\). In D all these isotropic planes in \(V\) are below maximal rank.

At rank \(j\) put \(a=A-j,\ K_0=R-j,\ k=r-j\). The transverse resolution is the total space
of \(\operatorname{Hom}(\mathbb C^{K_0},\mathcal U_k)\) on \(\mathrm{OG}(k,2a+\epsilon)\),
with fiber the zero section. Indeed, in a local frame for the
source \(R\)-plane we can mark \(j\) columns with independent
projections. Their span in \(V\) splits off together with a dual
isotropic frame. The marked frame varies smoothly. After subtracting
its components from the remaining columns we find that their dual
components vanish by orthogonality. The Gram equations now involve
only the residual \(2a+\epsilon\) coordinates. The
graph coordinates into \(Z\) are smooth parameters with an open independence condition. The
containing \(r\)-plane modulo the marked span is just an isotropic \(k\)-plane in the
residual space containing those remaining columns. Forgetting the framing removes smooth
directions. This proves the slice assertion. Hence all local pairings are multiplication by
\(z^{K_0}\) followed by Poincaré duality, where \(z=c_k(\mathcal U_k)\). For \(k=0\) take
rank one.

\begin{proof}[Independence of the ranks in each degree]
The classical Borel presentation away from 2 applies to these
orthogonal Grassmannians over each of the fields in question. One derivation is to use the fibration for the inclusion of
compact Levi groups into the compact orthogonal group. The classifying space rings away
from 2 are the Chern classes for the unitary factor and the Pontryagin classes with
terminal Euler class in even orthogonal dimension. The restrictions of the positive
generators of the ambient ring form a homogeneous parameter sequence since the map on torus
invariants is finite. Thus they form a regular sequence in the polynomial Levi ring. The
change-of-rings spectral sequence has only Tor degree zero, giving the quotient
presentation, even when the characteristic divides the Weyl group order.

Let \(x_i\) be the formal Chern roots of the tautological plane, \(e_i,h_i\) elementary and
complete symmetric functions of the \emph{squares}, and \(c=a-k\). In the symmetric ring in
\(x_i\) the parameters \(e_1,\ldots,e_{k-1}, z=\prod x_i\) have only the origin as common
zero and \(z^2=e_k\). The ring is graded free of rank \(2^{k-1}\) over these parameters.
Indeed, lifts of a homogeneous basis modulo the parameters generate
by graded Nakayama, and regularity gives equality of Hilbert series.
The multiset of degrees of these lifts is the same over all the
fields. Since all the relations below involve only the parameters,
we can suppress this common free factor. Let
\[
 B=\mathbb{k}[e_1,\ldots,e_k]/(h_{c+1},\ldots,h_{c+k}),
\]
the ordinary Grassmannian ring with degrees doubled. Eliminating the complementary classes
using the inverse total Pontryagin polynomial gives in odd dimension \(B\oplus zB\) with
\(z^2=e_k\). In even dimension \(c\ge1\), and the residual Euler class \(w\) gives
\[
 z^2=e_k,\quad w^2=(-1)^c h_c,\quad zw=0,\quad
 h_{c+1}=\cdots=h_{c+k-1}=0.
\]
Indeed the top Euler class of the whole space gives \(zw\). These relations imply
\(e_kh_c=0,\ zh_c=0,\ we_k=0\), and \(e_kh_c=0\) gives \(h_{c+k}=0\) by the symmetric
recurrence. Thus the reduced module is
\[
 B\oplus z B/(h_c)\oplus w B/(e_k).
\]
There are no further relations. Reduction gives a surjection and the three dimensions sum
to \(2\binom ak\), the Bruhat cell count divided by \(2^{k-1}\), since the two quotients
are the Grassmannian rings for \((k,a-1),(k-1,a-1)\).

In the Schur bases, multiplication by \(e_k\) adds a full column and kills shapes outside
the rectangle. The map from \(B\) to \(B/(h_c)\) drops the last allowed width. Thus \(z\)
sends a basis in each summand either to zero or to distinct basis elements of the next
summand, and kills the \(w\) part. The same holds for its powers. Restoring the common free
factor proves field independence in every grade. Counting the surviving shapes gives total
ranks, writing \(K\) here for \(K_0\),
\[
\begin{aligned}
 M_B(a,2m,k)&=2^k\binom{a-m}{k},\\
 M_B(a,2m+1,k)&=2^{k-1}\left(\binom{a-m}{k}+\binom{a-m-1}{k}\right),\\
 M_D(a,K,k)&=M_B(a,K+1,k)\quad(K>0).
\end{aligned}
\]
Binomial coefficients outside their range are zero, and \(k=0\)
is understood separately as above. For the last line
\(z^{2m}\), \(m>0\), acts on widths \(c,c-1\) by shifts of \(m\), and \(z^{2m+1}\) leaves
width \(c-1-m\) on both.
\end{proof}

All fibers have free even cohomology. The parity intersection-form criterion,
Juteau--Mautner--Williamson \cite[Theorem~3.13]{JMW}, on these rank strata gives identical
graded multiplicities over every field of odd characteristic.
Induction on \(r\) in the displayed resolutions now gives the
ordinary graded characters for the top parity extensions, since
the contributions of all smaller supports are already determined. The strata are unions of Schubert cells, and the strict IC
bounds along the strata imply the bounds on the refined cells by smooth restriction along
the stratum and duality. Consequently these are ordinary IC characters on the flag as well.
Normalized smooth pullback gives the full-flag assertion as above.

\subsection{Recognition of the pure blocks}

It remains to identify the ordinary families supplied by these
resolutions. For that we need only the values at parameter one.
We compute the ungraded IC stalk totals on \(X_0\) in B and \(X_1\) in D. First consider
the rank-\(j\) image at projection rank zero for radical dimension \(K\), with
nondegenerate dimension \(2A+1\), and let its stalk total be \(F_j\). Taking the stalk of
the resolution of rank \(r\) gives
\[
 2^r\binom Ar=\sum_{j=0}^r M_B(A-j,K-j,r-j)F_j.
\]
The diagonal is one. The even-dimensional system through \(r=K-1\)
has the same coefficients with \(K\) replaced by \(K+1\), by the
last rank formula. Thus for \(L=K,K+1\), respectively, the required
stalk totals are the \(F_j(L)\) through \(j=K,K-1\) in the identity
\[
 (1+2t)^A=\sum_{j=0}^L F_j(L)t^j
 (1+2t)^{A-\lceil(L+j)/2\rceil}(1+t)^{(L-j)\bmod 2}.
\]
Indeed the coefficient of \(t^r\) gives the stated recurrence.
To expand the left side we write it as
\((1+2t)^{A-L}((1+t)+t)^L\). After selecting \(h\) copies of \(t\),
each pair of remaining factors gives \((1+t)^2=(1+2t)+t^2\).
Thus
\[
 F_j(L)=\sum_{\substack{0\le h\le j\\ h\equiv j\ (2)}}
 \binom Lh\binom{\lfloor(L-h)/2\rfloor}{(j-h)/2}.
\]
The identity holds in formal series even for \(A=K,\ L=K+1\),
where the exponents in the required terms \(j\le K-1\) are
nonnegative. The parity sums give \(F_K(K)=2^{K-1}\) and
\(F_{K-1}(K+1)=(K+1)2^{K-2}\) for \(K>0\), the latter by
\((L-h)\binom Lh=L\binom{L-1}h\), including value 1 at \(K=1\).
Applying this to the residual slice at defect \(k=\dim(U\cap Z)\) gives
\[
 f_B(0)=1,\quad f_D(0)=0,\qquad
 f_B(k)=2^{k-1},\quad f_D(k)=(k+1)2^{k-2}\quad(k>0).
\]

Here is a way of finding the ordinary family directly from these functions. It avoids any
identification of a signed Robinson--Schensted convention. At parameter one the spherical
vector in the permutation module on signed \(R\)-subsets has coefficient \(f(k)\) on an
underlying subset \(I\) with \(k=|I\cap Z|\), provided all those \(k\) signs are positive,
and zero otherwise. We identify \(Z\) with its coordinate index set. This follows from the
condition \(U\subset Z^\perp\) at coordinate flags. In D the
restriction of the same signed-set module from B suffices, since
unused coordinates permit the parity adjustment. Taking the Fourier
transform on the coordinate signs, we find that for a character
supported on \(S\), of size \(d\), the entry on
\(I\) is zero unless \(S\subseteq I\cap Z\), and otherwise it is \(2^{R-k}f(k)\).

For \(d=0\) this is a constant in B and a linear function of \(k\) in D, plus in either
case a nonzero multiple of the indicator \(k=0\). The unsigned subset module contains just
Specht types \((n-i,i)\), \(0\le i\le R\). The last occurs in the vector. Indeed, starting with a subset
entirely outside, alternation on \(R\) disjoint pairs joining members
of \(Z\) to distinct outside coordinates gives a column polytabloid
for \((A,R)\). Only the all-outside
term sees the indicator and the constant or linear part cancels (take \(R\ge2\) in D). For
\(d>0\) the coefficient on the remaining \(R-d\) subset is constant in B and linear in D.
Hence only the trivial representation of the remaining symmetric group, and possibly its
standard representation in D for \(d<R\), occur. The symmetric group on \(S\) acts
trivially. This uses just the permutation module on singletons to span the linear
functions.

Twist by determinant to return to natural block labels. For \(d=0\) the \(i\)-th label is
pure, with one partition \([n-i]+[i]\), in the second color for B. Sorting the two
staircases gives special representatives \(([i],[n-i])\) in B, and
\(\{(2,1^{n-i-1}),[i-1]\}\) in D for \(i\ge1\). In D at \(i=0\) the sign has degree
\(n(n-1)\). For \(i>0\) these degrees are
\[
 (n-i)^2+i(i-1),\qquad (n-i)(n-i-1)+(i-1)^2,
\]
respectively, decreasing up to \(R\). For \(d>0\) the constant term gives \(([d],[n-d])\)
in B or \(\{[n-d],[d]\}\) in D. Their degrees are \((n-d)^2+d(d-1)\) and
\((n-d)(n-d-1)+d^2\). The linear term in D gives \(\{(2,1^{q-1}),[d]\}\), \(q=n-d-1\ge A\).
It is special by interleaving and has degree \(q(q-1)+d^2\). All these degrees are at least
the indicated value at \(i=R\), by successive differences for \(d\le R\), respectively
\(d\le R-1\) for the linear term.

The least-\(a\) argument of \S~\ref{sec:19} therefore proves availability in the \emph{exact} family
of
\[
 \begin{array}{c|c|c}
 &F&F_{\mathrm{sp}}\\\hline
 B_{A+R},\ R\ge1&(\varnothing,[A]+[R])&([R],[A])\\
 D_{A+R},\ R\ge2&\{[A]+[R],\varnothing\}&\{(2,1^{A-1}),[R-1]\}.
 \end{array}
\]
In particular \((A,R)=(3,3)\) gives the \(D_6\) source of degree 10 and \((5,3)\) gives the
\(D_8\) source of degree 24. This proves the two pure-block claims used in \S~\ref{sec:19}.

\subsection{Translating columns to orbit bounds}

The local Weyl group and the finite parabolic each partition the
coordinates into blocks. The torus point fixes the first partition.
The freedom to choose the second will let us impose different
bounds on successive column sums.

At a full-rank point the vector coordinates are \(\pm1\).
Indeed a block at a value other than \(\pm1\) and its inverse gives a proper-rank type A
subsystem. The following table gives the local Weyl group on the plus and minus coordinates
and the two ends of the finite affine parabolic used for the sources. The ranks on the two
ends will vary independently of the local ranks.

\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Ambient group & Local factors & End at zero & End at half shift \\
\midrule
\(\mathrm{Sp}_{2n}\) & \(B_u,B_v\) & B & D \\
\(\mathrm{Spin}_{2n+1}\) & \(B_u,D_v\) & B & B \\
\(\mathrm{Spin}_{2n}\) & \(D_u,D_v\) & D & D \\
\bottomrule
\end{tabular}
\end{center}

Here \(u+v=n\). In Spin the additional spin weight forces an even number of inversions on
the minus coordinates. For the last row total inversions are even as well. Full rank
excludes a local \(D_1\) with a torus direction. The end description follows from the
affine walls \(t_1+t_2=1\) in C and D, \(2t_1=1\) in B, with the usual finite simple walls.
Placing consecutive groups of coordinates at 0 and \(1/2\), and
the remaining groups at distinct interior values constant within
each group, realizes the end factors and arbitrary intermediate
permutation factors by standard parabolics. An unused
single coordinate can be omitted from the walls. Reordering to match the local sets is
allowed by choosing a transporter in \eqref{eq:15}. On the intersection of the source and the local
group the phase in \eqref{eq:15} is
\[
 (-1)^{\#\{\text{inversions of minus coordinates on the half-shift end}\}},
\]
where an inversion means a sign change. Indeed \(\xi-h\xi\) is the sum of the inverted
target coordinates on that end. This exchanges the two colors on that quadrant.

We use the usual classical Springer formulas for the trivial local system, as in
Achar--Henderson--Sommers \cite[\S~2]{AHS} and Juteau--Lecouvey--Sorlin \cite[\S\S~5,
7]{JLS}. For \(a_j=\alpha'_j,\ b_j=\beta'_j\), the following
operation on two heights describes the paired columns.
\[
 C(a,b)=
 \begin{cases}
 (2b,2a)&a\le b\quad(\mathrm{I}),\\
 (2a-1,2b+1)&a>b\quad(\mathrm{II}).
 \end{cases}
\]
Zero columns can always be dropped. The needed version is

\begin{center}
\small
\begin{tabular}{@{}lcl@{}}
\toprule
Type & Conditions on the natural label & Orbit columns in order \\
\midrule
C & \(\alpha_i\ge\beta_i-1,\ \beta_i\ge\alpha_{i+1}-1\) & \(C(a_j,b_j)\) \\
B & \(\alpha_i\ge\beta_i-2,\ \beta_i\ge\alpha_{i+1}\) & \(2b_1+1\), then \(C(a_j,b_{j+1})\) \\
D & \(\alpha_i\ge\beta_i,\ \beta_i\ge\alpha_{i+1}-2\) & \(2a_1\), then \(C(a_{j+1},b_j)\) \\
\bottomrule
\end{tabular}
\end{center}

For example, in C we interleave \(2\alpha_i,2\beta_i\) and average
the ascending adjacent pairs, which differ by two. At threshold \(j\) the alternating indicator strings have lengths
\(a_j,b_j\) of initial ones. The number of upward transitions is \(b_j-a_j\) when
nonnegative and \(a_j-b_j-1\) otherwise. Starting with equal column heights \(a_j+b_j\),
this many units move from the second to the first, giving \(C\). Removing the first column
of \(\beta\) in B or of \(\alpha\) in D gives the same count on the rest from the
interleaved rows \(2\alpha_i+1,2\beta_i-1\) or \(2\alpha_i-1,2\beta_i+1\) with the usual
averaging. These lists are decreasing by the displayed inequalities. Local orbits in the
two orthogonal summands or symplectic summands form a row union in the ambient space, so
the columns add componentwise.

For the orbit bound of a source we first pass to the \emph{special}
representative of each finite family. This leaves its ambient bound
unchanged by \S~\ref{sec:11}. We combine the ordered colors at the
two ends by rowwise addition, or equivalently by merging their
column lists, with each D label oriented larger partition first.
Whenever the resulting label
satisfies the displayed conditions, it describes the orbit bound on the active coordinates.
Indeed the two-color Littlewood--Richardson restriction contains
the specified end labels by the Cartan component
\(c_{\lambda\mu}^{\lambda+\mu}=1\). We shall also use its transpose
\(c_{\lambda\mu}^{(\lambda'+\mu')'}=1\) by conjugation symmetry.
The first rule adds rows to combine ends, the second adds column
heights to split a pure block between signs. For D we restrict from
the signed overgroup. If a balanced D half is specified, either use
minimum-degree induction or observe that the full ordered restriction supplies both halves,
taking the union of output halves when necessary. The polynomial degree of the combined
type is the sum of the special degrees, by additivity of \(n(\lambda)\) on rowwise sums.
The second-color sizes give the same additivity for the other term in \(b\). The
trivial-system type has this degree as its Springer dimension. At \(y=1\), \eqref{eq:15} is ordinary
restriction. Therefore \eqref{eq:15a} and equality of dimensions force the claimed partition. In
particular the recipe determines the partition regardless of the fork when a balanced
representation occurs. Equivalently this is minimum-degree induction of the special types
in the finite-parabolic rule of Lusztig \cite[\S\S~5.4--5.6, 6.5 and Lemma~7.2]{LusCells}.

A passive symmetric group \(S_m\) with longest source adds columns \((m,m)\) followed by
the classical collapse. Indeed minimum-degree induction is transitive, and for the ordinary
Levi with general linear factor it is induction of the Springer orbit with the zero orbit
on that factor (Lusztig--Spaltenstein induction, or Carter \cite[Ch.~11]{CarterBook} and
Collingwood--McGovern \cite[Ch.~7]{CM}). In rows this adds 2 to the first \(m\) rows before
collapse. The rule also follows by inducing the active trivial-system type with
\(\det_{S_m}\) inside the full Weyl group and applying \eqref{eq:15a} at 1 with the preserved
degree. If the residual rank is zero, begin with the empty partition, or \((1)\) in odd
orthogonal type. Collapse decreases the row partition in dominance, so \emph{increases}
column prefix sums. The same argument works with more than one passive group.

\subsection{How a common polynomial enters several ideals}

The example of two column heights at the start of the section
explains the choice of sources. A complete pair contributes its
total height to a prefix, so we can leave it to a permutation
factor. Only a pair cut by the prefix needs to be treated separately.
We call such a pair active and all the other pairs passive. In B
and D we also keep the initial column, or head, active.

Let \((a,b),(c,d)\) be the local plus and minus column heights in
a pair. Its target columns and the size of the permutation factor
are
\[
 (X,Y)=C(a,b)+C(c,d),\qquad m=a+b+c+d.
\]
A passive pair uses \(S_m\) with longest source. The local intersection on it is
\(S_{a+b}\times S_{c+d}\). Its determinant is witnessed by the two ordinary Vandermondes on
those sets. For the active coordinates we shall give labels in
each of the three series below. The point is that a common
constituent on the intersection, after the phase, puts the
\emph{entire} requested local active isotypic ideal into the
corresponding completion on these variables.

In the summand of the double-coset formula \eqref{eq:15} respecting our chosen sets, the
intersection preserves each active end, each passive set and the local signs. It factors
into the active intersection and the indicated passive permutation groups. Parity
restrictions on sign changes affect only the active part.

Consider first the subgroup of \(M\) acting separately on the active local coordinates and on all the passive permutation
sets, using local D on the active coordinates where appropriate. It contains that
intersection. A desired type in this subgroup with the common restriction, tensored with
the passive determinants, induces only types of \(M\) hit by \eqref{eq:15}, by Frobenius reciprocity
through the subgroup. Thus its polynomial space belongs to the completion. In checking the
active intersection we can first exhibit a common type on the four signed permutation
groups obtained by intersecting ends with signs. Restricting a common type to the actual
subgroup preserves a common summand even with coupled parity constraints. In using full
signed extensions of a balanced D label we allow both available source halves and take a
nonzero output component. We explain the required half switches below.

The active pair changes with the prefix, but we need a single
polynomial in all the resulting completed ideals. For one active pair the
two local contributions to the minimum polynomial are \(D_a B_b\)
and \(D_c B_d\). We alternate each over its entire pair set.
In the first alternant the exponents are \(0,2,\ldots,2a-2\)
and \(1,3,\ldots,2b-1\), all distinct. Thus it is nonzero and equals a Vandermonde times a
symmetric polynomial. The same holds for the other set. Let \(h_j\) be the product of these
two symmetric quotients for position \(j\). Let \(\Delta\) be the product of all
Vandermondes used for the passive pairs, including the corresponding
ones at \(j\), times the head factors when present.
If an active source supplies the required active polynomial, alternation puts \(\Delta
h_j\) into the completion of its ideal. The all-passive or head source supplies \(\Delta\).
Consequently
\[
                         \Delta\prod_j h_j
\]
belongs to the intersection of all these completed ideals, by ordinary multiplication. This
polynomial is a nonzero partial alternation of the minimum polynomial for the full local
type. It lies in its span because only permutations inside local factors were used. Taking
the \(M\)-span and the projections to irreducible components gives the desired copy, with
the half convention below. Flatness identifies the intersection with the completion of the
actual intersection.

It remains to place the intersection of the orbit bounds inside
the target closure. For each prefix it suffices to find one source
whose largest columns of that length sum to \emph{at least} the
corresponding target sum. Every orbit in the intersection
then has all column sums at least those of the target by dominance. This proves the
inclusion by the classical orbit closure rule, with the equal very-even partition treated
separately.

\subsection{Symplectic case}

There is no head. For orientations I,I or II,II use \(([a+c],[b+d])\) on the zero B end. In
I,I the special label is unchanged, and in II,II the special column sizes are
\(b+d+1,a+c-1\). In both cases the C formula gives exactly \(X,Y\). For a mixed pair use
\(\{[a+d],[b+c]\}\) on the half-shift D end. The strict inequality on one side makes these
sizes unequal. In decreasing order they give \(X,Y\) by case II of \(C\). For size one take
the identity, with columns \(1,1\). Splitting the columns between the plus and minus sets
uses ordinary vertical restriction in each color. In the mixed case the phase exchanges the
minus colors exactly as required. Thus we have the active polynomials. Even prefixes are accounted for by the source with all pairs
passive. For a prefix ending at \(X_j\) we activate that pair.
Its first column and both columns of each earlier passive group
give the required sum.

\subsection{Odd orthogonal case}

The local labels on heads and the selected pair have the form
\[
 ([a],[r]+[b]),\qquad \{[s]+[c],[d]\},
 \quad r\ge a-1,\quad r\ge b,\quad s\ge c,d .
\]
The head has height \(H=2(r+s)+1\) and polynomial factors
\(B_r D_s\). The longest element of \(B_{r+s}\) at the zero end
supplies the head factors on restriction, and the passive groups
supply the Vandermondes.

Three of the four orientations are covered by the following
choice of end labels.
\[
 F_1=([a+Q],[P+d]),\quad F_2=(\varnothing,[z]),\quad
 z=r+b-P+s+c-Q .
\]
The end order is zero then half shift.

\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Orientations & \(P\) & \(Q\) \\
\midrule
I,I & \(b\) & \(c\) \\
II,II & \(b\) & \(c\) \\
II,I & \(r\) & \(s\) \\
\bottomrule
\end{tabular}
\end{center}

For the restriction, the second color on the plus side splits into
columns \(P,r+b-P\), and the first color on the minus side into
\(Q,s+c-Q\). The phase gives the second minus column from the
second color at the half-shift end. The two second columns
together account for the entire height at that end, leaving the
other columns at the zero end.
This proves the occurrence by vertical restriction. To compute the
orbit bound, let
\[
 u=\min(a+Q,P+d+1),\qquad v=\max(P+d,a+Q-1).
\]
After taking special representatives the combined label is \(([u],[v]+[z])\). For I,I we
have \(z=r+s\ge v=b+d\) and \(u=a+c\le v\). For II,II again \(z=r+s\ge v=a+c-1\), with
\(u=b+d+1\le v\). Both give \(H,X,Y\). For II,I we have \(z=b+c,\ u\ge z+1,\ v\ge u-1\), so
the columns are \(2v+1,2u-1,2z+1\), ending in \(Y\). In all cases the first two sum to
\(H+X\).

For I,II set \(P_0=r+s,\ R_0=b+c\), with \(P_0\ge R_0\ge1\), and use
\[
 F_1=([a],[d]),\qquad F_2=(\varnothing,[P_0]+[R_0]).
\]
This is the pure B block above. Its second color splits with
multiplicity one into \([r]+[b]\) and \([s]+[c]\) by the
transposed rule, since \((P_0,R_0)=(r,b)+(s,c)\).
The phase exchanges the colors on the second subset. At the first
end the columns go to their separate signs. With
\(u=\min(a,d+1),\ v=\max(d,a-1)\),
passage to the special representatives gives
\(([R_0]+[u],[P_0]+[v])\). Since \(R_0>u,v\) and \(v\ge u-1\), the column formula begins
\(2P_0+1,2R_0-1\), as required. The rest is \(2v+1\) followed by \(C(u,0)\). These
inequalities also verify the trivial-system conditions for the combined labels.

The head source supplies every odd prefix by retaining both entries of earlier passive
pairs. For an even prefix ending at \(X_j\) choose both first active columns and those
earlier pairs. If an active minus D type is balanced, an odd flip in a minus head
coordinate exchanges its halves. This is an ambient Weyl element in B, and the change of
the Spin point is corrected by a central translation as detailed below.

\subsection{Even orthogonal case}

In even dimension we must also keep track of the two halves of
a balanced type. Suppose first that the target is not very even.
The active labels have the form
\[
 \{[r]+[a],[b]\},\qquad\{[s]+[c],[d]\},
 \qquad r\ge a,b,\quad s\ge c,d,\quad P=r+s .
\]
The head source is the ordinary longest on \(D_P\), with head \(H=2P\) and factors
\(D_rD_s\). The following pairs of available D blocks will give
the bounds for the other prefixes. A number in a color denotes
\emph{one column} of that height. A list in parentheses within a color denotes
several columns.

\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Orientations & Zero end & Half-shift end \\
\midrule
I,I & \(\{P\,;\,b+d\}\) & \(\{a\,;\,c\}\) \\
II,I & \(\{P\,;\,b\}\) & \(\{a+d\,;\,c\}\) \\
I,II & \(\{P\,;\,d\}\) & \(\{a\,;\,b+c\}\) \\
II,II & \(\{(P,a+c)\,;\,0\}\) & \(\{d\,;\,b\}\) \\
\bottomrule
\end{tabular}
\end{center}

For the last row \(P\ge a+c\ge2\), so the pure D proof applies. To verify the full
restriction, take the following ordered colors on the quadrants, \emph{before} the phase.
The columns refer to the two ends, each divided into its two local signs.

\begin{center}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Orientations & Zero plus & Zero minus & Half plus & Half minus \\
\midrule
I,I & \(r,b\) & \(s,d\) & \(a,0\) & \(0,c\) \\
II,I & \(r,b\) & \(s,0\) & \(a,0\) & \(d,c\) \\
I,II & \(r,0\) & \(s,d\) & \(a,b\) & \(0,c\) \\
II,II & \((r,a),0\) & \((s,c),0\) & \(0,b\) & \(d,0\) \\
\bottomrule
\end{tabular}
\end{center}

Vertical splitting gives the first table, with the same transposed
rule for the pure D block in the last row. Its split has multiplicity
one since \((P,a+c)=(r,a)+(s,c)\). Exchanging the colors in the last
quadrant and combining by local sign gives the two requested local
types on the intersection.

For I,I let \(u=\max(a,c)\), \(v=\min(a,c)\). The combined special labels have column lists
\((P,u),(b+d,v)\), with \(P\ge b+d\ge u\ge v\). Thus the first two orbit columns are
\(H,X\). In II,I the lists are \((P,a+d),(\max(b,c),\min(b,c))\), with \(a+d>\max(b,c)\).
The first two columns are \(2P,2(a+d)-1\). In I,II exchange the two sides, giving
\(2P,2(b+c)-1\). In II,II put \(R=a+c,\ u=\max(b,d),\ v=\min(b,d)\). The lists are
\((P,u,1),(R-1,v)\) for \(u>0\), with the zero height omitted for \(u=0\). Here \(P\ge R\ge
b+d+2\). Consequently these labels satisfy the D inequalities and the first two orbit
columns are \(2P,2R-2\). Indeed the remainder is \((2u,2v,2)\) for \(v>0\), \((2u,1,1)\)
for \(u>0=v\), and \((2)\) for \(u=0\). Thus the same prefix argument as in odd dimension
applies.

We detail the issue of halves. A nonempty active D type can be balanced only when \(a=0,\ b=r\) on its side. At pair \(j\) this says \(\alpha'_{j+1}=0,\ \beta'_j=\alpha'_1\).
Together with \(\alpha_i\ge\beta_i\) this forces both partitions to be the identical
rectangle with \(r\) rows of length \(j\). Thus in the present case at most one active side
is balanced, since two balanced full sides give a very-even ambient partition. If one side
is empty and the other balanced the target is likewise very even.

When both sides are nonempty, the simultaneous sign change on one
head coordinate of each side belongs to \(W(D_n)\) and fixes the
vector coordinate values. The extra weight \(\omega=\tfrac12\sum e_i\) changes by
\(-e_i-e_j\), giving the scalar \(-1\) at this Spin point. We compensate by
the central element trivial on all \(e_i\) and negative on
\(\omega\). In odd orthogonal type the sign change on the minus
coordinate alone calls for the same correction. The resulting transformation fixes the torus
point. Every block ideal used is stable under these central translations, since all the
affine translations in the finite subgroup lie in \(Q\). Its logarithmic action is the
indicated sign flip. Thus if one active side is balanced, both halves occur with the same
bound, with the nonbalanced type unchanged and all passive coordinates fixed. This supplies
the unprojected polynomial needed for alternation. The same symmetry
applies after intersection if a full local factor is balanced. This proves the desired generation for
non-very-even partitions.

\subsection{The two very-even closures separately}

For a very-even target all column sums agree for the two orbits,
so the inequalities alone cannot distinguish their closures. We
must remember which embedding of the permutation parabolic produced
the bound.

By the row rule a type D trivial-system label gives a very-even
partition precisely for equal colors. The ambient row union is
very even precisely when this holds on every nonempty side. Let
\(a_j^\pm\) be the column heights of the common partition on each
side. The longest element of the ordinary permutation parabolic
with factors \(S_{2(a_j^++a_j^-)}\) has equal successive columns
of height \(2(a_j^++a_j^-)\), by the Levi rule without collapse.
The two embeddings related by the ambient diagram automorphism
give the two incomparable orbits, since conjugation by an
orthogonal isometry of determinant \(-1\) exchanges them.

After permuting the vector coordinates of the point we may assume
that the signs \(+\) and \(-\) occupy the prescribed subsets in
each block. In these
coordinates the identity double coset in \eqref{eq:15} has trivial phase.
The intersection with the local group is the product of the permutation
groups of sizes \(2a_j^\pm\), with the appropriate conjugation at a fork.

The alternating line depends on the embedding. In adapted
coordinates \(u_i=\varepsilon_i t_i\) we have \(\varepsilon_i=1\)
throughout for the first embedding. For the second, the sign changes
on the very coordinate used to conjugate the permutation parabolic. On a local subset \(I\) its alternating polynomial is
\[
 \Delta_I(u)=\prod_{\substack{i<j\\i,j\in I}}
               (\varepsilon_i t_i-\varepsilon_j t_j).
\]
For instance the transposition
\((t_1,t_2)\mapsto(-t_2,-t_1)\) has alternating line spanned by
\(t_1+t_2\). Conjugating the determinant line throughout preserves
the degree and exchanges the selected half on the affected side.

On each side the product over these disjoint subsets has degree
\[
 \sum_j\binom{2a_j^\pm}{2}=4n(\alpha^\pm)+|\alpha^\pm|.
\]
It has nonzero projection in a minimum balanced half. Indeed the
determinant on each set occurs in the restriction of the two-color
type \(([a_j^\pm],[a_j^\pm])\) by the vertical rule, and collecting
the columns gives the balanced label. The degree equals the least
degree. Divisibility by the Vandermondes in the adapted coordinates
makes the sign space on the permutation sets one-dimensional in
that degree, so the determinant occurrence selects precisely this
polynomial.

The identity double coset described above now gives a pair of
local halves. By \eqref{eq:15a} the pair maps to the very-even orbit of the
chosen embedding, since its ambient partition agrees and the other
orbit is incomparable. With both sides present the simultaneous flip,
with the central correction at the fixed Spin point proved above,
supplies the second compatible pair. Exchanging just one half has
determinant \(-1\) and changes the ambient orbit. When one side is
empty the choice of embedding already gives the one compatible half.
This proves the assertion for the two closures separately.

\subsection{The completed ideals in classical types}

For any local \(C\) whose ambient orbit is in \(U\), we have
exhibited the minimum generators of \eqref{eq:15b} in the completion
of a permitted sum of intersections at that point. It remains to
explain the order of these operations when a source bound splits.
Where we summed over fork choices the bounds had the same partition.
Since the prefix inequalities concern only the partition, we may
enlarge the bound for each such sum to the union of the downsets
of both forks. By \eqref{eq:14} and monotonicity the ideal is still
contained in \(K^p\) for this union. Every partition in the intersection
of the enlarged bounds is
dominated by the target, which suffices because the target does not split. For a very-even
target we used individual fork choices. This explains why the
definition of \(L_U\) in \S~\ref{sec:11} allows us to sum the block
ideals for each bound before taking intersections.

For additional numerical checks, \Source{odd\_classical\_controls} solves the two
triangular recurrences for \(1\le K\le A\le16\), including the boundary \(A=K\). It also
checks the displayed orthogonal combined-label inequalities and first two column sums for
admissible head and pair heights through 6. These 272 and 42,140 cases are regression
tests. The preceding arguments prove the formulas without any bound on rank.

We conclude \(I_U=L_U=K^p_U\) for the odd classical series. Triangularity and \eqref{eq:8} prove
\eqref{eq:HC}.

\section{The bounded sign projection and the support formula}\label{sec:21}

To pass from the comparison of ideals to a single modular column,
we need the comparison only for the downset of its leading label.
At an integral base the height bound puts this downset within the
range proved in \S~\ref{sec:19} for \(E_7\) and \(E_8\). The finite
tests also involve unattained labels. We return to those after
proving the support formula.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:HC}]
Let \(a\) be any integral base at level \(p\) as in \S~\ref{sec:2},
with wall set \(J\). For an attained leading label \(O\) put
\[
 U=\downarrow O,\qquad D=D_k(O),\qquad
 U_D=\{O':D_k(O')\subseteq D\}.
\]
Specialization makes \(U_D\) a downset containing \(U\). In the eight \(E_7,E_8\) pairs,
\S~\ref{sec:19} proves, for every \(O_v\in U\),
\[
 \pi(t_\eta C_v u t_\theta e_J)
    \ \in I_U=L_U=K^p_U\ \subseteq K^p_{U_D}.
\]
Indeed the unprojected element belongs to the two-sided ordinary ideal, the projection
absorbs \(e_-\), and \(K^p_U\) uses the same sign-module basis even at singular bases. This
proves the target of \eqref{eq:9} for every listed multiplier, in fact for arbitrary translations
and finite \(u\). This implication uses the attained height cutoff in \S~\ref{sec:3} and the ordinary
and modular algebra arguments above. It does not presuppose the upper support inclusion.

By \eqref{eq:9} and the ideal property, \(\pi(C_w)\in K^p_{U_D}\).
Its coefficient at the modular index \(w\) is one, so that index
is permitted by the right ideal lemma of \S~\ref{sec:2}. Every
surviving ordinary saturation therefore lies in \(D\). Formula
\eqref{eq:8} gives the upper inclusion and \eqref{eq:1} the lower.

The same comparison of columns with the leading term gives the
formula in type A and in the odd classical series. In characteristic
two the real-face tests settle the remaining classical series,
and the rank-two argument treats \(G_2\) at every prime. For
\(F_4\) at 2 the mixed trace excludes the last possible extra label.
For the other cases of \(F_4,E_6\) the rank tests combine with
the finite parabolic comparisons. In \(E_7,E_8\) the argument above
applies also to the remaining primes, where the cutoff is zero.

Section~\ref{sec:9} transports the result through products and
central quotients. Thus with the far-side convention we have
the equality of closed sets
\[
 V_{G_1}(T_p(\lambda))
    = G_k\cdot\mathfrak g_k(h_{O_{w_\lambda}},\ge2).
\]
This identifies the closed points. It makes no assertion of scheme
equality or of a characteristic-independent classification of the
individual orbits in bad characteristic.
\end{proof}

\subsection{The converse implications for the finite tests}

For a closed set \(D\) write \(U_D=\{O:D_k(O)\subseteq D\}\).
At any integral base \(a\) of wall set \(J\), the projected ordinary
and modular vectors indexed by \(x\in\widetilde{\mathcal D}_J\)
with \(O_x\in U_D\) span the same subspace of \(K^p_{U_D}\).
Indeed, after moving the length-zero component into the base,
Proposition~\ref{prop:lower} and \eqref{eq:HC} give
\(D_k(O_y)\subseteq D_k(O_x)\subseteq D\) for every surviving
ordinary term \(y\) of the modular column. Thus the column is
permitted, and all these terms have the required right descents.
We can invert the transition within this set by induction on length.

In particular for \(D=D_k(O)\), whether or not \(O\) is attained,
specialization gives \(\downarrow O\subseteq U_D\). Hence every
\(\pi(C_x)\) in \eqref{eq:10} for this downset belongs to \(K^p_{U_D}\),
without extending the certified comparison below its small-prime cutoff.

For every nonzero restricted orbit representative \(X\) and every \(\lambda\in A_X\) of
\eqref{eq:18}, we have in particular
\[
 \tag{26}\label{eq:26} p\,\operatorname{rank}\left(dT_p(\lambda)(X)^{p-1}\right)
                         =\dim T_p(\lambda).
\]
Indeed \(X\notin D_k(O_{w_\lambda})\) by construction. The upper inclusion just proved
excludes nonfreeness. Each Jordan block has size at most \(p\) and contributes one to this
rank precisely for size \(p\). This also explains why the test holds for every boundary
representative, with no generic-orbit restriction. The same argument works without the
length bound. Section~\ref{sec:10} now supplies \eqref{eq:17} for all its triples.

\subsection{Tensor generators and annihilators}

Achar--Hardesty--Riche \cite[Proposition~6.7 and the proof of
Theorem~9.3]{AHR} use finite generation of ordinary antispherical
right cells under translations and passage to a tensor summand.
Qualitative finiteness for a given support bound also follows from
Dickson's lemma, since the eligible highest weights are closed under
addition of dominant weights. Here the lower bound for all surviving
terms gives an explicit list at every prime, simultaneously for all
support bounds.

We return to a simply connected simple group and its full weight
lattice. Write \(V(M)=V_{G_1}(M)\) and let \(I(M)\) denote the annihilator of
\(\operatorname{Ext}^{\bullet}_{G_1}(M,M)\) in \(H^{2\bullet}(G_1,k)\).

\begin{cor}\label{cor:tensor}
For each \(\lambda\in P^+\) there are \(\mu\in\Lambda_p\) and
\(\nu\in P^+\) such that
\[
 T_p(\lambda)\mid T_p(\mu)\otimes T_p(\nu),\qquad
 V(T_p(\lambda))=V(T_p(\mu)).
\]
Here the bar denotes a direct summand. Consequently, for any closed set
\(D\), the tiltings with support in \(D\) are generated under finite
sums, summands and tensoring by arbitrary tiltings by those
\(T_p(\mu)\) with \(\mu\in\Lambda_p\) and \(V(T_p(\mu))\subseteq D\).
For any integer \(e\ge1\), the inclusion
\[
 \bigl(\sqrt{I(T_p(\lambda))}\bigr)^e\subseteq I(T_p(\lambda))
\]
holds for all \(\lambda\) if and only if it holds on \(\Lambda_p\).
\end{cor}
\begin{proof}
The equality of spans just proved for a closed bound \(D\) persists
on restricting to \(\Lambda_p\), since the segment argument of
Theorem~\ref{thm:window} keeps every surviving lower term there.
Applying \(L_a\) on all faces gives
\(\mathcal L_{U_D}=\mathcal T_D\) by \eqref{eq:2} and \eqref{eq:HC}.
By Theorem~\ref{thm:window} this ideal is therefore generated by
its tilting characters with highest weights in \(\Lambda_p\).

Now specialize to \(D=V(T_p(\lambda))\). Expanding the ideal
multipliers in the tilting basis expresses the given character
as a linear combination of characters of tensor products. The
coefficient of \(T_p(\lambda)\) on the left is one, so at least one
of these products contains it as a direct summand. This uses only
the nonvanishing of the coefficient. The support of the summand
is contained in that of the bounded factor, which in turn is
contained in \(D\). Both inclusions are therefore equalities.
This proves the two assertions about tiltings.

A cohomology class annihilates the self-extensions of \(M\) exactly
when it kills the identity of \(M\), by Yoneda composition. Tensoring
the resulting zero extension class with another module and passing to
a summand preserves vanishing, by naturality. Hence
\(I(T_p(\mu))\subseteq I(T_p(\lambda))\).
Since the even cohomology ring is a finitely generated \(k\)-algebra
\cite[Theorem~1.1]{FS}, the two radicals agree by equality of supports and the
Nullstellensatz. Fix \(e\ge1\). If the power inclusion holds on
\(\Lambda_p\), the \(e\)-th power of the common radical lies in
\(I(T_p(\mu))\) and hence in \(I(T_p(\lambda))\) for arbitrary
\(\lambda\in P^+\). Conversely, if the inclusion holds for every
dominant weight, it holds in particular on \(\Lambda_p\). Taking
\(e=1\) gives a test for radicality. The reduction alone does
not establish radicality in small characteristic.
\end{proof}

The same test covers finite direct sums, since
\(I(\bigoplus_i M_i)=\bigcap_i I(M_i)\) by the identity criterion.
For example, use the short-root-first convention of \S~\ref{sec:7}.
In type \(G_2\) at 2 the power inclusion for all tiltings
is equivalent to the two tests at \((0,0),(1,0)\). At 3 it is
equivalent to the three tests at \((0,0),(0,1),(2,0)\).
Indeed, by \S~\ref{sec:7} every weight outside the Steinberg region
dominates one of the indicated weights coordinatewise with the same
support. The tensor product with the tilting of the difference
contains the desired summand by top multiplicity one. Inside the
Steinberg region, where both coordinates are at least \(p-1\),
projectivity gives the positive-degree ideal, which is radical.
The test at zero asks exactly whether the \(e\)-th power of the
nilradical of even cohomology vanishes.

\subsection{Descent of the generators}

For general \(G\) the tensor product obtained on the cover may
have factors which fail to descend separately. The correction
to the bound measures how much weight we have to transfer between
the two factors.

Consider the cover \(S\times C\to G\) of \S~\ref{sec:9},
with \(S\) semisimple simply connected and \(C\) a torus. Write
\(P\) for the weight lattice of \(S\), \(X\subset P\oplus X^*(C)\)
for the pulled-back character lattice of a maximal torus of \(G\),
and \(L\) for its projection to \(P\). Since \(L\) contains the root
lattice, \(A=P/L\) is finite. For a dominant \(\gamma=\sum n_i\omega_i\)
form the list containing \(n_i\) copies of \(\omega_i\) for each \(i\).
The possible remainders form the finite set
\[
 \Gamma_A=\{\gamma\in P^+:\text{no nonempty sublist has sum in }L\}.
\]
It includes zero. Each such list has length at most \(|A|-1\), since
its successive partial sums, starting at zero, are distinct in \(A\).

\begin{cor}\label{cor:descent}
Choose one dominant lift in \(X\) for each
\[
 \tau\in L\cap P^+,\qquad
 \tau\preceq_{\mathbb R} p\rho+\gamma
 \quad\text{for some }\gamma\in\Gamma_A,
\]
where \(\rho\) is the sum of the half-sums for the simple factors.
Every indecomposable tilting of \(G\) is a summand of the tensor
product of a tilting on this finite list with another tilting of
\(G\), with exactly the support of the listed factor. Consequently
the tensor generation and radical-power tests of
Corollary~\ref{cor:tensor} hold for \(G\) with this list.
\end{cor}
\begin{proof}
We first obtain the two factors on the cover, then adjust their
highest weights by a common remainder. Let \(\lambda\) be the
\(S\)-highest weight of the pullback of the given indecomposable.
By Corollary~\ref{cor:tensor}
on each factor, \(T_S(\lambda)\) occurs as a summand of
\(T_S(\mu)\otimes T_S(\nu)\) with \(\mu\preceq_{\mathbb R}p\rho\)
and \(V_S(T_S(\mu))=V_S(T_S(\lambda))\). Here \(V_S\) denotes
support for \(S_1\), and supports multiply by \S~\ref{sec:9}.

From the list of \(\nu\) we remove nonempty sublists of sum in
\(L\) until none remains. The remainder has weight \(\gamma\in\Gamma_A\)
and \(\nu-\gamma\in L\cap P^+\). By top multiplicity one,
\(T_S(\nu)\) splits off \(T_S(\gamma)\otimes T_S(\nu-\gamma)\).
Thus \(T_S(\lambda)\) is a summand of
\(T_S(\mu)\otimes T_S(\gamma)\otimes T_S(\nu-\gamma)\).
By Krull--Schmidt some summand \(T_S(\tau)\) of
\(T_S(\mu)\otimes T_S(\gamma)\) has the property that
\(T_S(\lambda)\) splits off \(T_S(\tau)\otimes T_S(\nu-\gamma)\).
The two summand relations give
\[
 V_S(T_S(\lambda))\subseteq V_S(T_S(\tau))
 \subseteq V_S(T_S(\mu))=V_S(T_S(\lambda)).
\]
Moreover \(\tau\preceq_{\mathbb R}\mu+\gamma\), and
\(\tau+\nu-\gamma-\lambda\) is in the root lattice, so \(\tau\in L\).

It remains to choose the central character of the second factor.
Let \(c_\lambda,c_\tau\) be the original and chosen torus characters.
Their difference gives a descending weight, since
\[
 (\nu-\gamma,c_\lambda-c_\tau)=(\lambda,c_\lambda)-(\tau,c_\tau)
          +(\tau+\nu-\gamma-\lambda,0)\in X .
\]
Indeed the last pair is a root-lattice element. Both factors are
pullbacks of the tiltings of their indicated highest weights by
\S~\ref{sec:9}, even for a nonsmooth kernel. The splitting descends by full faithfulness of pullback,
and \S~\ref{sec:9} transports the support equality. For a torus the
list consists of one character. Applying the identity criterion
directly over \(G_1\) now gives the power test.
\end{proof}

\section*{Author contributions and use of AI}
\begingroup
\hyphenpenalty=10000
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.
\par\endgroup

\section*{Formalization}
The first stage of the Lean~4 companion \Source{Humphreys} proves the
power-rank criterion for freeness over \(k[t]/(t^p)\), the freeness rule
for primitive tensor products, and vanishing of the real trace for free
graded actions of degree two. For the natural representation of
\(\mathrm{GL}_n\) over an infinite field, with all Jordan blocks of size
at most \(p\), it proves that the entire Dynkin saturation lies in the
nonfree locus exactly when some block has size less than \(p\).
It also proves the upper-tail inference in Section~19 under its stated
bounds. The finite tables are checked separately by \Source{verify.py}.
The finite dominance test and Corollaries~\ref{cor:tensor}
and~\ref{cor:descent} are proved here on paper.
The identification of cohomological support, the representation theory
and geometry of the cell and orbit comparison, and the full tilting
support formula \eqref{eq:HC} remain arguments of this paper.

\begingroup
\small
\phantomsection

\endgroup
\end{document}